\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=24mm,bottom=24mm,headheight=16pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tabularx,array,xcolor,tikz,enumitem,fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{titlesec}
\usepackage{cite}
\definecolor{refblue}{HTML}{174C70}
\usepackage[colorlinks=true,citecolor=refblue,linkcolor=refblue,urlcolor=refblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Julius A. Zeiss, Aabhas Gulati},bookmarksdepth=3,
 pdftitle={A Quantum de Finetti Theorem without Partial Trace from Positive Semidefinite Flattenings}}
\makeatletter
\renewcommand*\l@section{\vspace{1.7pt}\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt,leftmargin=2em}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{12pt plus 3pt minus 2pt}{5pt}
\newtheorem{mainresult}{Theorem}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\Sp}{\mathbb S}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cC}{\mathcal C}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cB}{\mathcal B}
\newcommand{\cT}{\mathcal T}
\newcommand{\cW}{\mathcal W}
\newcommand{\Read}{\mathcal R}
\newcommand{\PE}{\widetilde{\mathbb E}}
\newcommand{\err}{\mathfrak e}
\newcommand{\de}{\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\F}{\mathrm F}
\newcommand{\op}{\mathrm{op}}
\newcommand{\T}{\mathsf T}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Sep}{Sep}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Bin}{Bin}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\hyp}{\textup{(F)}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\tbl}{\normalfont\small\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.3}}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\thispagestyle{empty}
{\raggedright\fontsize{19.5}{22}\selectfont\bfseries A Quantum de Finetti Theorem\\without Partial Trace\\from Positive Semidefinite Flattenings\par}
\vspace{11pt}
\noindent{\large\bfseries Julius A. Zeiss\textsuperscript{1}, Aabhas Gulati\textsuperscript{2}}\par
\vspace{3pt}
{\small\setlength{\parindent}{0pt}%
\hangindent=.75em\hangafter=1 \makebox[.75em][l]{\textsuperscript{1}}Institute for Quantum Information, RWTH Aachen University, Otto-Blumenthal-Stra{\ss}e 20,\\
52074 Aachen, Germany\quad \href{https://orcid.org/0009-0002-9106-8010}{ORCID 0009-0002-9106-8010}\\
\href{mailto:jzeiss@physik.rwth-aachen.de}{jzeiss@physik.rwth-aachen.de}\par
\vspace{3pt}
\hangindent=.75em\hangafter=1 \makebox[.75em][l]{\textsuperscript{2}}Centrum Wiskunde \& Informatica (CWI), Science Park 123, 1098 XG Amsterdam, The Netherlands\\
\href{mailto:aabhas@cwi.nl}{aabhas@cwi.nl}\par
\vspace{7pt}
23 December 2026\par}
\vspace{14pt}
\noindent{\small\abovedisplayskip=5pt\belowdisplayskip=5pt\textbf{Abstract.}
We prove a quantum de Finetti theorem without a partial trace for permutation-invariant states. The standard finite theorem approximates the marginals $\rho_k$ of such a state $\rho_n$ on $(\C^d)^{\otimes n}$ by mixtures of tensor powers $\sigma^{\otimes k}$, with a trace-norm error of order $k/n$ at fixed $d$. For the full state the error can be close to its maximum $2$, even if all partial transposes are positive, because the sites can be negatively correlated. We rule this out by requiring two flattenings of the state to be positive semidefinite. These matrices record the correlations between two equal blocks of about $n/2$ sites. Every mixture of tensor powers satisfies this condition. Conversely, the condition yields a single probability measure $\mu$ on density matrices with
\[
 \Big\|\rho_k-\int\sigma^{\otimes k}\,\de\mu(\sigma)\Big\|_1\le C\,d^{22}\,\frac{k(k-1)}{n^4}\qquad\text{for all }1\le k\le n,
\]
where $C$ is an absolute constant. In particular, the full state is approximated with error $O_d(n^{-2})$. The order in $k$ and $n$ is optimal, except that for qubits the marginals on up to three sites are exact mixtures of tensor powers. This exception rests on a weighted sum-of-squares representation of the cubic forms that are nonnegative on positive semidefinite $2\times2$ matrices. If $d$ grows with $n$, the full state is still approximated for $d\ll n^{1/4}$, up to logarithms, whereas for $d\gg n^{1/3}$ the worst-case error tends to $2$. All theorems in this paper have been formally verified in the proof assistant Lean~4.\par}
\vspace{7pt}
\noindent{\small\textbf{AI statement.}
The proofs in this paper were obtained with extensive use of large language models. The role of the authors was to come up with the main idea of the proof, to ask increasingly difficult questions, and to guide the overall structure of the manuscript. The current form of the manuscript is LLM-generated, and the authors are working towards human-digestible versions of the proofs in a separate manuscript to appear on arXiv, together with the accompanying paper ``No Particle Left Behind -- A Quantum de Finetti Theorem Without a Partial Trace'' (\url{https://hexagonmath.org/2612.03079v2}). We welcome contributions from others working on the same problems.\par}
\vspace{7pt}
\noindent{\small\textbf{Mathematics Subject Classification (2020).} 81P42, 60G09, 44A60, 90C23.\par}
\vspace{9pt}
\begingroup
\small
\hypersetup{linkcolor=black}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup
\vspace{6pt}

\section{Introduction}\label{sec:intro}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\subsection{Keeping every site}

A state $\rho_n$ on $(\C^d)^{\otimes n}$ is \emph{permutation invariant} if $U_\pi\rho_nU_\pi^*=\rho_n$ for every permutation $\pi$ of the $n$ sites, where $U_\pi$ permutes the tensor factors. Let $\rho_k$ be its marginal on $k$ sites and let $\D$ be the set of density matrices on $\C^d$. By the finite quantum de Finetti theorem~\cite{CKMR,KM}, which quantifies the results of St{\o}rmer~\cite{Stormer} and of Hudson and Moody~\cite{HM} on infinite systems, for every $k\le n$ there is a probability measure $\mu$ on $\D$ with
\begin{equation}\label{eq:usual}
 \Big\|\rho_k-\int_\D\sigma^{\otimes k}\,\de\mu(\sigma)\Big\|_1\le \frac{C\,d^2k}{n} .
\end{equation}
We use the full trace norm $\norm Y_1=\Tr\sqrt{Y^*Y}$, so that two states have distance at most $2$.

The bound \eqref{eq:usual} is useful after most sites have been traced out. It says nothing about the full state $\rho_n$, and it cannot be improved to do so. Consider an urn with $n$ balls of which exactly half are marked, and draw all of them without replacement. The corresponding state $\omega_n$ is the uniform mixture of all product basis vectors with $n/2$ zeros and $n/2$ ones. It has distance $2-O(n^{-1/2})$ from every mixture $\int\sigma^{\otimes n}\de\mu$, because independent and identically distributed draws give exactly $n/2$ marked balls only with probability $O(n^{-1/2})$. This state is diagonal, so all its partial transposes are positive, and positivity of partial transposes does not help. This contrasts with \emph{Bose-symmetric} states, that is, states supported on the symmetric subspace $\Sym^n(\C^d)$. For these, positivity of the partial transpose on $\lfloor n/2\rfloor$ sites already forces the full state to within $O_d(n^{-2})$ of a mixture of pure tensor powers~\cite{Z}.

Which positivity condition allows one to keep every site of a permutation-invariant state? In the example the obstruction is a negative correlation. For $Z=\diag(1,-1)$ one has $\Tr[\omega_n(Z\otimes Z\otimes\Id)]=-1/(n-1)$, whereas $\int(\Tr Z\sigma)^2\de\mu\ge0$ for every mixture of tensor powers. We therefore require that an observable on a block of sites is never negatively correlated with its copy on a disjoint block. Together with a similar condition in which two more sites are kept as quantum systems, this is sufficient.

\subsection{Positive flattenings}

Let $m,r\ge0$ be integers with $2m+r\le n$, and let $\cB(\cdot)$ denote the linear operators on a space. On $\cB((\C^d)^{\otimes m})\otimes(\C^d)^{\otimes r}$ consider the sesquilinear form
\begin{equation}\label{eq:flattening}
 M_{m,r}(A\otimes\varphi,\,B\otimes\psi)=\Tr\big[\rho_{2m+r}\,\big(A^*\otimes B\otimes\ket\psi\bra\varphi\big)\big] .
\end{equation}
In a product basis its matrix is a rearrangement of the entries of $\rho_{2m+r}$. We call it a \emph{flattening} of $\rho_n$. The first $m$ sites are assigned, with both their indices, to the rows, and the next $m$ sites, with both their indices, to the columns. Each of the last $r$ sites contributes one index to the rows and one to the columns. We call the first $2m$ sites \emph{paired} and the last $r$ sites \emph{unpaired}, see Figure~\ref{fig:flattening}. If there are no paired sites, then $M_{0,r}=\rho_r$. Our hypothesis is
\begin{equation*}
 M_{m,r}\succeq0\qquad\text{for all $r\in\{0,1,2\}$ and $m\ge0$ with $2m+r\le n$.}\tag{F}\label{F}
\end{equation*}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=9.2mm,y=9mm,>=latex,font=\small,
 site/.style={circle,draw,inner sep=0pt,minimum size=4.6mm,fill=white},
 rowleg/.style={refblue,line width=.9pt},
 colleg/.style={black!55,line width=.9pt,densely dashed}]
 \begin{scope}
  \draw[rounded corners=2pt,fill=black!4] (-.55,-.42) rectangle (5.55,.42);
  \foreach \i in {0,...,5} \node[site] (a\i) at (\i,0) {};
  \foreach \i in {0,1,2} {\draw[rowleg] (a\i.north) -- (\i,1.02); \draw[colleg] (a\i.south) -- (\i,-1.02);}
  \foreach \i in {3,4,5} {\draw[colleg] (a\i.north) -- (\i,1.02); \draw[rowleg] (a\i.south) -- (\i,-1.02);}
  \node at (2.5,-1.55) {partial transpose};
 \end{scope}
 \begin{scope}[xshift=76mm]
  \draw[rounded corners=2pt,fill=black!4] (-.55,-.42) rectangle (5.55,.42);
  \foreach \i in {0,...,5} \node[site] (b\i) at (\i,0) {};
  \foreach \i in {0,1} {\draw[rowleg] (b\i.north) -- (\i,1.02); \draw[rowleg] (b\i.south) -- (\i,-1.02);}
  \foreach \i in {2,3} {\draw[colleg] (b\i.north) -- (\i,1.02); \draw[colleg] (b\i.south) -- (\i,-1.02);}
  \foreach \i in {4,5} {\draw[rowleg] (b\i.north) -- (\i,1.02); \draw[colleg] (b\i.south) -- (\i,-1.02);}
  \node at (2.5,-1.55) {flattening $M_{2,2}$};
 \end{scope}
\end{tikzpicture}
\caption{The two indices of every site of $\rho_6$ are drawn as an upper and a lower leg. Solid legs form the row index and dashed legs the column index of the matrix. In a partial transpose every site contributes one index to the rows and one to the columns. In the flattening $M_{m,r}$ this holds only for the $r$ unpaired sites, while $m$ sites belong entirely to the rows and $m$ sites entirely to the columns.}\label{fig:flattening}
\end{figure}

For $r=0$ and a Hermitian operator $A$ on $m$ sites the hypothesis contains the inequality $\Tr[\rho_{2m}(A\otimes A)]\ge0$, which excludes negative correlations between identical measurements on two blocks. All conditions in \hyp\ hold for $\sigma^{\otimes n}$, since then \eqref{eq:flattening} evaluated on $\sum_jA_j\otimes\varphi_j$ gives $\ip{\varphi}{\sigma^{\otimes r}\varphi}$ with $\varphi=\sum_j\Tr(A_j\sigma^{\otimes m})\varphi_j$. Hence they hold for every mixture of tensor powers. In general they do not imply that the partial transposes of $\rho_n$ are positive (Corollary~\ref{cor:liftF}), and we never assume this.

The conditions in \hyp\ reduce to two (Lemma~\ref{lem:two}). For even $n=2a$ these are $M_{a,0}\succeq0$ and $M_{a-1,2}\succeq0$, and for odd $n=2a+1$ they are $M_{a,1}\succeq0$ and $M_{a-1,2}\succeq0$, the second of which concerns the marginal $\rho_{n-1}$. By permutation invariance one may restrict to permutation-invariant operators $A$ and $B$. The size of $M_{m,r}$ is then $d^r\binom{m+d^2-1}{m}$, which is polynomial in $n$ at fixed $d$.

\subsection{The central result}

\begin{mainresult}[De Finetti theorem without partial trace]\label{thm:main}
There is an absolute constant $C$ with the following property. Let $d,n\ge2$ and let $\rho_n$ be a permutation-invariant state on $(\C^d)^{\otimes n}$ that satisfies \hyp. Then there is a finitely supported probability measure $\mu$ on $\D$ such that, simultaneously for all $1\le k\le n$,
\begin{equation}\label{eq:main}
 \Big\|\rho_k-\int_\D\sigma^{\otimes k}\,\de\mu(\sigma)\Big\|_1\le C\,d^{22}\,\frac{k(k-1)}{n^4} .
\end{equation}
In particular $\int\sigma\,\de\mu(\sigma)=\rho_1$ and
\[
 \Big\|\rho_n-\int_\D\sigma^{\otimes n}\,\de\mu(\sigma)\Big\|_1\le \frac{C\,d^{22}}{n^2} .
\]
\end{mainresult}

No site is traced out in the last estimate, and one measure serves all marginals. The density matrices $\sigma$ can be mixed, as they must be for general permutation-invariant states. Table~\ref{tab:compare} compares the theorem with what positivity of all partial transposes gives.

\begin{table}[!ht]
\caption{Worst-case trace-norm distance of $\rho_k$ from mixtures of tensor powers for fixed $d\ge3$ under different hypotheses on the permutation-invariant state $\rho_n$. The implied constants depend on $d$, in the first column also on $k$. The second row does not change if positivity of all partial transposes is added to \hyp. See Proposition~\ref{prop:population} and Theorem~\ref{thm:order}.}\label{tab:compare}
\centering\tbl
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Hypothesis & fixed $k\ge2$ & $k=\lfloor n/2\rfloor$ & $k=n$\\
\midrule
All partial transposes positive & $\Theta(n^{-1})$ & $\Theta(1)$ & $2-o(1)$\\
Positive flattenings \hyp & $\Theta(n^{-4})$ & $\Theta(n^{-2})$ & $\Theta(n^{-2})$\\
\bottomrule
\end{tabular*}
\end{table}

By duality, Theorem~\ref{thm:main} is equivalent to a statement on certificates for polynomials on density matrices. If $f(X)=\sum_k\Tr(W_kX^{\otimes k})$ is nonnegative on $\D$, then $f$ becomes a sum of terms $u(X)^*X^{\otimes r}u(X)$ with $r\le2$ after adding $C\,d^{22}n^{-4}\sum_kk(k-1)\norm{W_k}_\op$ and allowing an additional term $\Tr(HX^{\otimes n})$ with $H\succeq0$ (Corollary~\ref{cor:certificate}).

\subsection{The order of the error}

How far can Theorem~\ref{thm:main} be improved? Write
\[
 \cC_k=\conv\{\sigma^{\otimes k}:\sigma\in\D\},\qquad e_k(\rho_n)=\min_{\tau\in\cC_k}\norm{\rho_k-\tau}_1
\]
for the distance of the $k$-site marginal from mixtures of tensor powers, which we call the \emph{error}. Our lower bounds hold for states that satisfy much more than \hyp. Let $\Lambda_n$ be the random purification channel~\cite{TWZ,GML,WW}. The state $\Lambda_n(\rho_n)$, which we call the \emph{random purification} of $\rho_n$, is the unique state on $\Sym^n(\C^d\otimes\C^d)$ that has marginal $\rho_n$ on the first factors and is invariant under $(\Id\otimes U)^{\otimes n}$ for all unitary $U$. A \emph{cut} is a bipartition of the sites, and a state is \emph{PPT} across a cut if it has a positive partial transpose across this cut. We say that $\rho_n$ has a \emph{PPT random purification} if $\Lambda_n(\rho_n)$ is PPT across every cut. Then $\rho_n$ satisfies \hyp\ and is itself PPT across every cut (Corollary~\ref{cor:liftF}).

\begin{mainresult}[Order of the error]\label{thm:order}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $d\ge3$. For every $n\ge2$ some state with a PPT random purification satisfies $e_k(\rho_n)\ge c\,k(k-1)/n^4$ for all $2\le k\le n$, where $c>0$ is an absolute constant.
\item Let $d=2$. If $\rho_n$ satisfies \hyp, then $e_k(\rho_n)=0$ for all $k\le\min\{3,n\}$. There is $c>0$ such that for every $n\ge4$ some state with a PPT random purification satisfies $e_k(\rho_n)\ge c\,k^2/n^4$ for all $4\le k\le n$.
\end{enumerate}
\end{mainresult}

So the order in $k$ and $n$ in Theorem~\ref{thm:main} is optimal in every dimension, except that $e_2=e_3=0$ for qubits. For $d\ge3$ the lower bound is also a consequence of \cite[Theorem~25(i)]{Z} on Bose-symmetric states, and we give a short direct proof. Table~\ref{tab:exact} collects these results together with those for diagonal states. Permutation-invariant diagonal states correspond to exchangeable probability distributions on the words of length $n$ over an alphabet of $d$ letters.

\begin{table}[!ht]
\caption{Exact marginals and order of the worst-case error $e_k$ for states with \hyp\ in fixed dimension $d$. The lower bounds are attained by states with a PPT random purification. The measure that represents an exact marginal may differ from the common measure in Theorem~\ref{thm:main}. See Sections~\ref{sec:exact} and~\ref{sec:rates}.}\label{tab:exact}
\centering\tbl
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
States with \hyp & $e_k=0$ & Order of the worst-case error $e_k$ otherwise\\
\midrule
General, $d\ge3$ & $k=1$ & $k^2/n^4$ for $2\le k\le n$\\
General, $d=2$ & $k\le3$ & $k^2/n^4$ for $4\le k\le n$\\
\addlinespace[2pt]
Diagonal, $d\ge5$ & $k=1$ & $k^2/n^4$ for $2\le k\le n$\\
Diagonal, $d=4$ & $k\le2$ & $k^2/n^4$ for $3\le k\le n$\\
Diagonal, $d=3$ & $k\le2$ & between $k^3/n^6$ and $k^2/n^4$ for $3\le k\le n$\\
Diagonal, $d=2$ & all $k$ & \\
\bottomrule
\end{tabular*}
\end{table}

Exactness for three qubits rests on an algebraic fact of independent interest.

\begin{mainresult}[Cubic forms on positive $2\times2$ matrices]\label{thm:cubic}
Let $c$ be a real cubic form on Hermitian $2\times2$ matrices with $c(X)\ge0$ for all $X\succeq0$. Then there are finitely many linear maps $b_j$ from Hermitian $2\times2$ matrices to $\C^2$ with
\[
 c(X)=\sum_jb_j(X)^*\,X\,b_j(X) .
\]
Consequently, a permutation-invariant state $\rho_3$ of three qubits is a mixture of tensor powers $\sigma^{\otimes3}$ if and only if $M_{1,1}\succeq0$.
\end{mainresult}

Being PPT across every cut does not suffice here. There are mixtures of the maximally mixed state, a GHZ state and a W state that are PPT across every cut and violate $M_{1,1}\succeq0$ (Section~\ref{sec:exact}). Bose-symmetric states are different. For three qubits, every Bose-symmetric state that is PPT across every cut is fully separable~\cite{ESBL}. This corresponds to cubic forms that are nonnegative on pure states, see also~\cite{Hildebrand}. For four qubits there are entangled Bose-symmetric states that are PPT across every cut~\cite{TAHKSL}.

\subsection{Growing dimension}

For the full state Theorem~\ref{thm:main} is nontrivial if $d\ll n^{1/11}$. The following result covers much larger dimensions, at the price of a weaker dependence on $n$. Let $\Delta(n,d)$ be the supremum of $e_n(\rho_n)$ over all permutation-invariant states on $(\C^d)^{\otimes n}$ with \hyp, and let $\Delta^{\diag}(n,d)$ be the supremum over diagonal states with \hyp.

\begin{mainresult}[Growing dimension]\label{thm:dimension}
There are absolute constants $C,c,k_0>0$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $d\ge1$ and $n\ge2$ one has $\Delta(n,d)\le C\,d^4(\log n)^2/n$ and $\Delta^{\diag}(n,d)\le C\,d^2(\log n)^2/n$.
\item For $d,n\ge k_0$ one has $\Delta(n,d)\ge c\min\{1,d^6/n^2\}$. If $n\to\infty$ and $d/n^{1/3}\to\infty$, then $\Delta(n,d)\to2$.
\item For $d,n\ge k_0$ one has $\Delta^{\diag}(n,d)\ge c\min\{1,d^3/n^2\}$. If $n\to\infty$ and $d/n^{2/3}\to\infty$, then $\Delta^{\diag}(n,d)\to2$.
\end{enumerate}
The lower bounds in \textup{(ii)} and \textup{(iii)} hold with states that have a PPT random purification.
\end{mainresult}

Theorem~\ref{thm:heat} contains the corresponding upper bounds for all marginals $\rho_k$ with one common measure, and Theorem~\ref{thm:lower} the lower bounds.

\begin{corollary}\label{cor:threshold}
\begin{enumerate}[label=\textup{(\roman*)}]
\item As $n\to\infty$, $\Delta(n,d)\to0$ holds if $d=o(n^{1/4}(\log n)^{-1/2})$ and requires $d=o(n^{1/3})$.
\item If $n\to\infty$, $d/n^{1/3}\to\infty$ and $d\log n/n^{1/2}\to0$, then $\Delta^{\diag}(n,d)\to0$ while $\Delta(n,d)\to2$. Thus diagonal states do not determine the threshold for approximation of the full state.
\item For $d\ge2$ let $C_d$ be the smallest number such that Theorem~\ref{thm:main} holds in dimension $d$ with $C_d$ in place of $C\,d^{22}$. Then $c\,d^6\le C_d\le C\,d^{22}$ with absolute constants $c,C>0$. The lower bound remains true if only states with a PPT random purification are considered.
\end{enumerate}
\end{corollary}
\begin{proof}
Parts (i) and (ii) follow from Theorem~\ref{thm:dimension}. The upper bound in (iii) is Theorem~\ref{thm:main}. At $k=n$ the right side of \eqref{eq:main} is at most $C_d/n^2$. So Theorem~\ref{thm:dimension}(ii) with $n\ge d^3$ gives $C_d\ge c\,d^6$ for $d\ge k_0$. The finitely many smaller dimensions are covered by Theorem~\ref{thm:order} with a smaller constant.
\end{proof}

The gap between the two thresholds in (ii) reflects a count of parameters. A diagonal state can hide correlations in its $d$ populations, a general state in $d^2$ coherences.

\subsection{How many unpaired sites are needed?}

The number of unpaired sites in \hyp\ is optimal at even $n\ge4$. At odd $n$ one unpaired site is enough up to logarithms.

\begin{mainresult}[One unpaired site]\label{thm:oneunpaired}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every even $n\ge4$ there is a diagonal, fully separable, permutation-invariant state of $n$ qubits with $M_{m,r}\succeq0$ for all $r\le1$ and $2m+r\le n$, and with $e_n(\rho_n)\ge\frac12$.
\item For every $d$ there is a constant $C_d'$ with the following property. Let $n=2a+1\ge3$ and let $\rho_n$ be a permutation-invariant state on $(\C^d)^{\otimes n}$ with $M_{a,1}\succeq0$. Then there is a finitely supported probability measure $\mu$ on $\D$ with
\[
 \Big\|\rho_k-\int_\D\sigma^{\otimes k}\,\de\mu(\sigma)\Big\|_1\le C_d'\,\frac{(\log n)^4k^2}{n^4}\qquad\text{for all }1\le k\le n .
\]
\end{enumerate}
\end{mainresult}

For even $n$ one can apply (ii) to $\rho_{n-1}$. So $M_{n/2-1,1}\succeq0$, which is weaker than $M_{n/2-1,2}\succeq0$, already controls all marginals with $k<n$ up to logarithms. The condition with two unpaired sites is needed only to keep the last site. For qubits and odd $n$ the single condition in (ii) is equivalent to \hyp, but for $d\ge3$ and odd $n\ge5$ it is weaker (Proposition~\ref{prop:oddtests}).

\subsection{Relation to earlier work}

\lead{Permutation invariance and partial transposes.}
The order $k/n$ in \eqref{eq:usual} is optimal already for classical exchangeable sequences~\cite{DF}, and it persists for states that are PPT across every cut~\cite{ZB}. Section~\ref{sec:obstructions} recalls the reason. For Bose-symmetric states the situation is different. There positivity of the partial transpose on $\lfloor n/2\rfloor$ sites gives the order $k(k-1)/n^4$ for all marginals up to the full state~\cite{Z}. The random purification channel reduces a problem for permutation-invariant states in dimension $d$ to one for Bose-symmetric states in dimension $d^2$. This does not prove Theorem~\ref{thm:main}, because a state with \hyp\ need not have a PPT random purification (Corollary~\ref{cor:liftF}).

\lead{Moment relaxations.}
Conditions of the form $M_{m,r}\succeq0$ are localizing conditions in the sense of polynomial optimization. They appear in hierarchies for separable states and for the separable rank~\cite{DPS,NOP,GLS}. The relation between separability and truncated moment problems is the subject of~\cite{BBG}. For bipartite Bose-symmetric states the correlation matrix and the partial transpose are closely related~\cite{TG}. Positivity of a flattening differs from the realignment criterion~\cite{CW}, which bounds the trace norm of a rearranged matrix. The fully separable state $\omega_n$ satisfies the latter and violates \hyp.

\lead{Local moment matching.}
The proof of Theorem~\ref{thm:main} matches the moments through order three in a neighborhood of size $1/n$ of every density matrix. This idea is due to Zhao and Gan~\cite{ZG} in polynomial optimization and was used for Bose-symmetric states in \cite{Z}. It improves on the order $n^{-2}$ that was obtained with polynomial kernels~\cite{NOP,FF}. The random purification channel was constructed in~\cite{TWZ}, see also \cite{PSTW,GML,WW}. Hiding random parity equations in states that are PPT across every cut goes back to a construction for Bose-symmetric states in~\cite[Appendix~H]{Z}. Local assignments to constraints were used earlier by Harrow, Natarajan and Wu~\cite{HNW} to obtain gaps for relaxations of separability, with extensions that are invariant under partial transposes.

\subsection{Strategy of the proof and organization}

A permutation-invariant state corresponds to a linear functional $L$ on the polynomials of degree at most $n$ on the affine space of Hermitian matrices of trace one, with $L(X^{\otimes k})=\rho_k$. For a mixture of tensor powers $L$ is integration against $\mu$. Under \hyp\ the functional $L$ is nonnegative on squares and on the slightly larger class of expressions $u(X)^*X^{\otimes r}u(X)$ with $r\le2$, as long as the total degree does not exceed $n$. The aim is to compare $L(f)$ with $\int f\,\de\mu$ for $f(X)=\Tr(WX^{\otimes k})$ and one measure $\mu$.

Localizing near a density matrix and matching moments there costs degree. At $k=n$ no degree is left, since $f$ already uses all of it. Moreover, $L$ may be negative on polynomials that are nonnegative on $\D$. We proceed as follows.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Full degree.} We pass from density matrices to their purifications, which form a sphere. With the reproducing kernel of the sphere we show that $\abs{L(g)}\le(1+n)^{8d^2}\max_\D\abs g$ for every polynomial of degree at most $n$. On the other hand, the part of $f$ above degree $J\asymp n/d^2$ is exponentially small on $\D$ by analyticity, even for $k=n$. So this part can be discarded before anything is multiplied by $f$ (Section~\ref{sec:fulldegree}).
\item \emph{Low degree.} Below degree $J$ we need a bound without loss. We construct a localizing kernel $K_Y(X)$ of width $d^4/n$ around the center $Y$, on which $L$ is nonnegative. The natural kernel is a sum of terms $u(X)^*X^{\otimes r}u(X)$ with up to $d$ unpaired sites. Evaluated at a slightly depolarized $X$ it becomes a sum of such terms with only one, and this suffices (Section~\ref{sec:kernel}).
\item \emph{One measure.} The second unpaired site controls the residual $S=X-P^2$ of a polynomial approximation $P$ of $\sqrt X$. At every center we extend the localized functional to a functional in more variables, in which $S$ becomes a covariance, and match its moments through order three by a random matrix. This defines $\mu$. A cubic Taylor polynomial compares $\int f\de\mu$ with $L(f)$, with fourth-order error (Section~\ref{sec:onemeasure}).
\end{enumerate}

Section~\ref{sec:moments} introduces moment functionals and certificates, and Section~\ref{sec:obstructions} contains the two obstructions mentioned above. Sections~\ref{sec:fulldegree}--\ref{sec:onemeasure} prove Theorem~\ref{thm:main}. They use only Section~\ref{sec:moments} and Appendix~\ref{app:completion}. Section~\ref{sec:heat} treats growing dimension with a heat kernel on purifications, and Section~\ref{sec:odd} combines the two methods at odd $n$. Section~\ref{sec:lift} describes the partial transposes of the random purification. Section~\ref{sec:lower} proves the lower bounds for growing dimension. Sections~\ref{sec:exact} and~\ref{sec:rates} contain the exact cases and the lower bounds in small dimension. Section~\ref{sec:dual} derives the dual certificate, and Section~\ref{sec:open} lists open problems. Appendix~\ref{app:completion} contains the lemma on moment matching, and Appendix~\ref{app:blocks} discusses states on two independently permuted blocks.

\lead{Conventions.}
$C,c>0$ denote absolute constants that may change from line to line. We write $[d]=\{1,\dots,d\}$, $\norm\cdot_\F$ for the Frobenius norm and $\dist_1$ for the distance from a set in trace norm. Inner products are linear in the second argument. Positive matrices are understood to be positive semidefinite.

\section{Moment functionals and certificates}\label{sec:moments}

\subsection{The moment functional}

Let $\A=\{X\in\C^{d\times d}:X=X^*,\ \Tr X=1\}$, a real affine space, and let $\cP_j$ be the space of complex-valued polynomials on $\A$ of degree at most $j$ in real affine coordinates. Polynomials with values in a vector space are understood in the same way.

\begin{lemma}\label{lem:functional}
Let $\rho_n$ be a permutation-invariant state on $(\C^d)^{\otimes n}$. There is a unique linear functional $L$ on $\cP_n$ with $L(\Tr(OX^{\otimes n}))=\Tr(O\rho_n)$ for all operators $O$ on $(\C^d)^{\otimes n}$. It satisfies $L(1)=1$, and
\[
 L\big(\Tr(OX^{\otimes k})\big)=\Tr(O\rho_k)
\]
for all $k\le n$ and all operators $O$ on $k$ sites. If $\rho_n=\sigma^{\otimes n}$, then $L(F)=F(\sigma)$.
\end{lemma}
\begin{proof}
On $\A$ a constant can be written as a power of $\Tr X$. So every monomial of degree at most $n$ is a product of $n$ linear forms $\Tr(G_iX)$, and hence of the form $\Tr(OX^{\otimes n})$. Suppose $\Tr(OX^{\otimes n})=0$ on $\A$. By homogeneity this holds for all Hermitian $X$ with $\Tr X\ne0$, and by continuity for all Hermitian $X$. Polarization shows that the average of $O$ over all permutations of the sites vanishes, so $\Tr(O\rho_n)=0$. Hence $L$ is well defined. The other claims follow with $O\otimes\Id^{\otimes(n-k)}$ in place of $O$.
\end{proof}

We abbreviate the second property to $L(X^{\otimes k})=\rho_k$ and apply $L$ entrywise to vectors and matrices. Since tensor powers span the permutation-invariant operators, one can write
\begin{equation}\label{eq:signed}
 \rho_n=\sum_ic_i\,\sigma_i^{\otimes n},\qquad L(F)=\sum_ic_iF(\sigma_i),
\end{equation}
with finitely many $\sigma_i\in\D$ and real $c_i$ with $\sum_ic_i=1$. The state is a mixture of tensor powers if and only if the $c_i$ can be chosen nonnegative. For a polynomial $g$ we write
\[
 \norm g=\max_{X\in\D}\abs{g(X)} .
\]
This is a norm on $\cP_n$, because $\D$ has nonempty interior in $\A$.

\subsection{Certificates and their degree}

\begin{definition}
For integers $c,r\ge0$ let $\cQ_r(c)$ be the set of all finite sums of functions
\[
 u(X)^*X^{\otimes s}\,u(X),\qquad 0\le s\le r,\quad 2\deg u+s\le c,
\]
where $u:\A\to(\C^d)^{\otimes s}$ is a polynomial vector. We call such a sum a \emph{certificate} of \emph{degree} at most $c$ with at most $r$ \emph{unpaired sites}. Its degree can be larger than the degree of the polynomial that it represents.
\end{definition}

Vectors $u$ with values in $(\C^d)^{\otimes s}\otimes\C^N$ are also allowed, with $X^{\otimes s}$ acting on the first factor, by summing over components. Tensoring the vectors gives
\begin{equation}\label{eq:multiply}
 \cQ_r(c)\cdot\cQ_{r'}(c')\subset\cQ_{r+r'}(c+c') .
\end{equation}
If $u$ depends on a parameter and its coefficients are square integrable, the integral over the parameter is again in $\cQ_r(c)$. Indeed an element of $\cQ_r(c)$ is determined by positive semidefinite Gram matrices of fixed size, one for every $s$, and the integral of positive semidefinite matrices is positive semidefinite.

Every polynomial vector $u:\A\to(\C^d)^{\otimes r}$ of degree at most $m$ has the form $u(X)=\sum_j\Tr(A_jX^{\otimes m})\varphi_j$. Since $\overline{\Tr(AX^{\otimes m})}=\Tr(A^*X^{\otimes m})$ for Hermitian $X$,
\[
 M_{m,r}\Big(\sum_iA_i\otimes\varphi_i,\sum_jA_j\otimes\varphi_j\Big)=L\big(u(X)^*X^{\otimes r}u(X)\big) .
\]
So $M_{m,r}\succeq0$ if and only if $L(u^*X^{\otimes r}u)\ge0$ for all $u$ of degree at most $m$. In other words, if $v_m$ lists the monomials of degree at most $m$ in real coordinates of $\A$, then $M_{m,r}\succeq0$ is equivalent to $L[v_mv_m^\T\otimes X^{\otimes r}]\succeq0$. We conclude that
\begin{equation}\label{eq:Fdual}
 \text{\hyp\ holds if and only if $L\ge0$ on $\cQ_2(n)$.}
\end{equation}
For example, \hyp\ implies $L(\abs q^2\,\Tr(EX)\Tr(GX))\ge0$ for $E,G\succeq0$ and $2\deg q+2\le n$.

\begin{lemma}[Two conditions suffice]\label{lem:two}
Let $n\ge2$. If $n=2a$, then \hyp\ is equivalent to $M_{a,0}\succeq0$ and $M_{a-1,2}\succeq0$. If $n=2a+1$, then \hyp\ is equivalent to $M_{a,1}\succeq0$ and $M_{a-1,2}\succeq0$, and $M_{a,1}\succeq0$ alone is equivalent to $L\ge0$ on $\cQ_1(n)$.
\end{lemma}
\begin{proof}
Let $(\epsilon_j)$ be the standard basis of $\C^d$. As $\Tr X=1$ on $\A$,
\[
 u^*X^{\otimes s}u=\sum_{j\le d}(u\otimes \epsilon_j)^*X^{\otimes(s+1)}(u\otimes \epsilon_j).
\]
So one may add an unpaired site if the degree of the certificate is raised by one. Consider $u^*X^{\otimes s}u$ with $2\deg u+s\le n$. If $n=2a$, then $s=0$ is covered by $M_{a,0}$. For $s\in\{1,2\}$ we have $\deg u\le a-1$, and $M_{a-1,2}$ applies, after adding a site if $s=1$. If $n=2a+1$, then $\deg u\le a$ for $s\le1$ and $M_{a,1}$ applies, after adding a site if $s=0$. For $s=2$ we have $\deg u\le a-1$.
\end{proof}

\subsection{Polynomials in one variable}

By a theorem of Luk\'acs \cite[Theorem~1.21.1]{Szego}, a real polynomial $R$ of degree at most $c$ with $R\ge0$ on $[-1,1]$ has the form
\begin{equation}\label{eq:lukacs}
 R(t)=\sigma_0(t)+(1-t^2)\sigma_1(t)\quad\text{for even $c$},\qquad R(t)=(1+t)\sigma_0(t)+(1-t)\sigma_1(t)\quad\text{for odd $c$},
\end{equation}
where $\sigma_0,\sigma_1$ are sums of squares of real polynomials and every term has degree at most $c$. If the degree of $R$ does not have the parity of $c$, this follows with $1=\frac12(1+t)+\frac12(1-t)$ and $1\pm t=\frac12(1\pm t)^2+\frac12(1-t^2)$. We use \eqref{eq:lukacs} in two ways.

\begin{lemma}[Hermitian contractions]\label{lem:contraction}
Let $H$ be a Hermitian contraction on $\C^d$ and let $R$ be a real polynomial of degree at most $n$ with $R\ge0$ on $[-1,1]$. Then $R(\Tr HX)$ belongs to $\cQ_2(n)$, and to $\cQ_1(n)$ if $n$ is odd. Consequently, if \hyp\ holds, or if $n=2a+1$ and $M_{a,1}\succeq0$, then
\[
 \abs{L(R(\Tr HX))}\le\max_{[-1,1]}\abs R\qquad\text{for all real polynomials $R$ with }\deg R\le n .
\]
\end{lemma}
\begin{proof}
Put $t=\Tr HX$. On $\A$ we have $1\pm t=\Tr[(\Id\pm H)X]$ and $1-t^2=\Tr[((\Id-H)\otimes(\Id+H))X^{\otimes2}]$ with positive semidefinite coefficient matrices. Diagonalizing these shows $1\pm t\in\cQ_1(1)$ and $1-t^2\in\cQ_2(2)$. The first claim follows from \eqref{eq:lukacs} and \eqref{eq:multiply}, with $c=n$. The second follows by applying $L$ to $\max\abs R\pm R$.
\end{proof}

\begin{definition}
A polynomial $A(X)$ with values in the Hermitian operators on $(\C^d)^{\otimes s}$ has a \emph{one-site certificate} of degree $c$ if $u^*(A\otimes\Id_N)u\in\cQ_1(c+2\deg u)$ for all $N$ and all polynomial vectors $u$ with values in $(\C^d)^{\otimes s}\otimes\C^N$.
\end{definition}

If $A$ has a one-site certificate of degree $c$ and $B$ is a polynomial matrix, then $B^*AB$ and $A\otimes B^*B$ have one-site certificates of degree $c+2\deg B$, because $B$ can be absorbed into $u$.

\begin{lemma}[Functions of $X$]\label{lem:matrixcert}
Let $R$ be a real polynomial of degree at most $2m$, $m\ge1$, with $R\ge0$ on $[0,1]$. Then $R(X)$ has a one-site certificate of degree $2m+1$.
\end{lemma}
\begin{proof}
By \eqref{eq:lukacs}, rescaled to $[0,1]$, $R(x)=\sum_ia_i(x)^2+x(1-x)\sum_jb_j(x)^2$ with $\deg a_i\le m$ and $\deg b_j\le m-1$. The terms $a_i(X)^2$ are squares. For the others we use the two identities
\begin{equation}\label{eq:reduction}
 X(\Id-X)=(\Id-X)X(\Id-X)+X(\Id-X)X,\qquad \Id-X=\sum_{i<j}J_{ij}\,\overline X\,J_{ij}^*,\quad J_{ij}=\epsilon_i\epsilon_j^\T-\epsilon_j\epsilon_i^\T .
\end{equation}
The second holds on $\A$ and is checked entrywise, using $\Tr X=1$. Moreover $v^*\overline Xv=\overline v^{\,*}X\overline v$, since this number is real, and complex conjugation of the coefficients of a polynomial vector does not change its degree. So for $w=b_j(X)u$ both $w^*(\Id-X)X(\Id-X)w$ and $w^*X(\Id-X)Xw$ are sums of terms $\tilde u^*X\tilde u$ with $\deg\tilde u\le\deg w+1\le m+\deg u$.
\end{proof}

\section{Two obstructions}\label{sec:obstructions}

We first show what being PPT across every cut fails to exclude, and then why \hyp\ contains conditions with two unpaired sites.

\subsection{Sampling without replacement}

\begin{proposition}\label{prop:population}
Let $n\ge2$ be even and let
\[
 \omega_n=\binom n{n/2}^{-1}\sum_{\abs x=n/2}\ket x\bra x
\]
be the uniform state on the binary words of weight $n/2$, where the weight is the number of ones. It is fully separable and equals all its partial transposes. With $b_n=2^{-n}\binom n{n/2}$ and an absolute constant $c>0$,
\[
 e_2(\omega_n)=\frac1{n-1},\qquad e_n(\omega_n)=2(1-b_n),\qquad e_k(\omega_n)\ge c\,\frac{k-1}n\quad(2\le k\le n).
\]
The same holds in every dimension $d\ge2$ after embedding the two letters into $\C^d$.
\end{proposition}
\begin{proof}
Let $Z=\diag(1,-1)$, extended by zero if $d>2$. The sum of the $n$ copies of $Z$ vanishes on the support of $\omega_n$. Squaring gives $\Tr[\omega_n(Z\otimes Z\otimes\Id)]=-1/(n-1)$, while $\Tr[\sigma^{\otimes2}(Z\otimes Z)]=(\Tr Z\sigma)^2\ge0$. As $\norm Z_\op=1$, this proves $e_2\ge1/(n-1)$. The two-site marginal is $\frac14(\Id-\frac1{n-1}Z\otimes Z)$ on two letters, at distance $1/(n-1)$ from the maximally mixed state of two qubits. For $k=n$ consider the event that the word has weight $n/2$. It has probability $1$ under $\omega_n$ and at most $\max_pp^{n/2}(1-p)^{n/2}\binom n{n/2}=b_n$ under every $\sigma^{\otimes n}$. So $e_n\ge2(1-b_n)$. The state $2^{-n}\Id$ attains this value, because conditioned on the event it equals $\omega_n$.

Now let $2\le k\le n/2$. Let $P_j$ be the probability that the word on $k$ sites of $\omega_n$ has weight $j$, and let $B_j=2^{-k}\binom kj$. Put $a=\lceil k/2\rceil$ and $t=\lfloor\sqrt k/16\rfloor$. Cancelling falling factorials one finds
\[
 \frac{P_a}{B_a}=\prod_{i=0}^{\lfloor k/2\rfloor-1}\frac{n-2i}{n-2i-1},\qquad
 \frac{P_{a+s}/B_{a+s}}{P_{a+s-1}/B_{a+s-1}}=\frac{n/2-a-s+1}{n/2-k+a+s} .
\]
The logarithm of the first ratio is at least $\lfloor k/2\rfloor/n\ge k/(3n)$. For $1\le s\le t$ the numerator of the second is at least $n/8$, and the denominator exceeds it by at most $2s$. So the logarithm of $P_{a+s}/B_{a+s}$ is at least $k/(3n)-16t^2/n\ge k/(4n)$ for $0\le s\le t$. By symmetry $P_j\ge(1+\frac k{4n})B_j$ for all $j$ in $I=[k-a-t,a+t]$. The interval $I$ has probability at least $c$ under $B$. This is clear for bounded $k$. In general the interval of radius $\sqrt k$ around $k/2$ has probability at least $\frac34$ by Chebyshev's inequality, and $I$ contains a fixed fraction of its indices, those with the largest probabilities.

It remains to see that $B$ maximizes the probability of $I$ among all binomial distributions. For $I=[l,k-l]$ with $l\ge1$ the derivative of this probability in the success probability $p$ is $k$ times the difference of the $\Bin(k-1,p)$ probabilities of $l-1$ and of $k-l$. It is positive for $p<\frac12$ and negative for $p>\frac12$. Hence every $\sigma^{\otimes k}$, also for $d>2$, gives the event $I$ at most the probability $B(I)$, and $e_k(\omega_n)\ge2(P(I)-B(I))\ge ck/n$. If $k>n/2$ and $n\ge4$, use that $e_k$ is nondecreasing in $k$. The case $n=2$ is contained in the first part.
\end{proof}

For general $n$ let $j=\lfloor n/2\rfloor$ and $p=j/n$. By the same argument the uniform state on words of weight $j$ has $e_n=2[1-\binom njp^j(1-p)^{n-j}]=2-O(n^{-1/2})$. The first row of Table~\ref{tab:compare} follows with \eqref{eq:usual}, where at odd $n$ and $k<n$ one uses the marginals of $\omega_{n+1}$. The state $\omega_n$ violates already $M_{1,0}\succeq0$.

\subsection{Why two unpaired sites are needed}

The next example cannot be detected on any proper marginal.

\begin{proposition}\label{prop:parity}
Let $n\ge4$ be even. The state $\pi_n=2^{-n}(\Id^{\otimes n}+Z^{\otimes n})$ of $n$ qubits is diagonal and fully separable. It satisfies $M_{m,r}\succeq0$ for all $r\le1$ with $2m+r\le n$, but not $M_{(n-2)/2,2}\succeq0$, and $e_n(\pi_n)\ge\frac12$. The same holds in every dimension $d\ge2$ after an embedding.
\end{proposition}
\begin{proof}
The state $\pi_n$ is the uniform state on the binary words of even weight. Write $X=\frac12(\Id+x\sigma_x+y\sigma_y+z\sigma_z)$ with the Pauli matrices. Then
\[
 L(F)=F(0)+[z^n]F ,
\]
where $[z^n]F$ is the coefficient of $z^n$ in $F$ as a polynomial in $(x,y,z)$. For $\deg q\le n/2$ this gives $L(\abs q^2)=\abs{q(0)}^2+\abs{[z^{n/2}]q}^2\ge0$. If $2\deg u+1\le n$, then the degree of $u^*Xu$ is at most $n-1$, as $n$ is even, and $L(u^*Xu)=\frac12\norm{u(0)}^2\ge0$. On the other hand
\[
 L\big(z^{n-2}\bra{01}X\otimes X\ket{01}\big)=\tfrac14L\big(z^{n-2}(1-z^2)\big)=-\tfrac14 .
\]
Finally let $O=\frac12(Z^{\otimes n}-Z^{\otimes2}\otimes\Id^{\otimes(n-2)})$, a contraction. Then $\Tr O\pi_n=\frac12$, whereas $\Tr O\sigma^{\otimes n}=\frac12(z^n-z^2)\le0$ with $z=\Tr Z\sigma\in[-1,1]$. So $e_n(\pi_n)\ge\frac12$. In dimension $d>2$ embed the two letters and extend $Z$ by zero. Restricting polynomials to the embedded qubit does not increase their degree.
\end{proof}

Proposition~\ref{prop:parity} proves Theorem~\ref{thm:oneunpaired}(i).

\section{Control at full degree}\label{sec:fulldegree}

Theorem~\ref{thm:main} concerns observables on all $n$ sites, and $L$ need not be nonnegative on polynomials that are nonnegative on $\D$. In this section we bound $\abs{L(g)}$ by a power of $n$ times $\norm g$ for all $g\in\cP_n$, and we show that the parts of $\Tr(WX^{\otimes k})$ of high degree are exponentially small on $\D$. Together this allows us to discard them.

Throughout the section $d,n\ge2$, and $L$ is the moment functional of a permutation-invariant state $\rho_n$ with
\begin{equation}\label{eq:either}
 \text{\hyp,\qquad or\qquad $n$ odd and }M_{(n-1)/2,1}\succeq0 .
\end{equation}
In both cases $L\ge0$ on $\cQ_1(n)$ by \eqref{eq:Fdual} and Lemma~\ref{lem:two}. The second case is used only in Sections~\ref{sec:heat} and~\ref{sec:odd}.

\subsection{The purification sphere}

Let $E=\C^{d\times d}$ with the real inner product $\ip YZ=\operatorname{Re}\Tr Y^*Z$. Its real dimension is $D=2d^2$. Let $\Sp$ be the unit sphere of $E$ and put $\pi(Z)=ZZ^*$. The map $\pi:\Sp\to\D$ is onto, and by the polar decomposition the fiber over $X$ is $\{\sqrt X\,U:U\in U(d)\}$. We integrate over $\Sp$ with respect to the uniform probability measure and over $U(d)$ with respect to the normalized Haar measure, and $\nu$ denotes the image of the uniform measure under $\pi$. For an operator $A$ on $\C^d$ let $A_i$ be $A$ acting on the $i$-th factor of $(\C^d)^{\otimes d}$, and let $\omega\in(\C^d)^{\otimes d}$ be an antisymmetric unit vector. If $B$ is Hermitian with eigenvalues $\lambda_1,\dots,\lambda_d$, then
\begin{equation}\label{eq:omega}
 \ip\omega{q(B_1,\dots,B_d)\,\omega}=\frac1{d!}\sum_{\tau\in S_d}q(\lambda_{\tau(1)},\dots,\lambda_{\tau(d)})
\end{equation}
for every polynomial $q$ in $d$ variables. Indeed, in an eigenbasis of $B$ the vector $\omega$ has squared coefficient $1/d!$ on each product of $d$ different basis vectors, and $0$ otherwise.

\begin{lemma}[Zonal averages]\label{lem:zonal}
Let $Y\in\Sp$ and let $p$ be a real polynomial of degree at most $b$. The function
\[
 K_{p,Y}(X)=\int_{U(d)}p\big(\ip Y{\sqrt X\,U}\big)^2\,\de U
\]
on $\D$ is the restriction of a polynomial in $\cQ_d(b)$, which we also denote by $K_{p,Y}$.
\end{lemma}
\begin{proof}
Let $\lambda_i$ be the eigenvalues of $B=Y^*XY$. The numbers $t_i=\sqrt{\lambda_i}$ are the singular values of $Y^*\sqrt X$. By invariance of the Haar measure, the number $\operatorname{Re}\Tr(Y^*\sqrt X\,U)$ has the same distribution as $\sum_ia_it_i$ with $a_i=\operatorname{Re}U_{ii}$, and the distribution of $a=(a_1,\dots,a_d)$ is invariant under sign changes and permutations. For $S\subset[d]$ write $t_S=\prod_{i\in S}t_i$, and similarly for other families. We collect the monomials in $p(\sum_ia_it_i)$ according to the set $S$ of indices that occur with odd exponent,
\begin{equation}\label{eq:parity}
 p\Big(\sum_ia_it_i\Big)=\sum_{S\subset[d]}t_S\,q_{S,a}(t_1^2,\dots,t_d^2),\qquad \abs S+2\deg q_{S,a}\le b\ \text{ if }q_{S,a}\ne0 .
\end{equation}
Averaging the square over the signs of the $a_i$ removes all products of terms with different $S$. So $K_{p,Y}(X)=\sum_S\E_a\,\lambda_S\,q_{S,a}(\lambda_1,\dots,\lambda_d)^2$. This is invariant under permutations of the $\lambda_i$. Averaging over these and using \eqref{eq:omega} we obtain
\begin{equation}\label{eq:zonalcert}
 K_{p,Y}(X)=\sum_{S\subset[d]}\E_a\,\ip{v_{S,a}}{B_S\,v_{S,a}},\qquad v_{S,a}=q_{S,a}(B_1,\dots,B_d)\,\omega .
\end{equation}
Since $B_i=Y_i^*X_iY_i$, the summand is $w^*X_Sw$ with the polynomial vector $w=Y_Sv_{S,a}$ of degree at most $(b-\abs S)/2$. Expanding the factors outside $S$ in a basis gives terms $u^*X^{\otimes\abs S}u$ of degree at most $b$.
\end{proof}

For $\abs S>2$ the terms in \eqref{eq:zonalcert} need not be nonnegative under $L$. In this section we only bound their absolute value. In Section~\ref{sec:kernel} we obtain nonnegativity after slightly depolarizing $X$.

\subsection{Descent to density matrices}

Let $\Pi_{2j}$ be the orthogonal projection in $L^2(\Sp)$ onto the restrictions of even polynomials of degree at most $2j$. On $\Sp$ these are the homogeneous polynomials of degree $2j$. So the dimension of this space is
\begin{equation}\label{eq:Nj}
 N_j=\binom{D-1+2j}{D-1}\le(1+2j)^{D-1} .
\end{equation}
The reproducing kernel of the space is invariant under rotations. Hence it has the form $\zeta_j(\ip ZY)$ with an even polynomial $\zeta_j$ of degree at most $2j$. Its value on the diagonal is $\zeta_j(1)=N_j$, and $\abs{\zeta_j}\le N_j$ on $[-1,1]$ by the Cauchy--Schwarz inequality. With the Chebyshev polynomials $T_\ell(\cos\theta)=\cos\ell\theta$ we expand
\begin{equation}\label{eq:zetacheb}
 \zeta_j=\sum_{\ell=0}^jc_\ell T_{2\ell},\qquad\abs{c_\ell}\le2N_j .
\end{equation}

\begin{lemma}[Descent]\label{lem:descent}
For every continuous function $g$ on $\D$ there is a polynomial $[g]_j\in\cP_j$ with $\Pi_{2j}(g\circ\pi)=[g]_j\circ\pi$, and
\begin{equation}\label{eq:descent}
 [g]_j(X)=\sum_{\ell=0}^jc_\ell\int_\Sp\big(2K_{T_\ell,Y}(X)-1\big)\,g(\pi(Y))\,\de Y .
\end{equation}
If $g\in\cP_j$, then $[g]_j=g$.
\end{lemma}
\begin{proof}
The projection $\Pi_{2j}$ commutes with multiplication by unitaries from the right. So $\Pi_{2j}(g\circ\pi)$ is constant on the fibers of $\pi$. Its value on the fiber over $X$ is the average of $\int\zeta_j(\ip Y{\sqrt X\,U})\,g(\pi(Y))\de Y$ over $U$, and \eqref{eq:descent} follows from \eqref{eq:zetacheb} and $T_{2\ell}=2T_\ell^2-1$. By Lemma~\ref{lem:zonal} the right side is a polynomial of degree at most $j$. If $g\in\cP_j$, then $g\circ\pi$ is an even polynomial of degree at most $2j$ and is fixed by $\Pi_{2j}$.
\end{proof}

\subsection{The diagonal of the reproducing kernel}

\begin{lemma}\label{lem:gram}
Let $h\in\{0,1\}$ and $2a+h\le n$. For polynomial vectors $u,v$ of degree at most $a$ with values in $(\C^d)^{\otimes h}\otimes\C^N$,
\[
 \big|L\big(u^*(X^{\otimes h}\otimes\Id)\,v\big)\big|\le N_a\,\norm u_{L^2(\nu)}\,\norm v_{L^2(\nu)} .
\]
\end{lemma}
\begin{proof}
Let $(p_i)$ be an orthonormal basis of the real polynomials of degree at most $a$ in $L^2(\nu)$. By Lemma~\ref{lem:descent} the function $\int\zeta_a(\ip{\sqrt X\,U}{\sqrt{X'}})\,\de U$ is the reproducing kernel of this space, so it equals $\sum_ip_i(X)p_i(X')$. On the diagonal,
\[
 \sum_ip_i(X)^2=\int_{U(d)}\zeta_a(\Tr H_UX)\,\de U,\qquad H_U=\tfrac12(U+U^*) .
\]
This is an identity of polynomials on $\A$. Since $H_U$ is a Hermitian contraction and $2a\le n$, Lemma~\ref{lem:contraction} gives $\sum_iL(p_i^2)\le N_a$. The block matrix $[L(p_ip_jX^{\otimes h})]_{ij}$ is positive semidefinite, because $L\ge0$ on $\cQ_1(n)$. Its trace is $\sum_iL(p_i^2)\le N_a$, so its operator norm is at most $N_a$, also after tensoring with an identity. The claim follows by expanding $u$ and $v$ in the basis $(p_i)$.
\end{proof}

\begin{proposition}[Polynomial loss]\label{prop:loss}
Under \eqref{eq:either} we have $\abs{L(g)}\le(1+n)^{8d^2}\,\norm g$ for all $g\in\cP_n$.
\end{proposition}
\begin{proof}
We first bound $L(K_{T_\ell,Y})$ for $\ell\le n$. Let $X\in\D$. In the notation of Lemma~\ref{lem:zonal} with $p=T_\ell$ we have $\sum_it_i=\norm{Y^*\sqrt X}_1\le\norm Y_\F\norm{\sqrt X}_\F=1$. The average of $\eta_S\,T_\ell(\sum_ia_i\eta_it_i)$ over independent signs $\eta_i$ equals $t_S\,q_{S,a}(t_1^2,\dots,t_d^2)$. For $i\in S$ the average over $\eta_i$ is half a difference. So this number is $\prod_{i\in S}a_it_i$ times a mean of values of $T_\ell^{(\abs S)}$ on $[-1,1]$. Since $T_\ell'=\ell\sum_{i=0}^{\ell-1}T_{\abs{\ell-1-2i}}$, every differentiation increases the sum of the absolute values of the Chebyshev coefficients by at most a factor $\ell^2$. Hence
\begin{equation}\label{eq:qbound}
 \abs{q_{S,a}(t_1^2,\dots,t_d^2)}\le\max_{[-1,1]}\abs{T_\ell^{(\abs S)}}\le\ell^{2\abs S},
\end{equation}
first for positive $t_i$ and then by continuity. The bound does not change if the $t_i$ are permuted. By \eqref{eq:omega} the vector $v=v_{S,a}$ in \eqref{eq:zonalcert} satisfies $\norm{v(X)}\le\ell^{2\abs S}$ for $X\in\D$.

Split $S=A\sqcup A'\sqcup C$ with $\abs A=\abs{A'}$ and $\abs C=h\le1$. Then $\ip v{B_Sv}=\ip{B_Av}{B_C\,B_{A'}v}$. The vectors $B_Av$ and $B_{A'}v$ have degree at most $e=\deg q_{S,a}+\abs A$ with $2e+h\le\ell\le n$, and on $\D$ their norm is at most $\ell^{2\abs S}$ because $\norm B_\op\le1$. If $C=\{i\}$, we write $B_i=Y_i^*X_iY_i$ and move $Y_i$ to the vectors. Lemma~\ref{lem:gram} gives $\abs{L(\ip v{B_Sv})}\le N_{\lfloor n/2\rfloor}\,\ell^{4\abs S}$, and summing over $S$
\[
 \abs{L(K_{T_\ell,Y})}\le N_{\lfloor n/2\rfloor}(1+n^4)^d .
\]
Now let $g\in\cP_n$ and apply $L$ to \eqref{eq:descent} with $j=n$, where the left side is $g$. We obtain
\begin{equation}\label{eq:lossexplicit}
 \abs{L(g)}\le2(n+1)N_n\big(2N_{\lfloor n/2\rfloor}(1+n^4)^d+1\big)\norm g .
\end{equation}
By \eqref{eq:Nj} and $1+2n\le(1+n)^{3/2}$ the factor is at most $(1+n)^{e}$ with $e=\frac52D+4d+\frac15\le8d^2$.
\end{proof}

\subsection{Truncation at a lower degree}

Let $W$ be a Hermitian contraction on $k$ sites and $f(X)=\Tr(WX^{\otimes k})$. For $Z\in\Sp$ and a unit vector $V\in E$ with $\ip ZV=0$ consider the great circle $Z(t)=Z\cos t+V\sin t$. The function $t\mapsto f(\pi(Z(t)))$ continues to the entire function $\Tr[W(Z(t)Z(\bar t)^*)^{\otimes k}]$. For $t=u+iv$ we have $Z(t)=\cosh v\,Z(u)+i\sinh v\,Z'(u)$, hence $\norm{Z(t)}_\F^2+\norm{Z(\bar t)}_\F^2=2\cosh2v$ and
\begin{equation}\label{eq:circle}
 \big|\Tr\big[W(Z(t)Z(\bar t)^*)^{\otimes k}\big]\big|\le\norm{Z(t)Z(\bar t)^*}_1^k\le(\cosh2v)^k\le e^{2kv^2} .
\end{equation}
The same holds for rectangular matrices $Z$ and $V$.

\begin{lemma}[Truncation]\label{lem:truncation}
Let $f(X)=\Tr(WX^{\otimes k})$ with a Hermitian contraction $W$. For all $j\ge0$
\[
 \norm{f-[f]_j}\le2k\,(1+N_j)\exp\Big(-\frac{(j+1)^2}{2k}\Big),
\]
and $[f]_j=f$ if $j\ge k$.
\end{lemma}
\begin{proof}
Let $j<k$, fix $Z\in\Sp$ and let $\varphi(t)$ be the average of $f(\pi(Z\cos t+V\sin t))$ over all unit vectors $V$ with $\ip ZV=0$. This is a trigonometric polynomial of degree at most $2k$, even in $t$ and $\pi$-periodic, so $\varphi(t)=\sum_{\ell=0}^k\varphi_\ell\cos2\ell t$. For $\ell\ge1$ we shift the contour in the Fourier integral of $\varphi_\ell$ by $-iv$ with $v=\ell/2k$. By \eqref{eq:circle} this gives $\abs{\varphi_\ell}\le2\exp(2kv^2-2\ell v)=2e^{-\ell^2/2k}$. With $\psi(t)=\sum_{\ell\le j}\varphi_\ell\cos2\ell t$ we get
\[
 \abs{\varphi(t)-\psi(t)}\le2k\,e^{-(j+1)^2/2k}=:\delta_j .
\]
Now $\psi(t)=q(\cos t)$ with an even polynomial $q$ of degree at most $2j$. The function $q(\ip ZY)$ of $Y\in\Sp$ is reproduced by $\zeta_j$, so $\int\zeta_j(\ip ZY)\,q(\ip ZY)\de Y=q(1)=\psi(0)$. With the angle $\theta$ between $Z$ and $Y$ we obtain
\[
 f(\pi(Z))-\Pi_{2j}(f\circ\pi)(Z)=\big(\varphi(0)-\psi(0)\big)-\int_\Sp\zeta_j(\cos\theta)\,\big(\varphi(\theta)-\psi(\theta)\big)\de Y .
\]
The right side is at most $(1+N_j)\,\delta_j$ in absolute value.
\end{proof}

At $j\asymp n/d^2$ and $k=n$ the truncation error is at most $e^{-cn/d^4}$ up to powers of $n$. For large $n$ this compensates the loss in Proposition~\ref{prop:loss}.

\section{A positive localizing kernel}\label{sec:kernel}

We construct polynomials $\widetilde K_Y(X)$ of degree proportional to $n$ that are concentrated near $X=\pi(Y)$ and satisfy $L(\widetilde K_Y\,\abs q^2)\ge0$ for polynomials $q$ of degree proportional to $n$. We continue to assume \eqref{eq:either} and use the conditions with two unpaired sites only where this is stated.

\subsection{Two approximations}

\begin{lemma}[Concentration]\label{lem:concentration}
Let $b\ge D$. There is a real polynomial $p_b$ of degree at most $b$ such that for every $Z\in\Sp$, with $\theta=\arccos\ip ZY\in[0,\pi]$,
\[
 \int_\Sp p_b(\ip ZY)^2\,\de Y=1,\qquad\int_\Sp\theta^j\,p_b(\ip ZY)^2\,\de Y\le\Big(\frac{CD}b\Big)^j\quad(1\le j\le4).
\]
\end{lemma}
\begin{proof}
Put $h=\lfloor b/D\rfloor\ge1$ and $N=2h+1$, and let $F(\theta)=\frac1N\sum_{\abs i\le h}\cos i\theta$. Take $p_b(\cos\theta)$ proportional to $F(\theta)^D$. The angle $\theta$ has density proportional to $\sin^{D-2}\theta$, so we have to compare the integrals $I_j=\int_0^\pi\theta^jF^{2D}\sin^{D-2}\theta\,\de\theta$. We have $\abs F\le\min\{1,\pi/(N\theta)\}$ on $[0,\pi]$, and $F\ge1-N^2\theta^2/24$. The part of $I_0$ with $\frac12\le N\theta\le1$ gives $I_0\ge c_1^DN^{-(D-1)}$. For a constant $A\ge1$ the part of $I_j$ with $N\theta\ge A$ is at most
\[
 \pi^{2D}N^{-2D}\int_{A/N}^\infty\theta^{j-D-2}\,\de\theta\le A^{j-1}\Big(\frac{\pi^2}A\Big)^DN^{-(D-1)-j},
\]
because $D\ge8$. For $A=\pi^2/c_1$ this is at most $A^{j}N^{-j}I_0$. The remaining part is at most $(A/N)^jI_0$. Finally $N\ge b/D$.
\end{proof}

\begin{lemma}[Square root with nonnegative residual]\label{lem:sqrt}
For every integer $m\ge1$ there is a real polynomial $p$ of degree at most $m$ with
\[
 \abs{\sqrt x-p(x)}\le\frac Cm,\qquad 0\le x-p(x)^2\le\frac C{m^2}\qquad(0\le x\le1).
\]
\end{lemma}
\begin{proof}
Convolve the function $\sgn(\cos t)$ on the circle with the probability density proportional to $\abs{\sum_{j=0}^{m-1}e^{ijt}}^4$ (the Jackson kernel), whose second moment is at most $C/m^2$. The result is even in $t$ and changes sign under $t\mapsto t+\pi$. So it has the form $q(\cos t)$ with an odd polynomial $q$ of degree at most $2m-1$, and $\abs q\le1$ on $[-1,1]$. Since $\abs{\cos(t+s)-\cos t}\le\abs s$, a shift by less than $u=\cos t>0$ does not change the sign of $\cos t$. By Chebyshev's inequality $0\le1-q(u)\le\min\{2,C/(mu)^2\}$. The polynomial $p(x)=\sqrt x\,q(\sqrt x)$ has degree at most $m$. With $u=\sqrt x$ we have $\sqrt x-p(x)=u(1-q(u))$ and $x-p(x)^2=u^2(1-q(u)^2)$, and the claims follow.
\end{proof}

For $p$ as in Lemma~\ref{lem:sqrt} the matrix $P=p(X)$ and the residual $S=X-P^2$ are polynomials in $X$ of degree at most $m$ and $2m$. By Lemma~\ref{lem:matrixcert}
\begin{equation}\label{eq:Scert}
 S\text{ has a one-site certificate of degree }2m+1 .
\end{equation}

\subsection{Depolarizing to save unpaired sites}

The certificate of $K_{p,Y}$ in Lemma~\ref{lem:zonal} contains the tensor powers $X^{\otimes r}$ with $r\le d$, while \hyp\ covers only $r\le2$. If $X$ is replaced by a slightly depolarized matrix, one unpaired site suffices. The reason is that $X$ is a square up to a small residual, and a small multiple of the identity absorbs products of several residuals.

Let $s\ge1$ be an integer. Apply Lemma~\ref{lem:sqrt} with degree $s$ and write $X=P_s^2+S_s$ with $0\le S_s\le\delta\Id$ on $\D$, where $\delta=C/s^2>0$. Put
\begin{equation}\label{eq:shift}
 \varepsilon=2d\delta,\qquad X'=\frac{X+\varepsilon\Id}{1+d\varepsilon} .
\end{equation}
On $\D$ the map $X\mapsto X'$ is a depolarizing channel. It is affine and maps $\D$ into itself.

\begin{lemma}\label{lem:shift}
For $1\le r\le d$ the matrix $(X')^{\otimes r}$ has a one-site certificate of degree $4sr+1$. Consequently, for $Y\in\Sp$ and a real polynomial $p$ of degree at most $b$, the polynomial $X\mapsto K_{p,Y}(X')$ belongs to $\cQ_1(b+4ds+1)$. As a polynomial in $X$ it has degree at most $b$.
\end{lemma}
\begin{proof}
Write $S$ for $S_s=R(X)$. The polynomial $\delta^2-R(x)^2$ has degree at most $4s$ and is nonnegative on $[0,1]$. So $\delta^2\Id-S^2$ has a one-site certificate of degree $4s+1$ by Lemma~\ref{lem:matrixcert}. For $Q=S^{\otimes j}$, $1\le j\le d$, we telescope
\[
 \delta^{2j}\Id-Q^2=\sum_{i=1}^j(S^2)^{\otimes(i-1)}\otimes(\delta^2\Id-S^2)\otimes(\delta^2\Id)^{\otimes(j-i)} .
\]
Every summand has only one factor that is not a square, so the sum has a one-site certificate of degree $4sj+1$. The same is true for $\delta^j\Id+Q$, since
\[
 2\delta^j(\delta^j\Id+Q)=(\delta^j\Id+Q)^2+(\delta^{2j}\Id-Q^2) .
\]
For $1\le t\le d$ expand $(\varepsilon\Id+S)^{\otimes t}$ over the subsets of factors that carry $S$. For a subset of size $j\ge1$ replace the product of these factors by itself plus $\delta^j\Id$. The multiple of the identity that remains is
\[
 \varepsilon^t-\sum_{j=1}^t\binom tj\varepsilon^{t-j}\delta^j=\varepsilon^t\big[2-(1+\delta/\varepsilon)^t\big]\ge0,
\]
because $(1+\frac1{2d})^d\le e^{1/2}$. Hence $(\varepsilon\Id+S)^{\otimes t}$ has a one-site certificate of degree $4st+1$. Finally expand $(X+\varepsilon\Id)^{\otimes r}=(P_s^2+(\varepsilon\Id+S))^{\otimes r}$ over the $t$ factors that carry $\varepsilon\Id+S$. The other factors are squares and add $2s(r-t)$ to the degree. The term with $t=0$ is a square. This proves the first claim.

By Lemma~\ref{lem:zonal}, $K_{p,Y}(X')$ is a sum of terms $u(X')^*(X')^{\otimes r}u(X')$ with $r\le d$ and $2\deg u+r\le b$, and $u(X')$ has the same degree as $u$. For $r\ge1$ the degree of the certificate is at most $2\deg u+4sr+1\le b+4ds+1$. For $r=0$ the term is a square of degree at most $b$.
\end{proof}

\subsection{Control without loss at low degree}

From now on we assume $n\ge C_*d^4$ with a sufficiently large absolute constant $C_*$, chosen after the constant $c_0$ in Lemma~\ref{lem:lowdegree}, and we fix
\begin{equation}\label{eq:sparam}
 s=\lfloor n/(32d)\rfloor,\qquad\text{so that}\quad\varepsilon\le\frac{Cd^3}{n^2}.
\end{equation}
For $D\le b\le n/2$ let
\[
 \widetilde K_{b,Y}(X)=K_{p_b,Y}(X')
\]
with $p_b$ from Lemma~\ref{lem:concentration}. For $X\in\D$ this is nonnegative, and $\int\widetilde K_{b,Y}(X)\de Y=1$. The last identity extends to $\A$. By Lemma~\ref{lem:shift}
\begin{equation}\label{eq:kernelcert}
 \widetilde K_{b,Y}\in\cQ_1(b+4ds+1),\qquad b+4ds+1\le b+\tfrac n8+1 ,
\end{equation}
and in particular $L(\widetilde K_{b,Y})\ge0$. For $X\in\D$ the matrices $X$ and $X'$ commute, so
\begin{equation}\label{eq:shiftdist}
 \norm{\sqrt X-\sqrt{X'}}_\F^2\le\norm{X-X'}_1\le2d\varepsilon\le\frac{Cd^4}{n^2} .
\end{equation}

\begin{lemma}\label{lem:lowdegree}
There is an absolute constant $c_0\in(0,\frac14]$ such that $J=\lfloor c_0n/d^2\rfloor$ satisfies
\[
 \abs{L(g)}\le2\norm g\qquad\text{for all }g\in\cP_J .
\]
\end{lemma}
\begin{proof}
Let $B=\lfloor n/2\rfloor$ and $(\cT g)(X)=\int_\Sp\widetilde K_{B,Y}(X)\,g(\pi(Y))\,\de Y$. Positivity of $L(\widetilde K_{B,Y})$ gives
\begin{equation}\label{eq:averager}
 \abs{L(\cT g)}\le\int_\Sp L(\widetilde K_{B,Y})\,\abs{g(\pi(Y))}\,\de Y\le\norm g .
\end{equation}
We claim that $\cT$ maps $\cP_J$ into itself. At $X'=\pi(Z)$ the value of $\cT g$ is $\int p_B(\ip ZY)^2g(\pi(Y))\de Y$, by invariance under right multiplication. Integral operators with kernels that depend only on $\ip ZY$ commute with each other. So this function of $Z$ is fixed by $\Pi_{2J}$ if $g\in\cP_J$. It is also constant on the fibers of $\pi$. By Lemma~\ref{lem:descent} it equals $h(\pi(Z))$ with $h\in\cP_J$. Hence $(\cT g)(X)=h(X')$, which proves the claim since $X\mapsto X'$ is affine.

Let $g\in\cP_J$. On great circles $g\circ\pi$ is a trigonometric polynomial of degree at most $2J$, so by Bernstein's inequality it changes by at most $2J\theta\norm g$ along an arc of length $\theta$. We move from $\sqrt X$ to $\sqrt{X'}$, whose angular distance is at most $2\,\norm{\sqrt X-\sqrt{X'}}_\F$, and then average around $\sqrt{X'}$. By \eqref{eq:shiftdist} and Lemma~\ref{lem:concentration}
\[
 \norm{g-\cT g}\le2J\Big(\frac{Cd^2}n+\frac{CD}B\Big)\norm g\le Cc_0\norm g .
\]
For small $c_0$ this is at most $\frac12\norm g$. Then $\cT$ is invertible on $\cP_J$, the inverse has norm at most $2$, and \eqref{eq:averager} applied to $\cT^{-1}g$ gives the claim.
\end{proof}

\subsection{Localization}

With $J$ from Lemma~\ref{lem:lowdegree} we fix
\begin{equation}\label{eq:bm}
 b=\lfloor J/2\rfloor,\qquad m=\lfloor J/16\rfloor,\qquad \widetilde K_Y=\widetilde K_{b,Y} .
\end{equation}
Since $n\ge C_*d^4$ we have $b\ge D$ and $m\ge1$. Let $p$ be the polynomial of Lemma~\ref{lem:sqrt} of degree $m$, and let $P=p(X)$ and $S=X-P^2$. Here $X$ is not depolarized. For $Y\in\Sp$ let $C_Y=(YY^*)^{1/2}$, which satisfies $\norm{C_Y}_\F=1$.

\begin{lemma}\label{lem:localization}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\deg q\le2m$, then $L(\widetilde K_Y\,\abs q^2)\ge0$.
\item Assume \hyp. If $u$ is a polynomial vector of degree at most $m$, then $L(\widetilde K_Y\,u^*Su)\ge0$.
\item For all $X\in\D$
\[
 \int_\Sp\widetilde K_Y(X)\Big(\norm{P(X)-C_Y}_\F^4+d^2\norm{S(X)}_\F^2\Big)\de Y\le\frac{C\,d^{16}}{n^4} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Note that $b+4m\le J\le n/4$. The polynomial in (i) belongs to $\cQ_1(b+4ds+1+4m)$ and the one in (ii), by \eqref{eq:Scert} and \eqref{eq:multiply}, to $\cQ_2(b+4ds+1+4m+1)$. Both degrees are at most $n$.

(iii) Let $X\in\D$. By Lemma~\ref{lem:sqrt}
\[
 \norm{P-\sqrt X}_\F\le\frac{Cd^{1/2}}m\le\frac{Cd^{5/2}}n,\qquad\norm S_\F^2\le\frac{Cd}{m^4}\le\frac{Cd^9}{n^4} .
\]
We use the inequality $\norm{(ZZ^*)^{1/2}-(YY^*)^{1/2}}_\F\le\sqrt2\,\norm{Z-Y}_\F$ of Araki and Yamagami~\cite{AY}. With $Z=\sqrt{X'}\,U$ and the angle $\theta$ between $Z$ and $Y$ it gives $\norm{\sqrt{X'}-C_Y}_\F\le\sqrt2\,\theta$. Together with \eqref{eq:shiftdist}
\[
 \norm{P-C_Y}_\F\le\frac{Cd^{5/2}}n+\frac{Cd^2}n+\sqrt2\,\theta .
\]
We raise this to the fourth power, multiply by $p_b(\ip ZY)^2$ and integrate over $U$ and $Y$. By Lemma~\ref{lem:concentration} the last term contributes at most $(CD/b)^4\le Cd^{16}/n^4$. The other contributions are smaller.
\end{proof}

\section{One measure for all marginals}\label{sec:onemeasure}

We now turn localized functionals into a measure. We state the construction for a general family of localizing kernels, because Section~\ref{sec:odd} uses it with a different one.

\subsection{From localization to a measure}

\begin{proposition}\label{prop:rounding}
Let $d\ge2$, let $J\le n$ and $m\ge1$ be integers, and let $L$ be a linear functional on $\cP_n$ that is real on real polynomials. Let $p$ be a real polynomial of degree at most $m$ with $x-p(x)^2\ge0$ on $[0,1]$, and put $P=p(X)$, $S=X-P^2$. Let $(\Omega,\de\omega)$ be a measure space. For $\omega\in\Omega$ let $C_\omega\succeq0$ be a $d\times d$ matrix with $\norm{C_\omega}_\F=1$, and let $K_\omega(X)$ be a real polynomial of degree at most $J-4m$ with $K_\omega\ge0$ on $\D$. Assume that $C_\omega$ is measurable and that the coefficients of $K_\omega$ are integrable in $\omega$. Suppose that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{L(g)}\le2\norm g$ for all $g\in\cP_J$,
\item $L(K_\omega\abs q^2)\ge0$ if $\deg q\le2m$, and $L(K_\omega u^*Su)\ge0$ for polynomial vectors $u$ with $\deg u\le m$,
\item $\displaystyle\int_\Omega K_\omega(X)\Big(\norm{P(X)-C_\omega}_\F^4+d^2\norm{S(X)}_\F^2\Big)\de\omega\le\err$ for all $X\in\D$.
\end{enumerate}
Let $N(X)=\int K_\omega(X)\de\omega$. Then there is a positive measure $\mu$ with finite support in $\D$ such that $\int\sigma\,\de\mu(\sigma)=L(NX)$, and such that for every $k\ge1$ and every Hermitian contraction $W$ on $k$ sites there is $A\in\cP_J$ with
\begin{equation}\label{eq:rounding}
 \Big|\int f\,\de\mu-L(A)\Big|\le C\,d^6k^2\,\err,\qquad\norm{Nf-A}\le C\,k^2\,\err,\qquad f(X)=\Tr(WX^{\otimes k}) .
\end{equation}
The constant $C$ is absolute.
\end{proposition}

The measure does not depend on $k$ and $W$. The first estimate in \eqref{eq:rounding} concerns the random matrices that define $\mu$, the second one density matrices $X\in\D$. Both use the same Taylor polynomial, which we introduce first.

\step{Step 1: a Taylor polynomial.}
Let $f(X)=\Tr(WX^{\otimes k})$ be as in the proposition. For a complex matrix $T$ with $d$ rows put
\[
 G(T)=\norm T_\F^2\,f\big(\sigma(T)\big),\qquad\sigma(T)=\frac{TT^*}{\norm T_\F^2},\qquad G(0)=0 .
\]
Fix $C_0\succeq0$ of size $d\times d$ with $\norm{C_0}_\F=1$, and consider $T=[C_0+H,V]$ with a Hermitian matrix $H$ and additional columns $V$. Then $TT^*=C_0^2+A_1+A_2$ with $A_1=C_0H+HC_0$ and $A_2=H^2+VV^*$. With $g(M)=\Tr(WM^{\otimes k})(\Tr M)^{1-k}$ we have $G(T)=g(TT^*)$. So the Taylor polynomial of $G$ of degree three at $[C_0,0]$ is a function $\cJ_{C_0}(H,VV^*)$ of $H$ and $VV^*$, namely
\begin{equation}\label{eq:cubic}
 \cJ_{C_0}(H,Q)=g+\de g[A_1+A_2]+\tfrac12\de^2g[A_1,A_1]+\de^2g[A_1,A_2]+\tfrac16\de^3g[A_1,A_1,A_1],\qquad A_2=H^2+Q,
\end{equation}
with derivatives of $g$ at $C_0^2$. It is linear in $Q$ with coefficients of degree at most one in $H$, and it does not depend on the number of additional columns.

\begin{lemma}\label{lem:taylor}
There is an absolute constant $C$ with
\[
 \big|G([C_0+H,V])-\cJ_{C_0}(H,VV^*)\big|\le C\,k^2\big(\norm H_\F^2+\norm V_\F^2\big)^2
\]
for all $C_0$, $H$, $V$ as above and all $k\ge1$.
\end{lemma}
\begin{proof}
Let $T_0=[C_0,0]$ and let $T_0+tT_1$ be a displaced matrix with $t\ge0$ and a unit vector $T_1=\alpha T_0+\beta T_2$, where $T_2$ is a unit vector orthogonal to $T_0$ in the real sense and $\alpha^2+\beta^2=1$. For $\abs t\le\frac12$ the normalized matrix lies on the great circle through $T_0$ and $T_2$ at the angle $\varphi(t)=\arctan(\beta t/(1+\alpha t))$, and
\[
 G(T_0+tT_1)=(1+2\alpha t+t^2)\,F(\varphi(t)),\qquad F(\varphi)=f(\pi(T_0\cos\varphi+T_2\sin\varphi)) .
\]
By \eqref{eq:circle} and Cauchy's estimate on discs of radius $k^{-1/2}$ we have $\abs{F^{(j)}}\le j!\,e^2k^{j/2}$ on the real line. The first four derivatives of $\varphi$ are bounded for $\abs t\le\frac12$. So the fourth derivative of $t\mapsto G(T_0+tT_1)$ is at most $Ck^2$ there, and Taylor's theorem proves the claim for $t\le\frac12$. The Taylor coefficients of order $j\le3$ at $t=0$ are at most $Ck^{j/2}$. For $t>\frac12$ we use this and $\abs{G(T_0+tT_1)}\le(1+t)^2$.
\end{proof}

\step{Step 2: finitely many centers.}
The coefficients in $X$ of $K_\omega(X)\,w(C_\omega)$, where $w$ runs over the monomials of degree at most four in the entries of $C_\omega$, span a finite-dimensional space of integrable functions on $\Omega$. By the theorem of Richter and Tchakaloff~\cite{Richter,BT} the integral over $\Omega$ agrees on this space with a finite sum $\sum_iw_i\,\delta_{\omega_i}$ with $w_i>0$. This replacement changes neither $N$ nor the left side of (c). So we may assume that $\de\omega$ is a finite sum of point masses.

\step{Step 3: an extension of the localized functionals.}
Fix $\omega$ and write $K=K_\omega$, $C_0=C_\omega$, $H=P-C_0$ and $L_\omega(g)=L(Kg)$ for $\deg g\le4m$. We introduce independent variables. Let $h\in\R^{d^2}$ be the coordinates of a Hermitian matrix in an orthonormal basis with respect to the Frobenius norm, let $w\in\C^d$ be an auxiliary column, and let $z=(\operatorname{Re}w,\operatorname{Im}w)\in\R^{2d}$. If $w$ is random with $\E ww^*=S$ and $\E ww^\T=0$, then
\[
 \E zz^\T=B:=\frac12\begin{pmatrix}\operatorname{Re}S&-\operatorname{Im}S\\\operatorname{Im}S&\operatorname{Re}S\end{pmatrix} .
\]
Guided by this we define a linear functional $\Gamma_\omega$ on polynomials of degree at most $4$ in $(h,z)$. It vanishes on polynomials that are odd in $z$, and
\begin{equation}\label{eq:extension}
 \Gamma_\omega(a(h))=L_\omega(a(H)),\qquad\Gamma_\omega\big(a'(h)\,zz^\T\big)=L_\omega\big(a'(H)B\big),\qquad\Gamma_\omega(z^{\otimes4})=L_\omega(\norm B_\F^2)\,\E\,\gamma^{\otimes4}
\end{equation}
for $\deg a\le4$ and $\deg a'\le2$, where $\gamma$ is a standard Gaussian vector in $\R^{2d}$ and $a(H)$ is evaluated at the coordinates of $H(X)$. All arguments of $L_\omega$ have degree at most $4m$. By construction
\begin{equation}\label{eq:wwS}
 \Gamma_\omega\big(a'(h)\,ww^*\big)=L_\omega\big(a'(H)\,S\big)\qquad(\deg a'\le2).
\end{equation}

\begin{lemma}\label{lem:extension}
We have $\Gamma_\omega(q^2)\ge0$ for every real polynomial $q$ of degree at most two in $(h,z)$, and
\[
 \Gamma_\omega\big((\norm h^2+\norm z^2)^2\big)\le6\,L_\omega\big(\norm H_\F^4+d^2\norm S_\F^2\big) .
\]
\end{lemma}
\begin{proof}
Write $q=a(h)+u(h)^\T z+z^\T Qz$ with $u$ of degree at most one and a constant real symmetric matrix $Q$. Then
\begin{align*}
 \Gamma_\omega(q^2)&=L_\omega\big((a(H)+\Tr QB)^2\big)+L_\omega\big(u(H)^\T B\,u(H)\big)\\
 &\qquad+L_\omega(\norm B_\F^2)\big((\Tr Q)^2+2\norm Q_\F^2\big)-L_\omega\big((\Tr QB)^2\big) .
\end{align*}
The first term is nonnegative by (b). If $u=(u_1,u_2)$ with $u_i\in\R^d$, then $u^\T Bu=\frac12\xi^*S\xi$ for $\xi=u_1+iu_2$, so the second term is nonnegative by (b). By Lagrange's identity $\norm Q_\F^2\norm B_\F^2-(\Tr QB)^2$ is a sum of squares of polynomials of degree at most $2m$. So the last term is at most $\norm Q_\F^2\,L_\omega(\norm B_\F^2)$, and $\Gamma_\omega(q^2)\ge0$. Moreover $\Gamma_\omega(\norm h^4)=L_\omega(\norm H_\F^4)$ and
\[
 \Gamma_\omega(\norm z^4)=2d(2d+2)\,L_\omega(\norm B_\F^2)=2d(d+1)\,L_\omega(\norm S_\F^2)\le3d^2L_\omega(\norm S_\F^2) .
\]
The estimate follows from $\Gamma_\omega((\norm h^2-\norm z^2)^2)\ge0$.
\end{proof}

Let $\alpha_\omega=L_\omega(1)\ge0$. If $\alpha_\omega=0$, then $\Gamma_\omega$ vanishes on all polynomials of degree at most three. Indeed the Cauchy--Schwarz inequality for $\Gamma_\omega$ gives first $\Gamma_\omega(q)=0$ for $\deg q\le2$, and then $\Gamma_\omega(q_1q_2)^2\le\Gamma_\omega(q_1^2)\,\Gamma_\omega(q_2^2)=0$ for $\deg q_1\le1$ and $\deg q_2\le2$.

\step{Step 4: random displacements and the measure.}
Let $\alpha_\omega>0$. We apply Lemma~\ref{lem:completion} on moment matching to $\Gamma_\omega/\alpha_\omega$ in $d^2+2d$ variables. It yields a random pair $(\widehat H,\widehat w)$ with finitely many values, where $\widehat H$ is a Hermitian matrix and $\widehat w\in\C^d$, such that
\begin{equation}\label{eq:matching}
 \alpha_\omega\,\E_\omega\,r(\widehat H,\widehat w)=\Gamma_\omega(r)\qquad(\deg r\le3)
\end{equation}
and, since $(d^2+2d)^3\le8d^6$,
\[
 \alpha_\omega\,\E_\omega\big(\norm{\widehat H}_\F^2+\norm{\widehat w}^2\big)^2\le C\,d^6\,L_\omega\big(\norm H_\F^4+d^2\norm S_\F^2\big) .
\]
We integrate over $\omega$. The integral of $K_\omega\,(\norm{P-C_\omega}_\F^4+d^2\norm S_\F^2)$ has degree at most $J$, so (c) and (a) give
\begin{equation}\label{eq:samplefour}
 \int_\Omega\alpha_\omega\,\E_\omega\big(\norm{\widehat H}_\F^2+\norm{\widehat w}^2\big)^2\,\de\omega\le2C\,d^6\,\err .
\end{equation}
Here and below we omit the $\omega$ with $\alpha_\omega=0$. Let $\widehat T=[C_\omega+\widehat H,\widehat w]$ and define $\mu$ by
\begin{equation}\label{eq:mudef}
 \int g\,\de\mu=\int_\Omega\alpha_\omega\,\E_\omega\Big[\norm{\widehat T}_\F^2\;g\big(\sigma(\widehat T)\big)\Big]\de\omega .
\end{equation}
This is a positive measure with finite support in $\D$. By \eqref{eq:matching}, \eqref{eq:extension} and \eqref{eq:wwS},
\[
 \int\sigma\,\de\mu=\int_\Omega\alpha_\omega\,\E_\omega\big[\widehat T\widehat T^*\big]\de\omega=\int_\Omega L_\omega\big((C_\omega+H)^2+S\big)\de\omega=\int_\Omega L(K_\omega X)\,\de\omega=L(NX) .
\]

\step{Step 5: comparison.}
Given $f$, let
\[
 A(X)=\int_\Omega K_\omega(X)\,\cJ_{C_\omega}\big(P(X)-C_\omega,S(X)\big)\,\de\omega .
\]
By \eqref{eq:cubic} its degree is at most $(J-4m)+3m\le J$. We have $\int f\de\mu=\int\alpha_\omega\E_\omega G(\widehat T)\de\omega$. By \eqref{eq:matching}, \eqref{eq:extension} and \eqref{eq:wwS}
\[
 \alpha_\omega\,\E_\omega\,\cJ_{C_\omega}(\widehat H,\widehat w\widehat w^*)=\Gamma_\omega\big(\cJ_{C_\omega}(h,ww^*)\big)=L_\omega\big(\cJ_{C_\omega}(P-C_\omega,S)\big),
\]
and for $\alpha_\omega=0$ the right side vanishes. Hence Lemma~\ref{lem:taylor} and \eqref{eq:samplefour} imply the first estimate in \eqref{eq:rounding}.

For the second estimate let $X\in\D$. Now $S(X)$ is a positive semidefinite matrix. The matrix $T=[P(X),S(X)^{1/2}]$ satisfies $TT^*=X$ and $\norm T_\F=1$, so $G(T)=f(X)$. Lemma~\ref{lem:taylor} with $V=S(X)^{1/2}$ gives
\[
 \big|f(X)-\cJ_{C_\omega}(P(X)-C_\omega,S(X))\big|\le Ck^2\big(\norm{P(X)-C_\omega}_\F^2+\Tr S(X)\big)^2 .
\]
We use $(\Tr S)^2\le d\norm S_\F^2$, multiply by $K_\omega(X)\ge0$, integrate over $\omega$, and apply (c). This completes the proof of Proposition~\ref{prop:rounding}.\hfill$\square$

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

Let $\rho_n$ satisfy \hyp. For $k=1$ and $\mu=\delta_{\rho_1}$ there is no error, and the trace-norm distance of two states is always at most $2$. So we may assume that $n\ge C_*d^4$ with the constant $C_*$ of Section~\ref{sec:kernel}. Otherwise $d^{22}k(k-1)/n^4\ge C_*^{-4}$ for all $k\ge2$, and the theorem holds with $\mu=\delta_{\rho_1}$.

By Lemmas~\ref{lem:lowdegree} and~\ref{lem:localization} the assumptions of Proposition~\ref{prop:rounding} hold with $\Omega=\Sp$, $K_Y=\widetilde K_Y$, the matrices $C_Y$, the integers $J$ and $m$ from \eqref{eq:bm}, and $\err=Cd^{16}/n^4$. Moreover $N=1$. So the resulting measure $\mu$ satisfies $\int\sigma\de\mu=L(X)=\rho_1$. Taking traces, we see that it is a probability measure.

Let $1\le k\le n$, let $W$ be a Hermitian contraction on $k$ sites and $f(X)=\Tr(WX^{\otimes k})$. Then $\Tr(W\rho_k)=L(f)$. For $k=1$ the claim is $\int\sigma\de\mu=\rho_1$. Let $k\ge2$ and let $A$ be the polynomial from Proposition~\ref{prop:rounding}. It is essential that we truncate $f$ and not a product of $f$ with a localizing kernel, which would exceed the degree $n$. Since $[f]_J-A\in\cP_J$, Lemma~\ref{lem:lowdegree} gives
\begin{align}
 \abs{L(f)-L(A)}&\le\abs{L(f-[f]_J)}+2\,\norm{[f]_J-A}\notag\\
 &\le\abs{L(f-[f]_J)}+2\,\norm{f-[f]_J}+2\,\norm{f-A} .\label{eq:closing}
\end{align}
The last term is at most $Ck^2\err$. If $k\le J$, the first two terms vanish. Let $k>J$. By Proposition~\ref{prop:loss} and Lemma~\ref{lem:truncation} with $j=J$ the first two terms are at most
\[
 (1+n)^{Cd^2}\exp\Big(-\frac{(J+1)^2}{2k}\Big)\le(1+n)^{Cd^2}\exp\Big(-\frac{cn}{d^4}\Big).
\]
There is an absolute constant $C_1$ such that this is at most $n^{-4}$ if $n\ge C_1d^7$. If $n<C_1d^7$, then $k>J\ge cn/d^2$ implies $d^{22}k^2/n^4\ge c\,d^{18}/n^2\ge c$, and the claim for this $k$ is trivial. In all cases we obtain, with the first estimate in \eqref{eq:rounding},
\[
 \Big|\Tr(W\rho_k)-\int\Tr(W\sigma^{\otimes k})\,\de\mu\Big|\le C\,d^6k^2\,\err+\frac C{n^4}\le C\,d^{22}\,\frac{k^2}{n^4} .
\]
The supremum over $W$ is the trace norm, and $k^2\le2k(k-1)$ for $k\ge2$.\hfill$\square$

Table~\ref{tab:degrees} shows where the degrees are spent. The conditions with two unpaired sites are used in two places. In Lemma~\ref{lem:contraction} they are needed for the full degree if $n$ is even. In Lemma~\ref{lem:localization}(ii) one unpaired site belongs to the kernel and the other one to $S$.

\begin{table}[!ht]
\caption{Degrees and unpaired sites in the proof of Theorem~\ref{thm:main}, with $c=b+4ds+1$. The first four rows give the degree of a certificate, the last three the degree of a polynomial.}\label{tab:degrees}
\centering\tbl
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Step & Degree & Unpaired sites\\
\midrule
Diagonal of the reproducing kernel (Lemma~\ref{lem:gram}) & $2a+h\le n$ & $\le2$ for even $n$, $\le1$ for odd $n$\\
Operator $\cT$ (Lemma~\ref{lem:lowdegree}) & $\lfloor n/2\rfloor+4ds+1\le n$ & $\le1$\\
Localized squares, $\deg q\le2m$ & $c+4m\le n$ & $\le1$\\
Localized $u^*Su$, $\deg u\le m$ & $c+4m+1\le n$ & $\le2$\\
Fourth moments \eqref{eq:samplefour} & $b+4m\le J$ & by Lemma~\ref{lem:lowdegree}\\
Taylor polynomial $A$ & $b+3m\le J$ & by Lemma~\ref{lem:lowdegree}\\
High-degree part $f-[f]_J$ & $k\le n$ & by Proposition~\ref{prop:loss}\\
\bottomrule
\end{tabular*}
\end{table}

\begin{remark}
The proof uses the displacements of all $k$ sites collectively, through the fourth-order error in Lemma~\ref{lem:taylor}. This is why the bound contains $k^2/n^4$ and not $k/n^2$, which one would obtain by treating every site separately. The power $d^{22}$ is a product of $d^6$ from the moment matching in Lemma~\ref{lem:completion} and $d^{16}$ from the width $d^4/n$ of the localizing kernel. We made no attempt to optimize it.
\end{remark}

\section{Growing dimension: upper bounds}\label{sec:heat}

The localizing kernel of Section~\ref{sec:kernel} has width of order $d^4/n$, which is too large if $d$ grows quickly with $n$. In this section we use a heat kernel on purifications instead. It treats every site separately and therefore gives a weaker dependence on $n$, but a better one on $d$.

\begin{theorem}\label{thm:heat}
There is an absolute constant $C$ with the following property. Let $d\ge1$ and $n\ge2$, and let $\rho_n$ be a permutation-invariant state on $(\C^d)^{\otimes n}$ that satisfies \hyp, or $M_{a,1}\succeq0$ if $n=2a+1$. Then there is a probability measure $\mu$ on $\D$ with
\[
 \Big\|\rho_k-\int_\D\sigma^{\otimes k}\,\de\mu(\sigma)\Big\|_1\le C\,\frac{d^4(\log n)^2}{n^2}\,k\qquad\text{for all }1\le k\le n .
\]
If $\rho_n$ is diagonal, then $\mu$ can be chosen on the diagonal density matrices, and $d^4$ can be replaced by $d^2$.
\end{theorem}

The case $k=n$ is Theorem~\ref{thm:dimension}(i). We may assume $d\ge2$.

\subsection{Conjugation-invariant polynomials and diagonal states}

For conjugation-invariant polynomials and for diagonal states the loss at full degree is much smaller than in Proposition~\ref{prop:loss}. Let $p=(p_1,\dots,p_d)$ denote the points of the simplex, $p_i\ge0$ and $\sum_ip_i=1$, and write $p(S)=\sum_{i\in S}p_i$ and $p_S=\prod_{i\in S}p_i$ for $S\subset[d]$.

\begin{lemma}\label{lem:simplex}
Let $\ell$ be a real linear functional on the polynomials of degree at most $n$ in $p$ modulo the relation $\sum_ip_i=1$, with $\ell(1)=1$. For real polynomials $q$ assume the following. If $n$ is odd, then $\ell(p_iq^2)\ge0$ for all $i$ and $2\deg q+1\le n$. If $n$ is even, then $\ell(q^2)\ge0$ for $2\deg q\le n$, and $\ell(p_ip_jq^2)\ge0$ for $i\ne j$ and $2\deg q+2\le n$. Then
\[
 \abs{\ell(r(p(S)))}\le\max_{[0,1]}\abs r,\qquad\abs{\ell(g)}\le(1+n)^{8d}\max\abs g
\]
for $S\subset[d]$, real polynomials $r$ in one variable with $\deg r\le n$, and polynomials $g$ with $\deg g\le n$. The second maximum is over the simplex.
\end{lemma}
\begin{proof}
Let $t=2p(S)-1$. Then $1+t=2p(S)$ and $1-t=2p([d]\setminus S)$, and $1-t^2$ is a sum of terms $4p_ip_j$ with $i\ne j$. The first claim follows from \eqref{eq:lukacs} as in Lemma~\ref{lem:contraction}. We also note that, for both parities of $n$, $\ell(q^2)\ge0$ if $2\deg q\le n$ and $\ell(p_iq^2)\ge0$ if $2\deg q+1\le n$. This uses $q^2=\sum_ip_iq^2$ for odd $n$ and $p_iq^2=(p_iq)^2+\sum_{j\ne i}p_ip_jq^2$ for even $n$.

For the second claim we repeat the arguments of Section~\ref{sec:fulldegree} with the sphere $S^{d-1}\subset\R^d$, the group $\{\pm1\}^d$ of sign changes, and the map $u\mapsto(u_1^2,\dots,u_d^2)$ onto the simplex in place of $\Sp$, $U(d)$ and $\pi$. Let $\zeta_j$ and $N_j\le(1+2j)^{d-1}$ be defined as there, now for $S^{d-1}$. If $(P_b)$ is an orthonormal basis of the real polynomials of degree at most $a$ in $p$ with respect to the image of the uniform measure, then
\[
 \sum_bP_b(p)^2=\E_\epsilon\,\zeta_a\Big(\sum_i\epsilon_ip_i\Big)
\]
with uniform signs $\epsilon_i$, and $\sum_i\epsilon_ip_i=2p(\{i:\epsilon_i=1\})-1$. By the first claim $\sum_b\ell(P_b^2)\le N_a$ if $2a\le n$. Hence, as in Lemma~\ref{lem:gram},
\begin{equation}\label{eq:simplexgram}
 \ell(q^2)\le N_a\max\abs q^2\quad(2a\le n),\qquad\ell(p_iq^2)\le N_a\max\abs q^2\quad(2a+1\le n)
\end{equation}
for real $q$ of degree at most $a$. For $y\in S^{d-1}$ and $u_i=\sqrt{p_i}$ write $T_j(\sum_iu_iy_i)=\sum_Su_S\,\alpha_S(p)$ with $\abs S+2\deg\alpha_S\le j$, as in \eqref{eq:parity}. The bound \eqref{eq:qbound} gives $\abs{\alpha_S}\le j^{2\abs S}$ on the simplex. Averaging over signs we get
\[
 \E_\epsilon\,T_j\Big(\sum_i\epsilon_iu_iy_i\Big)^2=\sum_Sp_S\,\alpha_S(p)^2 .
\]
Split $S=A\sqcup A'\sqcup C$ with $\abs A=\abs{A'}$ and $\abs C\le1$. The Cauchy--Schwarz inequality for the form $\ell(p_C\,\cdot\,\cdot)$ and \eqref{eq:simplexgram} for $p_A\alpha_S$ and $p_{A'}\alpha_S$ give $\abs{\ell(p_S\alpha_S^2)}\le N_{\lfloor n/2\rfloor}\,j^{4\abs S}$ for $j\le n$. The analogue of \eqref{eq:descent} now yields \eqref{eq:lossexplicit} for $\ell$, with the present $N_j$. The factor there is at most $(1+n)^{8d}$.
\end{proof}

\begin{corollary}\label{cor:invariantloss}
Assume \eqref{eq:either}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\rho_n$ is diagonal, then $L(F)$ depends only on the restriction of $F$ to the diagonal matrices $\diag(p)$, and it defines a functional $\ell$ as in Lemma~\ref{lem:simplex}.
\item If $g\in\cP_n$ satisfies $g(QXQ^*)=g(X)$ for all unitary $Q$, then $\abs{L(g)}\le(1+n)^{8d}\norm g$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) If $F(X)=\Tr(OX^{\otimes n})$ vanishes on diagonal matrices, then the sum of the diagonal entries of $O$ over all permutations of a given word vanishes. So $\Tr(O\rho_n)=0$ for a diagonal $\rho_n$, which proves the first statement. For $q=q(X_{11},\dots,X_{dd})$ the numbers $\ell(q^2)$, $\ell(p_iq^2)$ and $\ell(p_ip_jq^2)$ are $L(\abs q^2)$, $L(X_{ii}q^2)$ and $L(X_{ii}X_{jj}q^2)$, and these are nonnegative by assumption.

(ii) Put $\ell(q)=L(\ip\omega{q(X_1,\dots,X_d)\,\omega})$. By \eqref{eq:omega} this respects the relation $\sum_ip_i=1$, and
\[
 \ell(q^2)=L(\norm{q\,\omega}^2),\qquad\ell(p_iq^2)=L(\ip{q\,\omega}{X_i\,q\,\omega}),\qquad\ell(p_ip_jq^2)=L(\ip{q\,\omega}{X_iX_j\,q\,\omega})
\]
for $i\ne j$, with $q=q(X_1,\dots,X_d)$ on the right. So $\ell$ satisfies the assumptions of Lemma~\ref{lem:simplex}. An invariant $g$ is a symmetric polynomial $\hat g$ of degree at most $n$ in the eigenvalues of $X$. By \eqref{eq:omega} we have $\ell(\hat g)=L(g)$.
\end{proof}

\subsection{Set-up}

We treat two cases in parallel. In the general case $E$, $D=2d^2$ and $G=U(d)$ are as in Section~\ref{sec:fulldegree}. In the diagonal case $E$ is the space of real diagonal matrices, $D=d$, and $G=\{\pm1\}^d$ is embedded as diagonal matrices. In this case $X$ always denotes a diagonal density matrix $\diag(p)$, observables are diagonal, and $\norm g$ is the maximum over the simplex. For $X\in\D$ we have $\{z\in E:zz^*=X\}=\sqrt X\,G$. We write $\abs z$ for the norm on $E$. For an absolute constant $\kappa\ge1$ to be chosen put
\[
 t=\kappa D\,\frac{\log n}{n^2},\qquad\eta=\begin{cases}\kappa\,d\,t\log n&\text{(general case)},\\12\,t\log n&\text{(diagonal case)}.\end{cases}
\]
Then $tD+d\eta$ is at most $C\kappa^2d^4(\log n)^2/n^2$ in the general case and $C\kappa^2d^2(\log n)^2/n^2$ in the diagonal case. We may assume that $tD$ and $d\eta$ are smaller than a given constant $c(\kappa)$, since otherwise the theorem is trivial. In particular $n$ is large, $d\le n$, $tD\le1$ and $d\eta\le1$. Moreover $nt\le1$, because $(nt)^2=\kappa D\,t\log n$ equals $2d\eta$ in the general case and $\kappa d\eta/12$ in the diagonal case. The constants $C$ and $C_1$ in the lemmas below do not depend on $\kappa$.

Let $\gamma_t(y)=(4\pi t)^{-D/2}e^{-\abs y^2/4t}$ be the heat kernel on $E$, and for $y\ne0$ let $\sigma_y=yy^*/\abs y^2\in\D$. We also need the depolarizing channel
\[
 \Phi_\eta(X)=(1-d\eta)X+\eta\,\Tr(X)\,\Id .
\]
On $\D$ it satisfies $\Phi_\eta(X)\succeq\eta\Id$. The map $X\mapsto X'$ in \eqref{eq:shift} has the same form on $\D$, with $\varepsilon/(1+d\varepsilon)$ in place of $\eta$.

\subsection{Step 1: inverting the heat flow}

\begin{lemma}\label{lem:inverse}
Let $W$ be a Hermitian contraction on $k$ sites, $f(X)=\Tr(WX^{\otimes k})$, and assume $8ktD\le1$. There is a continuous function $f_{-t}$ on $E$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\abs z=1$, then $\int_E\gamma_t(z-y)\,f_{-t}(y)\,\de y=f(zz^*)$.
\item $\abs{f_{-t}}\le2$.
\item $\abs{f_{-t}(y)-f(\sigma_y)}\le32\,ktD+4k\,(\abs y^2-1)^2$ for $y\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
The function $F(z)=f(zz^*)$ on $E$ continues to an entire function on $E+iE$, and
\[
 \abs{F(x+iv)}\le\big(\norm{x+iv}_\F\,\norm{x^*+iv^*}_\F\big)^k\le(\abs x^2+\abs v^2)^k,
\]
because the squares of the two norms are $\abs x^2+\abs v^2\mp2\operatorname{Im}\Tr x^*v$. Let $z\cdot z$ be the continuation of $\abs z^2$ and put $\widetilde F(z)=F(z)\,e^{-k(z\cdot z-1)}$. Since $se^{1-s}\le1$ for $s\ge0$, we get $\abs{\widetilde F(x+iv)}\le e^{2k\abs v^2}$. Let $\xi$ be a standard Gaussian vector in $E$ and define
\[
 f_{-t}(y)=\E\,\widetilde F\big(y+i\sqrt{2t}\,\xi\big).
\]

(i) The left side is $\E\,\widetilde F(z+\sqrt{2t}(\xi'+i\xi))$ with an independent copy $\xi'$ of $\xi$. The distribution of $\xi'+i\xi$ is invariant under multiplication by phases and $\widetilde F$ is entire. So the mean value property gives $\widetilde F(z)=F(z)$. (ii) We have $\E e^{4kt\abs\xi^2}=(1-8kt)^{-D/2}\le(1-\frac1D)^{-D/2}\le2$, since $D\ge2$. (iii) The function $u(\lambda)=\E\,\widetilde F(y+i\lambda\sqrt{2t}\,\xi)$ is even and analytic, and $\abs u\le2$ for $\abs\lambda^2\le(8ktD)^{-1}$, by the same computation. Schwarz's lemma in the variable $\lambda^2$ gives $\abs{u(1)-u(0)}\le32\,ktD$. Finally $\widetilde F(y)=(se^{1-s})^kf(\sigma_y)$ with $s=\abs y^2$, and $1-(se^{1-s})^k\le\min\{1,k(s-1-\log s)\}\le4k(s-1)^2$.
\end{proof}

\subsection{Step 2: an alternating sum of squares}

Let $X\in\D$ and average Lemma~\ref{lem:inverse}(i) over $z\in\sqrt X\,G$. This gives
\begin{equation}\label{eq:heatkernel}
 f(X)=\int_EK(X,y)\,f_{-t}(y)\,\de y,\qquad K(X,y)=\int_G\gamma_t(\sqrt X\,U-y)\,\de U=A_y\,\E_U\prod_{i=1}^d\cosh\frac{a_i\varrho_i}{2t} .
\end{equation}
Here $A_y=(4\pi t)^{-D/2}e^{-(1+\abs y^2)/4t}$, $a_i=\operatorname{Re}U_{ii}$ for Haar-random $U\in G$, and $\varrho_1,\dots,\varrho_d\ge0$ are the singular values of $y^*\sqrt X$. In the diagonal case $\varrho_i=\sqrt{p_i}\,\abs{y_i}$ and $\abs{a_i}=1$. The last equality holds because $\operatorname{Re}\Tr(y^*\sqrt X\,U)$ has the same distribution as $\sum_ia_i\varrho_i$ and this distribution is invariant under sign changes of the $a_i$. The $\varrho_i^2$ are the eigenvalues of $B=y^*Xy$, and $\sum_i\varrho_i\le\norm{\sqrt X}_\F\norm y_\F=\abs y$. From $\cosh x=2\cosh^2(x/2)-1$ we obtain
\begin{equation}\label{eq:alternating}
 K=\sum_{V\subset[d]}(-1)^{d-\abs V}K_V,\qquad K_V=A_y\,2^{\abs V}\,\E_U\,\frac1{d!}\sum_{\tau\in S_d}\prod_{i\in V}\cosh^2\frac{a_i\varrho_{\tau(i)}}{4t} .
\end{equation}
In the diagonal case we omit the average over $\tau$, here and below.

We approximate $K_V$ by squares of polynomials. Let $\beta=\abs y/4t$. With independent signs $\epsilon_i$ and $x_\epsilon=\abs y^{-1}\sum_{i\in V}\epsilon_ia_i\varrho_i\in[-1,1]$ we have $\prod_{i\in V}\cosh(a_i\varrho_i/4t)=\E_\epsilon e^{\beta x_\epsilon}$. Let $m=2\lfloor n/2\rfloor$ and let $Q_\beta$ be the Chebyshev expansion of $x\mapsto e^{\beta x}$ truncated at degree $m$. On $[-1,1]$
\begin{equation}\label{eq:chebcut}
 \abs{e^{\beta x}-Q_\beta(x)}\le2\sum_{j>m}I_j(\beta)\le2\exp\Big(\beta-\frac{m^2}{2(\beta+m)}\Big),
\end{equation}
because $e^{-\beta}I_j(\beta)$ is the probability that two independent Poisson variables of mean $\beta/2$ differ by $j$, and by Bernstein's inequality. The average $\E_\epsilon Q_\beta(x_\epsilon)$ is even in every $\varrho_i$. So it equals $\chi_V(\varrho_1^2,\dots,\varrho_d^2)$ with a polynomial $\chi_V$ of degree at most $\lfloor n/2\rfloor$, which depends on $y$ and $U$. Put
\[
 M_V(X,y)=A_y\,2^{\abs V}\,\E_U\,\norm{\chi_V(B_1,\dots,B_d)\,\omega}^2
\]
in the general case and $M_V=A_y2^{\abs V}\chi_V^2$ in the diagonal case. By \eqref{eq:omega} this is \eqref{eq:alternating} with $e^{\beta x_\epsilon}$ replaced by $Q_\beta(x_\epsilon)$. For fixed $y\ne0$ it is an average of squared norms of polynomial vectors in $X$ of degree at most $\lfloor n/2\rfloor$. Hence
\begin{equation}\label{eq:MVpos}
 L\big(M_V(\Psi(\cdot),y)\big)\ge0\qquad\text{for every affine map }\Psi:\A\to\A .
\end{equation}
The Chebyshev coefficients of $Q_\beta$ are at most $2e^\beta$, and $A_ye^{2\beta}=(4\pi t)^{-D/2}e^{-(1-\abs y)^2/4t}$. So the coefficients of $M_V$ in $X$ are integrable in $y$, also with polynomial weights, and $L$ commutes with the integrals below.

\begin{lemma}\label{lem:heattrunc}
There is an absolute constant $C_1$ such that for all $X\in\D$
\[
 \sum_{V\subset[d]}\int_E\abs{K_V-M_V}\,\big(1+(\abs y^2-1)^2\big)\,\de y\le n^{C_1D-\kappa D/8} .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:chebcut} and $\abs{Q_\beta}\le3e^\beta$ the integrand is at most $8\cdot2^dA_ye^{2\beta}e^{-m^2/2(\beta+m)}(1+(\abs y^2-1)^2)$. If $\abs y\le2$, then $\beta\le1/2t$. As $m\ge n/2$ and $nt\le1$, we get $m^2/2(\beta+m)\ge\min\{m/4,m^2t/2\}\ge n^2t/8$. If $\abs y>2$, then $(1-\abs y)^2/4t\ge\abs y^2/32t+1/8t$, and $1/8t\ge n^2t/8$. Since $t\ge n^{-2}$, the integration over $y$ and the sum over $V$ cost at most a factor $n^{C_1D}$. Finally $n^2t/8=\frac{\kappa D}8\log n$.
\end{proof}

\subsection{Step 3: removing the unwanted terms}

For $R\subset[d]$ let
\[
 G_R(X)=\int_EA_y\,\E_U\,\frac1{d!}\sum_{\tau\in S_d}\prod_{i\in R}\cosh\frac{a_i\varrho_{\tau(i)}}{2t}\,\de y .
\]
From $2\cosh^2(x/2)=1+\cosh x$ we get
\begin{equation}\label{eq:GR}
 \int_EK_V\,\de y=\sum_{R\subset V}G_R,\qquad G_{[d]}=\int_EK\,\de y=1 .
\end{equation}

\begin{lemma}\label{lem:GR}
Let $h=d-\abs R$. In the diagonal case $G_R(p)=e^{-p([d]\setminus R)/4t}$. In the general case, if $X\succeq\eta\Id$, then $G_R(X)\le C(1+4/t)^{2dh}e^{-h\eta/4t}$. The same bound holds with an additional factor $(\abs y^2-1)^2$ in the integral.
\end{lemma}
\begin{proof}
The first formula is a product of one-dimensional Gaussian integrals. In the general case let $\Pi$ be the projection of rank $d-h$ onto the right singular vectors of $y^*\sqrt X$ with indices in $\tau(R)$. Then
\[
 \E_U\prod_{i\in R}\cosh\frac{a_i\varrho_{\tau(i)}}{2t}=\E_U\exp\Big(\frac1{2t}\operatorname{Re}\Tr(y^*\sqrt X\,\Pi\,U)\Big).
\]
Writing $\Id-\Pi=ww^*$ with isometries $w:\C^h\to\C^d$, we find a $t$-net of the projections of this rank in operator norm with at most $(1+4/t)^{2dh}$ elements. As $\norm{y^*\sqrt X}_1\le\abs y$, replacing $\Pi$ by the nearest element of the net costs at most a factor $e^{\abs y/2}$. This element depends on $y$ and $\tau$, so we bound the integrand by the sum over all elements $\Pi_0$ of the net. For fixed $\Pi_0$ and $U$ let $z=\sqrt X\,\Pi_0U$. Then
\[
 A_y\,e^{\operatorname{Re}\Tr(y^*z)/2t}=e^{-(1-\abs z^2)/4t}\,\gamma_t(y-z),\qquad1-\abs z^2=\Tr\big((\Id-\Pi_0)X\big)\ge h\eta .
\]
The integral of $\gamma_t(y-z)\,e^{\abs y/2}(1+(\abs y^2-1)^2)$ is bounded, because $\abs z\le1$ and $tD\le1$.
\end{proof}

So the terms with $R\ne[d]$ are small in the interior of $\D$, but not at the boundary. This is why we use $\Phi_\eta$. For $V\subset[d]$ let
\[
 q_V(X)=\int_EM_V(\Phi_\eta(X),y)\,\de y,\qquad q_V'(X)=\int_EM_V(\Phi_\eta(X),y)\,(\abs y^2-1)^2\,\de y .
\]

\begin{lemma}\label{lem:unwanted}
If $\kappa$ is large enough, then $L(q_V)\ge0$ and $L(q_V')\ge0$ for all $V$, and
\[
 \sum_{V\ne[d]}L(q_V)\le\frac C{n^2},\qquad\abs{L(q_{[d]})-1}\le\frac C{n^2},\qquad L(q'_{[d]})\le8t+4t^2D(D+2)+\frac C{n^2} .
\]
\end{lemma}
\begin{proof}
Positivity is \eqref{eq:MVpos}. By \eqref{eq:GR} the term $R=[d]$ occurs only in $q_{[d]}$ and $q'_{[d]}$. It contributes $1$ to $q_{[d]}$. To $q'_{[d]}$ it contributes $\int K(\Phi_\eta(X),y)(\abs y^2-1)^2\de y=\E(\abs{z+\sqrt{2t}\,\xi}^2-1)^2=8t+4t^2D(D+2)$ with a unit vector $z$. It remains to bound the terms with $R\ne[d]$ and the truncation error.

\emph{General case.} The polynomials $q_V$ and $q_V'$ are invariant under conjugation, since $M_V(QXQ^*,Qy)=M_V(X,y)$ for unitary $Q$. By Corollary~\ref{cor:invariantloss}(ii), applying $L$ costs at most a factor $(1+n)^{8d}$. By Lemmas~\ref{lem:heattrunc} and~\ref{lem:GR} the norm of the terms in question is at most
\[
 4^dC\,(5n^2)^{2dh}\,n^{-\kappa dh/4}+n^{C_1D-\kappa D/8}
\]
with $h\ge1$. For large $\kappa$ this compensates $(1+n)^{8d}$ and gives at most $n^{-2}$ in total.

\emph{Diagonal case.} Here a factor $n^{Cd}$ would be too large for $h=1$, but the terms depend only on one linear form. With $x=p([d]\setminus R)$ we have
\[
 G_R(\Phi_\eta(X))=e^{-h\eta/4t}\,e^{-(1-d\eta)x/4t},\qquad e^{-h\eta/4t}=n^{-3h} .
\]
We apply \eqref{eq:chebcut} to $e^{-(1-d\eta)x/4t}$ in the variable $1-2x$, with $\beta=(1-d\eta)/8t$. This gives a polynomial $r_h$ of degree at most $m$ with $\abs{r_h(x)-G_R(\Phi_\eta(X))}\le2n^{-\kappa d/8}$ for $x\in[0,1]$. Put $r_0=1$. The polynomial
\[
 q_V-\sum_{R\subset V}r_{d-\abs R}\big(p([d]\setminus R)\big)
\]
has degree at most $n$ and norm at most $n^{C_1d-\kappa d/8}+2^{d+1}n^{-\kappa d/8}$. By Lemma~\ref{lem:simplex} its image under $\ell$ is at most $2^{-d}n^{-2}$ in absolute value if $\kappa$ is large. Moreover $\ell(r_h(p([d]\setminus R)))\le n^{-3h}+2n^{-\kappa d/8}$ by the first claim in Lemma~\ref{lem:simplex}. A set $R$ is contained in $2^h$ sets $V$, and
\[
 \sum_{R\ne[d]}2^hn^{-3h}=(1+2n^{-3})^d-1\le Cn^{-2} .
\]
For $q'_{[d]}$ the terms are $e^{-\zeta/4t}\,[\zeta^2-4td\,\zeta+4t^2d(d+2)+8t(1-\zeta)]$ with $\zeta=(1-d\eta)x+h\eta$. The bracket is the mean of a square and is bounded by an absolute constant. So these terms again depend only on $x$, and the same argument applies if we truncate the exponential at degree $m-2$.
\end{proof}

\subsection{Step 4: conclusion}

Fix $\kappa$ large enough. Let $\nu$ be the positive measure $L(M_{[d]}(\Phi_\eta(\cdot),y))\,\de y$ on $E$. Its mass is $L(q_{[d]})$. Let $\mu$ be the image of $\nu/\nu(E)$ under $y\mapsto\sigma_y$. It does not depend on $k$ or on the observable. Let $W$ be a Hermitian contraction on $k$ sites and $f(X)=\Tr(WX^{\otimes k})$. We may assume $8ktD\le1$, since otherwise the claim for this $k$ is trivial. As $\Phi_\eta$ replaces a state by the maximally mixed state with probability $d\eta$,
\[
 \abs{L(f)-L(f\circ\Phi_\eta)}\le\norm{\rho_k-\Phi_\eta^{\otimes k}(\rho_k)}_1\le2kd\eta .
\]
By \eqref{eq:heatkernel}, \eqref{eq:alternating} and Lemma~\ref{lem:heattrunc} the polynomial
\[
 f(\Phi_\eta(X))-\sum_{V\subset[d]}(-1)^{d-\abs V}\int_EM_V(\Phi_\eta(X),y)\,f_{-t}(y)\,\de y
\]
has degree at most $n$ and norm at most $2n^{C_1D-\kappa D/8}$. By Proposition~\ref{prop:loss} or Lemma~\ref{lem:simplex} its image under $L$ is at most $n^{-2}$ if $\kappa$ is large. Lemmas~\ref{lem:inverse} and~\ref{lem:unwanted} give
\begin{align*}
 \Big|L(f)-\int f\,\de\mu\Big|
 &\le2kd\eta+2\sum_{V\ne[d]}L(q_V)+32ktD\,L(q_{[d]})+4k\,L(q'_{[d]})+\frac C{n^2}\\
 &\le Ck\,(d\eta+tD) .
\end{align*}
We used $n^{-2}\le t$ and $t^2D^2\le tD$. The supremum over $W$ is the trace norm. This proves Theorem~\ref{thm:heat}.\hfill$\square$

\begin{remark}
Positivity of $\mu$ uses only squares, that is, $M_{\lfloor n/2\rfloor,0}\succeq0$. The other conditions enter through Proposition~\ref{prop:loss}, Lemma~\ref{lem:simplex} and Corollary~\ref{cor:invariantloss}. The error is linear in $k$ because the depolarizing channel $\Phi_\eta$ and the width of the heat kernel are paid for at every site. For the full state this leaves a gap to the lower bounds of Section~\ref{sec:lower}.
\end{remark}

\section{Odd numbers of sites}\label{sec:odd}

At odd $n=2a+1$ we now ask what remains if the conditions with two unpaired sites are omitted, that is, if only $M_{a,1}\succeq0$ is assumed. By Lemma~\ref{lem:two} this means $L\ge0$ on $\cQ_1(n)$.

\begin{proposition}\label{prop:oddtests}
Let $n=2a+1\ge3$ and let $\rho_n$ be a permutation-invariant state with $M_{a,1}\succeq0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $d=2$, then \hyp\ holds.
\item If $d\ge3$ and $a\ge2$, then \hyp\ can fail. There is a diagonal state with $M_{a,1}\succeq0$ and $M_{1,2}\not\succeq0$.
\item There is an absolute constant $C$ such that for $n\ge16$ and all polynomial vectors $u$ of degree at most $n/8$ with values in $\C^d\otimes\C^d$
\[
 L\big(u^*(X\otimes X)u\big)\ge-\frac C{n^4}\,L\big(\norm u^2\big) .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By Lemma~\ref{lem:two} it remains to prove $M_{a-1,2}\succeq0$. For Hermitian $2\times2$ matrices with $\Tr X=1$
\begin{equation}\label{eq:qubittwo}
 X\otimes X=\tfrac12\big(X^2\otimes X+X\otimes X^2\big)+\tfrac12\det X\,\big(X\otimes\Id+\Id\otimes X\big) .
\end{equation}
To check this let $\lambda_1+\lambda_2=1$ be the eigenvalues of $X$. On $\ket i\ket j$ with $i\ne j$ both sides are $\lambda_1\lambda_2$. On $\ket i\ket i$ the right side is $\lambda_i^3+\lambda_i^2\lambda_j=\lambda_i^2$ with $j\ne i$. Let $u$ be a polynomial vector of degree at most $a-1$ with values in $\C^2\otimes\C^2$. We have $X^2\otimes X=\sum_jB_j^*XB_j$ with $B_j=\bra jX\otimes\Id$. For a polynomial vector $w$ with values in $\C^2$ we have $\det X\,w^*Xw=b^*Xb$ with $b=\adj(X)J\,\overline w$ and $J=J_{12}$ from \eqref{eq:reduction}, because $\adj(X)X\adj(X)=\det X\adj(X)$ and $J^*\adj(X)J=\overline X$. So every term in $u^*(X\otimes X)u$ has the form $b^*Xb$ with $\deg b\le a$, and $L$ is nonnegative on it.

(ii) It suffices to consider $d=3$. For diagonal states we work with forms of degree $n$ in $p=(p_1,p_2,p_3)$, where $\sum_kp_k=1$ under $L$. Let $g=(p_1-p_3)(p_1+p_2+p_3)^{a-2}$ and suppose that
\[
 p_1p_2\,g^2\,(p_1+p_2+p_3)=\sum_kp_k\sigma_k+\sum_\alpha c_\alpha p^\alpha
\]
with sums $\sigma_k$ of squares of forms of degree $a$ and with $c_\alpha\ge0$. The left side vanishes at $(1,1,1)$, so all $c_\alpha=0$. It vanishes for $p_1=0$ and for $p_2=0$. Hence $\sigma_1=p_2^2\tau_1$, $\sigma_2=p_1^2\tau_2$ and $\sigma_3=p_1^2p_2^2\tau_3$ with polynomials $\tau_k$. Division by $p_1p_2$ gives $g^2\sum_kp_k=p_2\tau_1+p_1\tau_2+p_1p_2p_3\tau_3$, which fails at $(0,0,1)$. The cone of all forms on the right side is closed, because its elements are nonnegative on the open simplex and the squares are given by positive semidefinite Gram matrices. So there is a linear functional $L$ that is nonnegative on this cone, with $L(p_1p_2(p_1-p_3)^2)<0$ and after scaling $L((\sum_kp_k)^n)=1$. The numbers $L(p^\alpha)\ge0$ define a diagonal state with the stated properties.

(iii) Apply Lemma~\ref{lem:sqrt} with degree $m=\lfloor n/16\rfloor$ and write $X=P^2+S$ with $0\le S\le\delta\Id$ on $\D$, $\delta=C/m^2$. In the expansion of $X\otimes X$ the terms $P^2\otimes P^2$, $P^2\otimes S$ and $S\otimes P^2$ have one-site certificates of degree at most $4m+1$ by \eqref{eq:Scert}. By the proof of Lemma~\ref{lem:shift} with $j=2$, $\delta^2\Id+S\otimes S$ has a one-site certificate of degree $8m+1$. Since $8m+1+2\deg u\le n$, we obtain $L(u^*(X\otimes X)u)\ge-\delta^2L(\norm u^2)$.
\end{proof}

We now prove Theorem~\ref{thm:oneunpaired}(ii). In the proof of Theorem~\ref{thm:main} two unpaired sites were needed in Lemma~\ref{lem:localization}(ii), one for the localizing kernel and one for $S$. The kernels $M_{[d]}$ of Section~\ref{sec:heat} are squares and need no unpaired site. They are less concentrated, which costs a power of $\log n$.

\begin{proof}[Proof of Theorem~\ref{thm:oneunpaired}\textup{(ii)}]
Let $d\ge2$ be fixed. All constants may depend on $d$. We may assume that $n$ is large, since for the other $n$ one can take $\mu=\delta_{\rho_1}$. The parameters $J=\lfloor c_0n/d^2\rfloor$ and $m=\lfloor J/16\rfloor$ and the matrices $P=p(X)$ and $S=X-P^2$ are those of Section~\ref{sec:kernel}. The proof of Lemma~\ref{lem:lowdegree} used only $\cQ_1(n)$, so
\[
 \abs{L(g)}\le2\norm g\qquad(g\in\cP_J) .
\]

\emph{The kernel.} We use the construction of Section~\ref{sec:heat} in the general case, with other parameters. We truncate the expansion in \eqref{eq:chebcut} at the even degree $m_0=2\lfloor J/4\rfloor$ instead of $m$, and we put $t=\kappa n^{-2}\log n$ and $\eta=\kappa t\log n$ with a large constant $\kappa$ that depends on $d$. Let
\[
 M(X,y)=M_{[d]}(\Phi_\eta(X),y) .
\]
This is an average of squared norms of polynomial vectors of degree at most $m_0/2$ in $X$. We claim that for all $X\in\D$
\begin{equation}\label{eq:squarekernel}
 \int_E\abs{M(X,y)-K(\Phi_\eta(X),y)}\,\de y\le n^{-9} .
\end{equation}
Indeed, \eqref{eq:GR} and its derivation show that $K_{[d]}-K\ge0$. At $\Phi_\eta(X)$ this difference has integral at most $C(1+4/t)^{2d^2}n^{-\kappa/4}$ by Lemma~\ref{lem:GR}. The proof of Lemma~\ref{lem:heattrunc} bounds the truncation error by $n^{C-c\kappa}$. Recall that $K(\Phi_\eta(X),y)\,\de y$ is the distribution of
\begin{equation}\label{eq:gaussiany}
 y=\sqrt{\Phi_\eta(X)}\,U+\sqrt{2t}\,\xi
\end{equation}
with a Haar-random $U\in U(d)$ and an independent standard Gaussian vector $\xi\in E$. In particular $N(X)=\int M(X,y)\de y$ satisfies $\norm{N-1}\le n^{-9}$.

\emph{Localization.} For $y\ne0$ let $C_y=(yy^*)^{1/2}/\abs y$. For $y$ as in \eqref{eq:gaussiany} the distance of $\sqrt{\Phi_\eta(X)}\,U$ from $y/\abs y$ is at most $2\sqrt{2t}\,\abs\xi$, and as in Section~\ref{sec:kernel}
\[
 \norm{P-C_y}_\F\le\norm{P-\sqrt X}_\F+\norm{\sqrt X-\sqrt{\Phi_\eta(X)}}_\F+\norm{\sqrt{\Phi_\eta(X)}-C_y}_\F\le\frac Cn+\sqrt{2d\eta}+4\sqrt t\,\abs\xi .
\]
Together with $\norm S_\F^2\le Cn^{-4}$ and \eqref{eq:squarekernel} we obtain for all $X\in\D$
\[
 \int_EM(X,y)\Big(\norm{P(X)-C_y}_\F^4+d^2\norm{S(X)}_\F^2\Big)\de y\le\err:=C\,\frac{(\log n)^4}{n^4} .
\]

\emph{Positivity.} We have $M(\cdot,y)\in\cQ_0(m_0)$. So $M(\cdot,y)\abs q^2\in\cQ_0(m_0+4m)$ for $\deg q\le2m$, and $M(\cdot,y)\,u^*Su\in\cQ_1(m_0+4m+1)$ for $\deg u\le m$ by \eqref{eq:Scert}. Since $m_0+4m\le J$, both are nonnegative under $L$.

\emph{Conclusion.} We apply Proposition~\ref{prop:rounding} with $\Omega=E\setminus\{0\}$, Lebesgue measure, $K_y=M(\cdot,y)$ and $C_y$ as above. It provides a positive measure $\mu_0$ of mass $L(N)$ and, for every $f(X)=\Tr(WX^{\otimes k})$ with a Hermitian contraction $W$, a polynomial $A\in\cP_J$ such that $\abs{\int f\de\mu_0-L(A)}$ and $\norm{Nf-A}$ are at most $Ck^2\err$. As $\norm{N-1}\le n^{-9}$ and $\abs{L(N)-1}\le2n^{-9}$, the same holds with $f$ in place of $Nf$ and with the probability measure $\mu=\mu_0/L(N)$ in place of $\mu_0$. The proof is now completed as in \eqref{eq:closing}. Proposition~\ref{prop:loss} and Lemma~\ref{lem:truncation} hold under the present assumption, and for $k>J$ they add an error that is exponentially small in $n$.
\end{proof}

\section{The random purification and its partial transposes}\label{sec:lift}

Let $H=R=\C^d$. The random purification channel $\Lambda_n$ maps permutation-invariant states on $H^{\otimes n}$ to Bose-symmetric states on $(H\otimes R)^{\otimes n}$. We show that it preserves the distances considered here, and we express the partial transposes of its outputs through the functional $L$. In particular a PPT random purification implies \hyp.

\subsection{Definition and distances}

A vector $u=\sum_{i,j}T_{ij}\ket i\ket j$ in $H\otimes R$ corresponds to a $d\times d$ matrix $T$. We write $P_u=\ket u\bra u$, whose marginal on $H$ is $TT^*$. By Schur--Weyl duality~\cite{GW}
\[
 H^{\otimes n}=\bigoplus_\lambda V^H_\lambda\otimes S_\lambda,\qquad\Sym^n(H\otimes R)=\bigoplus_\lambda V^H_\lambda\otimes V^R_\lambda,
\]
where $\lambda$ runs over the partitions of $n$ with at most $d$ rows, and $V_\lambda$ and $S_\lambda$ are irreducible representations of $U(d)$ and of the symmetric group. A permutation-invariant operator on $H^{\otimes n}$ has the form $A=\bigoplus_\lambda A_\lambda\otimes\Id_{S_\lambda}/\dim S_\lambda$. We put
\[
 \Lambda_n(A)=\bigoplus_\lambda A_\lambda\otimes\Id_{V^R_\lambda}/\dim V_\lambda .
\]
This is the random purification channel~\cite{TWZ,GML,WW}. It was used for de Finetti bounds in \cite{ZB}.

\begin{lemma}\label{lem:lift}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Lambda_n(A)$ is the only operator on $\Sym^n(H\otimes R)$ that commutes with $(\Id\otimes U)^{\otimes n}$ for all $U\in U(d)$ and satisfies $\Tr_{R^{\otimes n}}\Lambda_n(A)=A$. Moreover $\norm{\Lambda_n(A)}_1=\norm A_1$.
\item The random purification channel commutes with partial traces over sites. If $\psi\in H\otimes R$ is a purification of $\sigma\in\D$, then $\Lambda_n(\sigma^{\otimes n})=\int_{U(d)}P^{\otimes n}_{(\Id\otimes U)\psi}\,\de U$.
\item For numbers $\varepsilon_k\ge0$ there is a probability measure $\mu$ on $\D$ with $\norm{\rho_k-\int\sigma^{\otimes k}\de\mu}_1\le\varepsilon_k$ for all $k\le n$ if and only if there is a probability measure $\nu$ on the unit vectors of $H\otimes R$ with $\norm{\Lambda_k(\rho_k)-\int P_u^{\otimes k}\de\nu}_1\le\varepsilon_k$ for all $k\le n$.
\item Let $d'<d$ and let $\rho_n$ be supported on $(\C^{d'})^{\otimes n}$. If its random purification in dimension $d'$ is PPT across a cut, then so is its random purification in dimension $d$.
\item If $\rho_n$ is Bose symmetric, then $\Lambda_n(\rho_n)=\rho_n\otimes\int P_r^{\otimes n}\,\de r$ with the uniform measure on unit vectors $r\in R$. In this case $\Lambda_n(\rho_n)$ is PPT across a cut if and only if $\rho_n$ is.
\end{enumerate}
\end{lemma}
\begin{proof}
By Schur's lemma an operator on $\Sym^n(H\otimes R)$ with the stated symmetry has the form $\bigoplus_\lambda B_\lambda\otimes\Id_{V^R_\lambda}$. In $H^{\otimes n}\otimes R^{\otimes n}$ the subspace $V_\lambda^H\otimes V_\lambda^R$ carries the invariant maximally entangled vector of $S_\lambda\otimes S_\lambda$. So the partial trace over $R^{\otimes n}$ is $\bigoplus_\lambda\dim(V_\lambda)B_\lambda\otimes\Id_{S_\lambda}/\dim S_\lambda$. This gives (i). Parts (ii) and (v) follow from the uniqueness in (i), and for the last statement in (v) we note that $\int P_r^{\otimes n}\de r$ is fully separable. For (iii) apply $\Lambda_k$, which is linear and preserves the trace norm, in one direction and $\Tr_{R^{\otimes k}}$ in the other. For (iv), averaging the random purification in dimension $d'$ over $(\Id\otimes U)^{\otimes n}$ with $U\in U(d)$ gives the one in dimension $d$ by (i). Local unitaries and averages preserve PPT.
\end{proof}

Thus $e_k(\rho_n)$ is also the distance of $\Lambda_k(\rho_k)$ from the convex hull of the states $P_u^{\otimes k}$.

\subsection{Partial transposes}

For $r,s\ge0$ let $\Pi_{r,s}$ be the projection of $R^{\otimes r}\otimes\overline R^{\otimes s}$ onto the traceless tensors, that is, those all of whose contractions between a factor $R$ and a factor $\overline R$ vanish. For $X=TT^*$ put
\begin{equation}\label{eq:Wrs}
 W_{r,s}(X)=(T^{\otimes r}\otimes\overline T^{\otimes s})\,\Pi_{r,s}\,(T^{\otimes r}\otimes\overline T^{\otimes s})^* .
\end{equation}
For example $W_{r,0}(X)=X^{\otimes r}$, and $W_{1,1}(X)=X\otimes\overline X-\frac1d\ket\xi\bra\xi$ with $\xi=\sum_{i,j}X_{ij}\ket i\ket j$.

\begin{proposition}\label{prop:dictionary}
The right side of \eqref{eq:Wrs} depends only on $X$ and is a homogeneous polynomial in $X$ of degree $r+s$. Let $0\le a\le n/2$. The partial transpose of $\Lambda_n(\rho_n)$ on $a$ sites is positive semidefinite if and only if
\[
 L\big(u(X)^*\,W_{n-2a+s,s}(X)\,u(X)\big)\ge0
\]
for all $0\le s\le a$ and all polynomial vectors $u$ of degree at most $a-s$ with values in $H^{\otimes(n-2a+s)}\otimes\overline H^{\otimes s}$.
\end{proposition}
\begin{proof}
We first express the quadratic form of the partial transpose. For a unit vector $w\in H\otimes R$ and $0\le a\le n$, the partial transpose of $P_w^{\otimes n}$ on the last $a$ sites is the projection onto $w^{\otimes(n-a)}\otimes\overline w^{\otimes a}$. We write $\rho_n$ as in \eqref{eq:signed} and use Lemma~\ref{lem:lift}(ii). So the quadratic forms in question are the numbers $L(F_f)$, where
\begin{equation}\label{eq:Ff}
 F_f(TT^*)=\int_{U(d)}\abs{f(TU)}^2\,\de U
\end{equation}
and $f$ runs through the polynomials that are homogeneous of degree $n-a$ in the entries of $T$ and of degree $a$ in those of $\overline T$.

By the first fundamental theorem for $U(d)$, the equivariant maps from $R^{\otimes r}\otimes\overline R^{\otimes s}$ to $R^{\otimes r'}\otimes\overline R^{\otimes s'}$ with $r-s=r'-s'$ are linear combinations of walled Brauer diagrams~\cite{BCHLLS}. Such a map contracts some pairs of an unbarred and a barred input factor, inserts the vector $\sum_i\ket i\ket{\bar\imath}$ into some pairs of output factors, and permutes the remaining factors of the same kind. This has three consequences.
\begin{enumerate}[label=(\arabic*)]
\item $\Pi_{r,s}$ is equivariant. The operator $T^{\otimes r}\otimes\overline T^{\otimes s}$ turns an inserted vector into the vector of entries of $TT^*$, and the remaining factors combine to $TT^*$ and its conjugate. This proves the first claim.
\item A diagram with a contraction vanishes on $\ran\Pi_{r,s}$, and the range of a diagram with an insertion is orthogonal to $\ran\Pi_{r',s'}$. So for $s\ne s'$ there is no nonzero equivariant map from $\ran\Pi_{r,s}$ to $\ran\Pi_{r',s'}$. The equivariant maps of $\ran\Pi_{r,s}$ into itself come from the group algebra of $S_r\times S_s$.
\item The orthogonal complement of $\ran\Pi_{n-a,a}$ is spanned by the ranges of insertions. By induction over $a$, every $f$ in \eqref{eq:Ff} can be written as
\[
 f(T)=\sum_{s\le a}f_s(T),\qquad f_s(T)=\Tr\big[u_s(X)^*(T^{\otimes r}\otimes\overline T^{\otimes s})\,\Pi_{r,s}\big],\quad r=n-2a+s,
\]
where $u_s$ is homogeneous of degree $a-s$ and has values in the linear maps from $R^{\otimes r}\otimes\overline R^{\otimes s}$ to $H^{\otimes r}\otimes\overline H^{\otimes s}$.
\end{enumerate}
By (2) and Schur orthogonality the terms with different $s$ do not interfere in \eqref{eq:Ff}, so $F_f=\sum_sF_{f_s}$. Fix $s$ and decompose $\ran\Pi_{r,s}=\bigoplus_\zeta V_\zeta\otimes N_\zeta$ with inequivalent irreducible representations $V_\zeta$ and multiplicity spaces $N_\zeta$. Let $e^\zeta_{ij}$ be matrix units on $N_\zeta$. By (2) they come from the group algebra of $S_r\times S_s$, whose elements can be moved through $T^{\otimes r}\otimes\overline T^{\otimes s}$. With $\hat e^\zeta_{ij}$ denoting the same elements acting on $H^{\otimes r}\otimes\overline H^{\otimes s}$, Schur orthogonality gives
\[
 F_{f_s}(X)=\sum_\zeta\frac1{\dim V_\zeta}\Big\lVert\sum_ie^\zeta_{1i}\,u_s^*(T^{\otimes r}\otimes\overline T^{\otimes s})\Pi_{r,s}\,e^\zeta_{i1}\Big\rVert_\F^2=\sum_\zeta\frac{\Tr\big[\tilde u_\zeta^*\,W_{r,s}(X)\,\tilde u_\zeta\big]}{\dim V_\zeta},\qquad\tilde u_\zeta^*=\sum_ie^\zeta_{1i}\,u_s^*\,\hat e^\zeta_{i1} .
\]
The columns of $\tilde u_\zeta$ are homogeneous of degree $a-s$ in $X$. So the condition in the proposition is sufficient. Conversely, let $u$ be homogeneous of degree $a-s$. Then
\[
 u(X)^*W_{r,s}(X)u(X)=\sum_\zeta\big|\ip{u(X)}{(T^{\otimes r}\otimes\overline T^{\otimes s})\zeta}\big|^2,
\]
where $\zeta$ now runs over an orthonormal basis of $\ran\Pi_{r,s}$. Every summand has the form $\abs f^2$ with $f$ as in \eqref{eq:Ff}. The left side is a function of $X$, so averaging over the right action of $U(d)$ shows that it is a sum of functions $F_f$. Finally, vectors $u$ of lower degree can be made homogeneous by powers of $\Tr X$, which equals $1$ under $L$.
\end{proof}

\begin{corollary}\label{cor:liftF}
Suppose that $\Lambda_n(\rho_n)$ is PPT across every cut. Then $M_{m,r}\succeq0$ for all $m,r\ge0$ with $2m+r\le n$. In particular \hyp\ holds. Moreover $\rho_n$ is PPT across every cut. If $n$ is odd, then positivity of the partial transpose of $\Lambda_n(\rho_n)$ on $\lfloor n/2\rfloor$ sites already implies \hyp.

The converse fails. For $d\ge3$ there is a state on two sites with \hyp\ that is not PPT, and a diagonal state on five sites with \hyp\ whose random purification is not PPT.
\end{corollary}
\begin{proof}
For $s=0$ the condition in Proposition~\ref{prop:dictionary} is $M_{a,n-2a}\succeq0$. Marginals of a PPT state are PPT, and by Lemma~\ref{lem:lift}(ii) we can apply this to the marginal on $2m+r$ sites. The partial trace over $R^{\otimes n}$ preserves PPT. For $n=2a+1$ positivity of the partial transpose of $\Lambda_n(\rho_n)$ on $a$ sites gives $M_{a,1}\succeq0$. After tracing out one of these sites it gives $M_{a-1,2}\succeq0$, and Lemma~\ref{lem:two} applies.

For the last statement it suffices to consider $d=3$, since embedding three letters into $\C^d$ preserves \hyp\ and does not change the expectation values below.

\emph{Two sites.} Let
\[
 \rho_2=\tfrac19\Big(\sum_{i,j\le3}\ket{ij}\bra{ij}+\ket{12}\bra{21}+\ket{21}\bra{12}+\ket{23}\bra{32}+\ket{32}\bra{23}\Big).
\]
This is a permutation-invariant state with $L(X_{ii}X_{jj})=\frac19=L(X_{ii})L(X_{jj})$ and $L(\abs{X_{12}}^2)=L(\abs{X_{23}}^2)=\frac19$. All other second moments vanish. So $M_{1,0}\succeq0$, and \hyp\ holds. The partial transpose has the expectation value $(1-\sqrt2)/9<0$ in the unit vector $\frac12(\ket{11}-\sqrt2\ket{22}+\ket{33})$.

\emph{Five sites.} Consider diagonal states on three letters, $X=\diag(p)$, and let $g=p_1+p_2-2p_3$. For $n=5$, $a=1$ and $s=0$ the condition in Proposition~\ref{prop:dictionary} contains the inequality $L(p_1p_2p_3\,g^2)\ge0$. On the other hand, $\rho_5$ is a state with \hyp\ if and only if $L\ge0$ on the cone of the quintic forms
\[
 \sum_kp_k\sigma_k+(p_1+p_2+p_3)\sum_{i<j}p_ip_j\sigma_{ij}+\sum_\alpha c_\alpha p^\alpha
\]
with sums of squares $\sigma_k$, $\sigma_{ij}$ of forms of degree two and one, and with $c_\alpha\ge0$. This cone is closed, because all terms are nonnegative on the open simplex. Suppose that it contains $p_1p_2p_3g^2$. This form vanishes at $(1,1,1)$, so $c_\alpha=0$ and all $\sigma$ vanish there. It vanishes for $p_1=0$, so $p_1^2$ divides $\sigma_2$, $\sigma_3$ and $\sigma_{23}$, and similarly for the other coordinates. Hence $\sigma_{23}=cp_1^2$ and $\sigma_1=c'p_2^2p_3^2$, and so on. These vanish at $(1,1,1)$ only if they are zero, a contradiction. So there is a linear functional $L$ that is nonnegative on the cone and negative on $p_1p_2p_3g^2$. It is nonzero and nonnegative on all monomials, so $L((p_1+p_2+p_3)^5)>0$. After normalization $L$ defines a diagonal state on five sites with \hyp\ whose random purification is not PPT.
\end{proof}

\section{Growing dimension: lower bounds}\label{sec:lower}

We prove the lower bounds in Theorem~\ref{thm:dimension}, for all marginals and for states with a PPT random purification. Let $\Delta^{\mathrm{pur}}_k(n,d)$ be the supremum of $e_k(\rho_n)$ over all states $\rho_n$ on $(\C^d)^{\otimes n}$ with a PPT random purification, and let $\Delta^{\mathrm{pur},\diag}_k(n,d)$ be the supremum over the diagonal ones. By Corollary~\ref{cor:liftF} these are at most the corresponding suprema over states with \hyp.

\begin{theorem}\label{thm:lower}
There are absolute constants $c,k_0>0$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $d\ge k_0$ and $k_0\le k\le n$, then $\displaystyle\Delta^{\mathrm{pur}}_k(n,d)\ge c\,\min\Big\{1,\,\frac{k^2d^6}{n^4},\,\frac{k^5}{n^4}\Big\}$.
\item If $kd^3/n^2\to\infty$ and $k/n^{4/5}\to\infty$ along a sequence with $k\le n$, then $\Delta^{\mathrm{pur}}_k(n,d)\to2$.
\item If $k_0\le d\le n$ and $2\le k\le n$, then $\displaystyle\Delta^{\mathrm{pur},\diag}_k(n,d)\ge c\,\min\Big\{1,\frac{k^2d^3}{n^4}\Big\}$. If $d,k\le n$ and $kd^{3/2}/n^2\to\infty$, then $\Delta^{\mathrm{pur},\diag}_k(n,d)\to2$.
\end{enumerate}
\end{theorem}

For $k=n$ parts (i) and (ii) are Theorem~\ref{thm:dimension}(ii). Part (iii) with $k=n$ gives Theorem~\ref{thm:dimension}(iii) for $d\le n$. For $d>n$ one uses that the suprema are nondecreasing in $d$. Indeed an embedding preserves the property of having a PPT random purification by Lemma~\ref{lem:lift}(iv). It does not change $e_k$ either, because a channel from $\C^d$ onto the embedded space maps tensor powers to tensor powers and fixes $\rho_k$.

For fixed $d\ge k_0$ and $k\ge k_0d^2$ part (i) shows that $\liminf_nn^4\Delta^{\mathrm{pur}}_k(n,d)\ge c\,d^6k^2$. For $k<d\le n$ the diagonal states in (iii) give a better bound than (i).

\lead{Idea of the proof.}
The construction hides random parity equations (a random 3-XOR instance) that cannot be satisfied simultaneously but look satisfiable to all polynomials of low degree. A site shows with small probability a label that reports a partial solution of one equation. Two labels never contradict each other. In a mixture of tensor powers labels are independent given the state, and then contradictions have to occur. For Bose-symmetric states this construction is due to~\cite[Appendices~G and~H]{Z}, where the labels are placed in the $d$ populations. We take from there the equations, the truncated operator $A$ below, the repair of its positivity by tensor powers at small angles, and the argument in Lemma~\ref{lem:clique}. In the diagonal case this gives part (iii). For general states we place the labels in coherences between two orthogonal subspaces $H_0$ and $H_1$ of $\C^d$ of dimension about $d/2$, the second of which is almost unoccupied. There are about $d^2/4$ such coherences, which lowers the threshold from $n^{2/3}$ to $n^{1/3}$. The price is that the average over $U$ in the random purification hides the reference frame. We spend half of the $k$ sites on recovering it.

Constants are chosen in the order $\gamma,b,\epsilon,K_0,K_1,k_0$, each depending only on the earlier ones.

\subsection{Parity equations}

\begin{lemma}\label{lem:xor}
There is an absolute constant $\gamma>0$ such that for all large $m$ there are $10m$ equations
\[
 \chi_e(x):=x_ix_jx_k=\beta_e,\qquad\beta_e\in\{\pm1\},
\]
for $x\in\{\pm1\}^m$, each on three distinct variables, and a linear functional $\PE$ on the polynomials of degree at most $\gamma m$ on the cube $\{\pm1\}^m$, called a pseudo-expectation, with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item No $x$ satisfies more than $9m$ of the equations.
\item $\PE1=1$, $\PE\abs q^2\ge0$ if $\deg q\le\gamma m/2$, and $\PE[q(\chi_e-\beta_e)]=0$ if $\deg q\le\gamma m-3$.
\item $\sum_iD_i^2\le2000\,m$, where $D_i$ is the number of equations that contain $x_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
This is standard~\cite{Grigoriev,Schoenebeck}, see also~\cite{OWWZ}. We include a proof. Choose the triples and the signs independently and uniformly. For fixed $x$ more than $9m$ equations hold with probability at most $e^{-3.2m}$, and $2^me^{-3.2m}\to0$. The mean of $\sum_iD_i^2$ is at most $930\,m$, so (3) fails with probability less than $\frac12$. For small $\alpha>0$ the probability that some $f\le\alpha m$ triples cover at most $1.6f$ variables is at most $\sum_f[C(f/m)^{0.4}]^f\to0$. Outside this event let $\partial F$ be the set of variables that occur in an odd number of the triples of a set $F$. Counting incidences,
\begin{equation}\label{eq:expansion}
 \abs{\partial F}>\tfrac15\abs F\qquad(1\le\abs F\le\alpha m).
\end{equation}

Put $f_0=\lfloor\alpha m/2\rfloor$, $s_0=\lfloor f_0/5\rfloor$ and $\gamma<\alpha/10$, so that $\gamma m\le s_0$ for large $m$. For $\abs S\le s_0$ and $x_S=\prod_{i\in S}x_i$ let $\PE x_S=\prod_{e\in F}\beta_e$ if $S=\partial F$ with $\abs F\le f_0$, and $\PE x_S=0$ if there is no such $F$. The set $F$ is unique, because the symmetric difference of two choices has empty boundary and at most $2f_0$ elements. If $F$ is a witness for $S$ in this sense and $\abs{S\triangle e}\le s_0$, then $F\triangle\{e\}$ has at most $f_0+1$ elements. By \eqref{eq:expansion} it is empty or has fewer than $5s_0\le f_0$ elements, so it is a witness for $S\triangle e$. This proves the last property in (2). In the same way ``$S\triangle S'$ has a witness'' is an equivalence relation on the sets of size at most $s_0/2$. So the matrix $[\PE(x_Sx_{S'})]$ is a direct sum of sign matrices of rank one, and $\PE$ is nonnegative on squares.
\end{proof}

\subsection{The state}

Let $\ell=\lfloor d/2\rfloor$ and $H=H_0\oplus H_1$ with $\dim H_0=\ell$, and let $R_0=\C^\ell\subset R$. Let $\Phi=\ell^{-1/2}\sum_{i\le\ell}\ket i\ket i\in H_0\otimes R_0$ and $m=\lfloor\ell(d-\ell)/80\rfloor$, so $m\asymp d^2$. The product basis vectors $\ket\alpha\ket\eta$ of $H_1\otimes R_0$ are called \emph{cells}. We label $80m\le\ell(d-\ell)$ of them by pairs $(e,z)$ of an equation of Lemma~\ref{lem:xor} and signs $z\in\{\pm1\}^3$. The other cells carry no label. For $x\in\{\pm1\}^m$ let $x|_e$ be the restriction of $x$ to the variables of $e$, and put
\[
 v(x)=(10m)^{-1/2}\sum_e\ket{e,x|_e},\qquad w_t(x)=\cos t\;\Phi+\sin t\;v(x),\qquad\theta=\frac{bm}n,\qquad j_*=\Big\lfloor\frac{\gamma m}{12}\Big\rfloor .
\]
These are unit vectors, and their coefficients are polynomials in $x$ of degree at most three. In the basis $\{\Phi\}\cup\{\ket{e,z}\}$ let $A$ have the matrix entries of $\PE\big[P_{w_\theta(x)}^{\otimes n}\big]$ whenever row and column together contain at most $2j_*$ labels, and $0$ otherwise. The truncation is necessary since $\PE$ is defined only for low degrees, and it destroys positivity. We restore it with a small admixture of tensor powers at angles of order $m^{1/2}/n$. Let $\nu$ be the probability measure on $\R$ proportional to $\Theta(\tau)^2\de\tau$ with
\[
 \Theta(\tau)=\Big(\frac{\sin(\tau/2m)}{\tau/2m}\Big)^{2m},\qquad\text{and let}\quad G=\E_x\int P_{w_{\tau/n}(x)}^{\otimes n}\,\de\nu(\tau)
\]
with uniformly random $x\in\{\pm1\}^m$.

\begin{lemma}\label{lem:state}
There is an absolute constant $b>0$ such that for all large $m$ and all $n\ge m$ the operator
\[
 \Omega_n=\frac{A+e^{-m}G}{\Tr(A+e^{-m}G)}
\]
is a state on $\Sym^n(H\otimes R)$ that is PPT across every cut, and $\abs{\Tr(A+e^{-m}G)-1}\le e^{-cm}$. The state $\rho_n=\Tr_{R^{\otimes n}}\Omega_n$ is permutation invariant, and its random purification $\Lambda_n(\rho_n)=\int(\Id\otimes U)^{\otimes n}\Omega_n(\Id\otimes U^*)^{\otimes n}\de U$ is PPT across every cut.
\end{lemma}
\begin{proof}
All vectors are real, and the entries of $A$ and $G$ depend only on the combined multiset of the row and column indices. So $A$ and $G$ equal all their partial transposes, and it suffices to show $A+e^{-m}G\succeq0$. For a vector $y$ write
\[
 f_x(\tau)=\ip y{w_{\tau/n}(x)^{\otimes n}}=\sum_jc_j(x)\cos^{n-j}(\tau/n)\sin^j(\tau/n),\qquad\deg c_j\le3j,
\]
and let $\norm{f_x}$ be its norm in $L^2(\nu)$. Then $\ip y{Gy}=\E_x\norm{f_x}^2$. In $\ip y{Ay}$ the terms with $j,j'\le j_*$ form an expression $\PE\abs q^2$ with $\deg q\le3j_*\le\gamma m/4$, which is nonnegative. For the other terms we claim
\begin{equation}\label{eq:coeff}
 \abs{c_0}\le Cm^{1/4}\norm{f_x},\qquad\abs{c_j}\le Cm^{1/4}\Big(\frac{Cn}j\Big)^j\norm{f_x}\quad(1\le j\le2j_*) .
\end{equation}
The function $f_x$ is entire of exponential type at most $1$ and bounded on $\R$. So $f_x\Theta$ is square integrable and of exponential type at most $2$. Since $\int\Theta^2\de\tau\le C\sqrt m$, the Paley--Wiener theorem gives $\abs{f_x(\zeta)\Theta(\zeta)}\le Cm^{1/4}e^{2\abs\zeta}\norm{f_x}$. For $\abs\zeta\le m$ we have $\abs{\Theta(\zeta)}\ge e^{-\abs\zeta/10}$, hence $\abs{f_x(\zeta)}\le Cm^{1/4}e^{3\abs\zeta}\norm{f_x}$. Now $\sum_jc_js^j=(1+s^2)^{n/2}f_x(n\arctan s)$ for $\abs s<1$, and Cauchy's estimate on $\abs s=j/(C'n)$ with a large constant $C'$ proves \eqref{eq:coeff}.

By Fourier expansion on the cube $\abs{\PE g}\le2^m\,\E_x\abs g$ for $\deg g\le\gamma m$. So the terms with $j+j'\le2j_*$ and $\max(j,j')>j_*$ contribute at most
\[
 2^m\sum_{j,j'}\theta^{j+j'}\,\E_x\abs{c_jc_{j'}}\le C2^m\sqrt m\,\sum_{j,j'}\Big(\frac{Cbm}j\Big)^j\Big(\frac{Cbm}{j'}\Big)^{j'}\ip y{Gy}\le e^{-m}\ip y{Gy}
\]
in absolute value if $b$ is small, where the factor for $j=0$ is $1$. Indeed one of the indices exceeds $j_*$. Its factor is at most $(Cb/\gamma)^{j_*}$, and the other factor is at most $e^{Cbm}$. This proves $A+e^{-m}G\succeq0$.

Finally $\Tr G=1$, and $\Tr A$ is the probability that a binomial variable with $n$ trials and success probability $\sin^2\theta$ is at most $j_*$, since $\norm{v(x)}=1$. Its mean is at most $b^2m^2/n\le b^2m$, which is small compared with $j_*$. The formula for $\Lambda_n(\rho_n)$ is Lemma~\ref{lem:lift}(i), and local unitaries preserve PPT.
\end{proof}

\subsection{Reading labels without a reference frame}

Let $\Read$ be the following measurement on $k$ sites of $H\otimes R$.
\begin{enumerate}[label=\arabic*.]
\item On every site measure whether the factor $H$ is in $H_0$ or in $H_1$.
\item Let $N$ be the number of sites among the first $\lfloor k/2\rfloor$ that were found in $H_0$. On $\Sym^N(H_0\otimes R)$ apply the coherent-state measurement with density
\[
 \frac{e^{-\norm z^2}}{\pi^{\ell d}N!}\,\ket{z^{\otimes N}}\bra{z^{\otimes N}}\,\de z,\qquad z\in H_0\otimes R .
\]
Write $z=\sum_i\ket i\otimes Z\ket i$ with a $d\times\ell$ matrix $Z$, and let $\hat\iota=Z(Z^*Z)^{-1/2}$. This is an isometry $\C^\ell\to R$. The other sites of the first half are ignored.
\item On each site of the second half that was found in $H_1$ measure the cells $\ket\alpha\bra\alpha\otimes\hat\iota\ket\eta\bra\eta\hat\iota^*$, with the additional outcome $\Id\otimes(\Id-\hat\iota\hat\iota^*)$.
\end{enumerate}
Under $(\Id\otimes U)^{\otimes k}$ we have $Z\mapsto UZ$ and $\hat\iota\mapsto U\hat\iota$. So the outcomes of steps 1 and 3 have the same distribution on the marginals of $\Omega_n$ and of $\Lambda_n(\rho_n)$. On $P_u^{\otimes k}$ the outcomes of step 3 are independent and identically distributed, given step 1 and $\hat\iota$.

Step 1 separates $\Phi$ from the cells. So $\Read$ sees only those blocks of $A$ in which row and column have labels exactly on a set $F$ of the $k$ sites, $\abs F\le j_*$. After tracing out the other $n-k$ sites such a block is, up to a weight,
\[
 P_\Phi^{\otimes F^c}\otimes Y_{\abs F},\qquad Y_j=\PE\big[P_{v(x)}^{\otimes j}\big] .
\]
The $Y_j$ with $j\le j_*$ are Bose-symmetric states, and the marginal of $Y_{j+1}$ on $j$ sites is $Y_j$. So these blocks are positive although $A$ is not. The weights are the probabilities for $n$ independent trials with success probability $\sin^2\theta$, restricted to at most $j_*$ successes. If $k\ge d^2$ and $d$ is large, then $N\ge k/4$ on these blocks. The first half provides $\Phi^{\otimes N}$ exactly, and the $j$ label sites of the second half carry $Y_j$, independently of $\hat\iota$.

Let $\iota:\C^\ell\to R$ be the inclusion of $R_0$, which $\hat\iota$ estimates, and split
\[
 V:=\hat\iota^*\iota=a\,\Id+W,\qquad a=\Tr V/\ell,\qquad\Tr W=0 .
\]

\begin{lemma}[Reference frame]\label{lem:frame}
Let $V$ be obtained from $\Phi^{\otimes N}$. Its distribution is invariant under $V\mapsto h^*Vh$ for $h\in U(\ell)$, and $\norm V_\op\le1$. For every $\epsilon\in(0,1)$ there is $K_\epsilon$ such that $\E\norm W_\F^8\le\epsilon^4\ell^4$ and $\E\abs a^8\ge1-\epsilon$ if $d\ge K_\epsilon$ and $N\ge K_\epsilon d^2$.
\end{lemma}
\begin{proof}
The density of $z$ is proportional to $e^{-\norm z^2}\abs{\ip\Phi z}^{2N}$. Hence $Z=\zeta\iota/\sqrt\ell+\Xi$, where $\zeta$ has a uniform phase, $\abs\zeta^2$ has the Gamma distribution with parameter $N+1$, and $\Xi$ is an independent standard complex Gaussian matrix conditioned on $\Tr\iota^*\Xi=0$. The matrices $\Xi_0=\iota^*\Xi$ and $\Xi_1=(\Id-\iota\iota^*)\Xi$ are independent. With
\[
 g=\frac{\sqrt\ell}\zeta\,\Xi_0,\qquad B=\frac\ell{\abs\zeta^2}\,\Xi_1^*\Xi_1\qquad\text{we get}\qquad V=\frac{\bar\zeta}{\abs\zeta}\big[(\Id+g)^*(\Id+g)+B\big]^{-1/2}(\Id+g)^* .
\]
The distribution of $(\zeta,\Xi_0,\Xi_1)$ is invariant under $\Xi_0\mapsto h^*\Xi_0h$, $\Xi_1\mapsto\Xi_1h$, which maps $V$ to $h^*Vh$. With probability at least $1-Ce^{-cd}$ we have $\abs\zeta^2\ge N/2$ and $\norm{\Xi_0}_\op,\norm{\Xi_1}_\op\le C\sqrt d$. Then $\norm g_\op\le Cd/\sqrt N$ and $\norm B_\op\le Cd^2/N$, so $V$ differs from $(\bar\zeta/\abs\zeta)\Id$ by at most $Cd/\sqrt N\le CK_\epsilon^{-1/2}$ in operator norm. This gives $\norm W_\F\le CK_\epsilon^{-1/2}\sqrt\ell$ and $\abs a\ge1-CK_\epsilon^{-1/2}$. In the remaining cases $\norm W_\F\le\norm V_\F\le\sqrt\ell$.
\end{proof}

We call a label $c=(e,z)$ \emph{good} if $z$ satisfies the equation $e$, and let $1_c(x)$ be the indicator function of $x|_e=z$, a polynomial of degree $3$. There are $40m$ good labels, and $\PE$ sees only these. For every $e$ the sum of $\PE1_{(e,z)}$ over the four good labels $(e,z)$ is $1$.

\begin{lemma}[Few labels]\label{lem:few}
Let $r\le4$, let $\mathcal Z$ be a set of $r$-tuples of good labels, and for $I\subset[r]$ put
\[
 n_I(\mathcal Z)=(10m)^{-r}\sum_{(c_1,\dots,c_r)\in\mathcal Z}\PE\prod_{i\notin I}1_{c_i}(x) .
\]
Let $\Prob(\mathcal Z)$ be the probability that $r$ given label sites of the second half are read as a tuple in $\mathcal Z$. If $m$ is large, $d\ge K_\epsilon$ and $N\ge K_\epsilon d^2$, then
\[
 \big|\Prob(\mathcal Z)^{1/2}-n_\emptyset(\mathcal Z)^{1/2}\big|\le C\sqrt\epsilon\sum_{I\subset[r]}n_I(\mathcal Z)^{1/2} .
\]
\end{lemma}
\begin{proof}
Write $v(x)=\sum_\alpha\ket\alpha\otimes v^\alpha(x)$ with $v^\alpha(x)\in\C^\ell$. For a matrix $T$ on $\C^\ell$ and a cell $c=(\alpha,\eta)$ let $(Tv)_c=\bra\eta T\ket{v^\alpha(x)}$. The $r$ sites carry $Y_r$, so
\[
 \Prob(\mathcal Z)=\E\sum_{(c_i)\in\mathcal Z}\PE\prod_{i\le r}\abs{(Vv)_{c_i}}^2,\qquad(Vv)_c=a\,v_c+(Wv)_c .
\]
As $\PE$ is nonnegative on squares, $\Prob(\mathcal Z)^{1/2}$ is a seminorm of the family of polynomials $\prod_i(Vv)_{c_i}$, $(c_i)\in\mathcal Z$. We expand the product and use the triangle inequality. The term without $W$ has seminorm $(\E\abs a^{2r})^{1/2}n_\emptyset(\mathcal Z)^{1/2}$, because $\abs{v_c}^2=(10m)^{-1}1_c$ on the cube, and $1-\epsilon\le\E\abs a^{2r}\le1$. It remains to show that the term with $W$ exactly in the factors $i\in I$, $t=\abs I\ge1$, has squared seminorm at most $C\epsilon^t\,n_I(\mathcal Z)$.

Fix a tuple with $c_i=(\alpha_i,\eta_i)$. We drop the factors $\abs a\le1$. Then
\[
 \E\prod_{i\in I}\abs{(Wv)_{c_i}}^2=\ip\psi{\cW\psi},\qquad\psi=\bigotimes_{i\in I}v^{\alpha_i}(x),\quad\cW=\E\bigotimes_{i\in I}W^*\ket{\eta_i}\bra{\eta_i}W .
\]
We claim that $\norm\cW_\op\le C\epsilon^t\ell^{-t}$. By Lemma~\ref{lem:frame} $\cW$ commutes with $Q^{\otimes t}$ for all diagonal unitaries $Q$. So the matrix elements of $\cW$ between product basis vectors of $(\C^\ell)^{\otimes t}$ vanish unless these are permutations of each other. By H\"older's inequality
\[
 \norm\cW_\op\le t!\,\max_\xi\ip\xi{\cW\xi}\le t!\,\max_{\eta,\eta'}\E\abs{\bra\eta W\ket{\eta'}}^{2t} .
\]
By invariance we may replace $\ket\eta$ and $\ket{\eta'}$ by $h\ket\eta$ and $h\ket{\eta'}$ with a Haar-random $h\in U(\ell)$. By polarization it then suffices to bound $\bra uW\ket u$ for a uniformly random unit vector $u$. For fixed $W$
\[
 \E_u\abs{\bra uW\ket u}^{2t}=\frac1{\ell(\ell+1)\cdots(\ell+2t-1)}\sum_{\pi\in S_{2t}}\ \prod_{\text{cycles of }\pi}\Tr(\,\cdots)\le(2t)!\,\frac{\norm W_\F^{2t}}{\ell^{2t}} .
\]
Here the trace for a cycle contains one factor $W$ or $W^*$ for each element. Fixed points give $\Tr W=0$, and the trace for a longer cycle is at most $\norm W_\F$ to the power of its length. As $2t\le8$, Lemma~\ref{lem:frame} gives $\E\norm W_\F^{2t}\le\epsilon^t\ell^t$, and the claim follows.

Since $\norm\cW_\op\Id-\cW\succeq0$, the difference $\norm\cW_\op\norm\psi^2-\ip\psi{\cW\psi}$ is a sum of squares of polynomials in $x$. So under $\PE$, also in the presence of other squares, we may bound $\ip\psi{\cW\psi}$ by $\norm\cW_\op\prod_{i\in I}\norm{v^{\alpha_i}}^2$. Further $\norm{v^\alpha}^2=(10m)^{-1}\sum_c1_c$, where the sum runs over the labelled cells in row $\alpha$. There are at most $\ell$ of them, and $1-1_c=(1-1_c)^2$ on the cube. So in the same way we may bound $\norm{v^\alpha}^2$ by $\ell/(10m)$. The squared seminorm is therefore at most
\[
 C\epsilon^t\ell^{-t}\Big(\frac\ell{10m}\Big)^t\sum_{(c_i)\in\mathcal Z}\PE\prod_{i\notin I}\abs{v_{c_i}}^2=C\epsilon^t\,n_I(\mathcal Z) .\qedhere
\]
\end{proof}

Let $\mathcal E$ be the set of pairs of good labels with the same equation. Let $\mathcal K$ be the set of pairs of good labels with different equations that disagree on a common variable, and let $\mathcal E_3$ be the set of triples with the same equation. Under the assumptions of Lemma~\ref{lem:few}
\begin{equation}\label{eq:pairs}
\begin{gathered}
 \Prob(\text{a label site is not read as a good label})\le C\sqrt\epsilon,\qquad\Prob(\mathcal E)=\frac{1+O(\sqrt\epsilon)}{10m},\qquad\Prob(\mathcal K)\le\frac{C\epsilon}m,\\
 \Prob(\mathcal E_3)\le\frac C{m^2},\qquad\Prob(\mathcal E\times\mathcal E)\le\frac{1+C\sqrt\epsilon}{(10m)^2} .
\end{gathered}
\end{equation}
Indeed, for one site and the set of all good labels $n_\emptyset=1$ and $n_{\{1\}}=4$. A good label $(e,z)$ has at most $4(1+\sum_{i\in e}D_i)$ partners in $\mathcal E\cup\mathcal K$, and $\sum_e(1+\sum_{i\in e}D_i)=10m+\sum_iD_i^2\le Cm$ by Lemma~\ref{lem:xor}(3). So all $n_I(\mathcal E)$ and $n_I(\mathcal K)$ are at most $C/m$, while $n_\emptyset(\mathcal E)=1/(10m)$ and $n_\emptyset(\mathcal K)=0$. In the same way all $n_I(\mathcal E_3)$ and $n_I(\mathcal E\times\mathcal E)$ are at most $C/m^2$, and $n_\emptyset(\mathcal E\times\mathcal E)=1/(10m)^2$.

\subsection{Proof of Theorem~\ref{thm:lower}}

\begin{lemma}\label{lem:clique}
Let $a_s=\prod_{i=0}^{s-1}\big(1-\frac i{9m}\big)$. If $s$ good labels are independent and identically distributed, then the probability that no pair of them is in $\mathcal E\cup\mathcal K$ is at most $a_s$. For $s\le\sqrt m$ we have $1-a_s\ge\frac{35}{36}\cdot\frac{s(s-1)}{18m}$.
\end{lemma}
\begin{proof}
Call a set of good labels consistent if no pair of distinct elements is in $\mathcal E\cup\mathcal K$. Then its labels extend to an assignment $x$ that satisfies all their equations. So a consistent set has at most $9m$ elements by Lemma~\ref{lem:xor}(1). The probability in question is $s!$ times the sum of the products of the probabilities of the elements over all consistent sets of size $s$. It is affine in the probabilities of two labels that form a pair in $\mathcal E\cup\mathcal K$ if their sum is fixed. So one may move all the mass onto a consistent set without decreasing it. On a consistent set uniform weights are optimal, and the value increases with the size of the set. Finally $a_s\le e^{-y}$ with $y=s(s-1)/(18m)\le\frac1{18}$, and $1-e^{-y}\ge y(1-y/2)$.
\end{proof}

Recall that $e_k(\rho_n)$ is the distance of the marginal of $\Lambda_n(\rho_n)$ on $k$ sites from the convex hull of the states $P_u^{\otimes k}$, and that $\Delta^{\mathrm{pur}}_k(n,d)$ is nondecreasing in $d$. Let $S=\lfloor\sqrt m\rfloor$.

\step{Part \textup{(i)}.}
We show that $e_k(\rho_n)\ge c\min\{1,k^2d^6/n^4\}$ for $d\ge K_0$ and $K_1d^2\le k\le n$. This suffices. If $k<K_1d^2$, we replace $d$ by $\lfloor(k/K_1)^{1/2}\rfloor$, which is at least $K_0$ if $k\ge k_0:=K_1(K_0+1)^2$. Then $k^2d^6/n^4$ becomes a quantity of order $k^5/n^4$.

We assign a score to every outcome of $\Read$. Take the first $S$ sites of the second half that were found in $H_1$, or all of them if there are fewer. Suppose that $s$ of them are read as good labels. The score is $1-a_s$ if no pair of these is in $\mathcal E\cup\mathcal K$, and $-a_s$ otherwise. By Lemma~\ref{lem:clique} the mean score is at most $0$ on every $P_u^{\otimes k}$. It is the expectation value of an observable of norm at most one. So $e_k(\rho_n)$ is at least the mean score of $\Omega_n$.

Consider first $A$, given that $j$ sites of the second half carry labels, and let $j'=\min(j,S)$. The mean of $s(s-1)$ is $j'(j'-1)$ times the probability that two given label sites are read as good labels. By Lemma~\ref{lem:clique} and \eqref{eq:pairs} the mean score is at least
\[
 \frac{j'(j'-1)}2\bigg[\frac{35}{36}\cdot\frac{1-C\sqrt\epsilon}{9m}-\frac{1+C\sqrt\epsilon}{10m}\bigg]\ge\frac{j'(j'-1)}{400\,m}
\]
if $\epsilon$ is small. We fix such an $\epsilon$, and then $K_0$ and $K_1$. The number $j$ is binomial with a mean $\bar\jmath$ between $kb^2m^2/(4n^2)$ and $kb^2m^2/n^2$, restricted to at most $j_*$ labels on all sites. The number of labels on the other sites is independent of $j$ and has a mean of at most $b^2m$, much smaller than $j_*$. So the restriction changes the following bounds only by a constant factor. We have $\Prob(j=2)\ge c\,\bar\jmath^{\,2}$ if $\bar\jmath\le4$, and $\Prob(j\ge\bar\jmath/2)\ge c$ otherwise. Hence the contribution of $A$ to the mean score is at least $c\min\{1,\bar\jmath^{\,2}/m\}\ge c'\min\{1,k^2m^3/n^4\}$. On $G$ the mean score is at least minus the probability that two sites are found in $H_1$, so at least $-\min\{1,k^2\int\tau^4\de\nu/n^4\}\ge-C\min\{1,k^2m^2/n^4\}$. This enters with the weight $e^{-m}$. As $m\asymp d^2$, part (i) follows.

\step{Part \textup{(ii)}.}
We may lower $d$ so that also $k/d^2\to\infty$, for example to at most $k^{1/2}(n^{4/5}/k)^{1/12}$. Since $k\le n$ and $kd^3/n^2\to\infty$, we have $d\to\infty$. So \eqref{eq:pairs} holds with some $\epsilon\to0$. Moreover $\bar\jmath\asymp kd^4/n^2$ is much larger than $d\asymp S$, so there are integers $g\to\infty$ with $2gS\le\bar\jmath$. Divide the first $gS$ sites of the second half that were found in $H_1$ into $g$ groups of $S$ sites, and let $q$ be the average of the scores of the groups, or $0$ if there are too few such sites.

On $P_u^{\otimes k}$ the scores of the groups are independent with means at most $0$, given step 1 and $\hat\iota$. By Chebyshev's inequality $\Prob(q\ge\frac1{400})\to0$ uniformly in $u$.

On $\Omega_n$ there are at least $gS$ label sites in the second half with probability tending to $1$. The mean fraction of sites that are not read as good labels is at most $C\sqrt\epsilon$. So with probability tending to $1$ the average of $s(s-1)$ over the groups is at least $(1-o(1))S^2$, and the average of $1-a_s$ is at least $\frac{35}{648}-o(1)$. The number of pairs within groups that are read as elements of $\mathcal K$ has mean at most $C\epsilon g$. The number $y$ of pairs within groups that are read as elements of $\mathcal E$ has mean $(1+O(\sqrt\epsilon))\,gS(S-1)/(20m)$. By the bounds for $\mathcal E_3$ and $\mathcal E\times\mathcal E$ in \eqref{eq:pairs}, applied to two pairs with one common site and to disjoint pairs, its variance is at most $C(g+\sqrt\epsilon\,g^2)$. So with probability tending to $1$ we have $y/g\le\frac1{20}+o(1)$ and
\[
 q\ge\frac{35}{648}-\frac1{20}-o(1)\ge\frac1{400} .
\]
Hence $\Read$ distinguishes $\Omega_n$ from all mixtures of the states $P_u^{\otimes k}$ with error probability tending to $0$, and $e_k(\rho_n)\to2$.

\step{Part \textup{(iii)}.}
Let now $m=\lfloor(d-1)/80\rfloor$, so $m\asymp d$, and let $0$ and the $80m\le d-1$ labels $(e,z)$ be distinct letters. Repeat the construction of $\Omega_n$ with $\ket0\ket0$ in place of $\Phi$ and with $\ket c\ket c$ in place of the cell with label $c$. Lemma~\ref{lem:state} and its proof hold for every orthonormal system, and $d\le n$ implies $n\ge m$. The state $\rho_n=\Tr_{R^{\otimes n}}\Omega_n$ is diagonal, because the factors $R$ record all letters. On $\rho_k$ the labels can be read directly from the letters. No sites are spent on a reference frame, and \eqref{eq:pairs} holds with $\epsilon=0$. On $\sigma^{\otimes k}$ the letters are independent and identically distributed for every $\sigma\in\D$, diagonal or not. So the arguments in (i) and (ii) apply for all $2\le k\le n$, with all $k$ sites in place of the second half. Now $\bar\jmath\asymp km^2/n^2$ and $m\asymp d$. So the mean score is at least $c\min\{1,k^2d^3/n^4\}$, and $\bar\jmath/\sqrt m\to\infty$ if $kd^{3/2}/n^2\to\infty$.\hfill$\square$

\begin{remark}[Upper bounds for PPT random purifications]\label{rem:thresholds}
For states with a PPT random purification the thresholds in Theorem~\ref{thm:lower} are sharp. This follows from upper bounds for Bose-symmetric states in~\cite{Z}. Consider a state on $\Sym^n(\C^D)$ whose partial transpose on $\lfloor n/2\rfloor$ sites is positive. By \cite[Propositions~31, 32 and~35]{Z}, its marginal on $k\le n$ sites has distance at most
\[
 C\min\Big\{1,\,\frac{kD^{1/2}}n,\,\frac{kD^{3/2}}{n^2},\,\frac{k^{3/2}D^{5/2}}{n^3},\,\frac{k^2D^4}{n^4}\Big\}
\]
from the convex hull of the states $P_u^{\otimes k}$. By Lemma~\ref{lem:lift}(ii) and~(iii) we can apply this to the random purification, where $D=d^2$. If the partial transpose of $\Lambda_n(\rho_n)$ on $\lfloor n/2\rfloor$ sites is positive, then
\begin{equation}\label{eq:pptupper}
 e_k(\rho_n)\le C\min\Big\{1,\,\frac{kd}n,\,\frac{kd^3}{n^2},\,\frac{k^{3/2}d^5}{n^3},\,\frac{k^2d^8}{n^4}\Big\}\qquad(2\le k\le n).
\end{equation}
If $\rho_n$ is also diagonal, then $d$ can be replaced by $d^{1/2}$. In this case let $\rho_n'$ be the state on $\Sym^n(\C^d)$ that is diagonal in the occupation number basis and has the same distribution of occupation numbers as $\rho_n$. Proposition~\ref{prop:dictionary} with vectors $u=g\,\ket I\ket J$, where $g$ is a polynomial and the words $I$ and $J$ have no letter in common, shows that the partial transpose of $\rho_n'$ on $\lfloor n/2\rfloor$ sites is positive. So the bounds of~\cite{Z} apply with $D=d$, and dephasing in the product basis turns the marginals of $\rho_n'$ into those of $\rho_n$.

Together with Theorem~\ref{thm:lower} it follows that, as $n\to\infty$, $\Delta^{\mathrm{pur}}_n(n,d)\to0$ if and only if $d=o(n^{1/3})$. If $k/n^{4/5}\to\infty$, then $\Delta^{\mathrm{pur}}_k(n,d)\to0$ if and only if $kd^3=o(n^2)$. For $2\le k\le n$ and $d\le n$ we have $\Delta^{\mathrm{pur},\diag}_k(n,d)\to0$ if and only if $kd^{3/2}=o(n^2)$. We use these bounds nowhere else, and we do not know whether they extend to \hyp.
\end{remark}

\section{Exact marginals in small dimension}\label{sec:exact}

In this section we prove the entries $e_k=0$ in Table~\ref{tab:exact}. The set $\cC_k$ is compact and convex. So $\rho_k\in\cC_k$ if and only if
\begin{equation}\label{eq:separation}
 L(f)\ge0\quad\text{for all }f(X)=\Tr(WX^{\otimes k})\text{ with Hermitian }W\text{ and }f\ge0\text{ on }\D .
\end{equation}

\subsection{Two letters, and two sites}

\begin{proposition}\label{prop:exact}
Let $\rho_n$, $n\ge2$, satisfy \hyp.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $d=2$ and $\rho_n$ is diagonal, then $\rho_n\in\cC_n$.
\item If $d=2$, then $\rho_2\in\cC_2$.
\item If $d\le4$ and $\rho_n$ is diagonal, then $\rho_2\in\cC_2$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) For diagonal states only the restriction of $f$ to $X=\diag(t,1-t)$ matters. If it is nonnegative on $[0,1]$, then \eqref{eq:lukacs}, rescaled to $[0,1]$, writes it as $\sigma_0(t)+t(1-t)\sigma_1(t)$ for even $n$ and as $t\sigma_0(t)+(1-t)\sigma_1(t)$ for odd $n$, with sums of squares $\sigma_0,\sigma_1$ and all terms of degree at most $n$. Since $t=X_{11}$ and $1-t=X_{22}$, all terms are nonnegative under $L$. This is the moment problem on an interval, compare \cite{Leonetti}.

(ii) Let $f$ be a quadratic form on the Hermitian $2\times2$ matrices that is nonnegative for $X\succeq0$. Then it is nonnegative for all $X$ with $\det X\ge0$, because $f(-X)=f(X)$. By the S-lemma~\cite{PT} there is $\lambda\ge0$ such that $f-\lambda\det$ is a positive semidefinite quadratic form, that is, a sum of squares of linear forms. We have $L(\ell^2)\ge0$ for real linear forms $\ell$ since $M_{1,0}\succeq0$. If $\mathsf{SWAP}$ is the operator that exchanges the two sites, then
\[
 L(\det X)=\tfrac12L\big((\Tr X)^2-\Tr X^2\big)=\tfrac12\Tr\big((\Id-\mathsf{SWAP})\rho_2\big)\ge0 .
\]
So $L(f)\ge0$, and \eqref{eq:separation} holds for $k=2$.

(iii) Here $f(\diag(p))=p^\T Qp$ with a copositive $d\times d$ matrix $Q$, where $d\le4$. Every such matrix is the sum of a positive semidefinite and an entrywise nonnegative matrix~\cite{Diananda}. The corresponding terms are nonnegative under $L$, because $M_{1,0}\succeq0$ and $\rho_2\succeq0$.
\end{proof}

For five and more letters copositive matrices of a new type appear, and (iii) fails (Section~\ref{sec:rates}). The proof of (ii) shows that a state $\rho_2$ of two qubits is a mixture of states $\sigma\otimes\sigma$ if and only if it is permutation invariant with $M_{1,0}\succeq0$. In terms of the Bloch vector $x$ of the marginal and the correlation matrix $T_{ij}=\Tr(\rho_2\,\sigma_i\otimes\sigma_j)$ this condition reads
\[
 \begin{pmatrix}1&x^\T\\x&T\end{pmatrix}\succeq0 .
\]

\subsection{Three qubits}

We prove Theorem~\ref{thm:cubic}. Write $X=\begin{psmallmatrix}p&\bar z\\z&q\end{psmallmatrix}$ and $\Delta=\det X=pq-\abs z^2$.

\begin{lemma}\label{lem:cubiczero}
Let $c$ be a real cubic form on Hermitian $2\times2$ matrices with $c(X)\ge0$ for $X\succeq0$ and $c(\ket2\bra2)=0$. Then
\[
 p\,c(X)=\sum_kR_k(X)^2+\Delta\sum_jL_j(X)^2
\]
with finitely many $R_k$ in the real span of $\Delta$ and the real quadratic forms in $(p,z)$, and real linear forms $L_j$ in $(p,z)$.
\end{lemma}
\begin{proof}
The coefficient of $q^3$ in $c$ is $c(\ket2\bra2)=0$. At $q=1$ and $p=\abs z^2$ we have $c=\ell(z)+O(\abs z^2)\ge0$ as $z\to0$, where the real linear form $\ell$ collects the terms $q^2z$ and $q^2\bar z$. So $\ell=0$.

Set $p=1$ and use $\tau=q-\abs z^2\ge0$ instead of $q$. Then $c=\kappa\tau^2+2\tau P(z)+E(z)$ with $\kappa\ge0$, $\deg P\le2$ and $\deg E\le4$. The parts of highest degree are $E_4=\abs z^2N$ and $P_2=\frac12(\kappa\abs z^2+N)$ with a quadratic form $N$. As $E\ge0$ we have $N\ge0$, and hence $P_2\ge\sqrt{\kappa E_4}$.

If $\kappa=0$, then $P,E\ge0$. Both are sums of squares, $E$ by Hilbert's theorem on quartic polynomials in two variables. If $\kappa>0$, we scale to $\kappa=1$. Nonnegativity for all $\tau\ge0$ means $E\ge0$ and $P\ge-\sqrt E$. Let $t_0\ge0$ be the minimum of $P+\sqrt E$. It is attained at some $z_0$, since $P_2\ge\frac12\abs z^2$. By Hilbert's theorem $E=\abs{\mathbf q}^2$ for a vector $\mathbf q$ of real quadratic polynomials. There is a real vector $w$ with $\abs w\le1$ such that $\tilde q=w\cdot\mathbf q$ agrees with $P-t_0$ at $z_0$ to first order. If $E(z_0)>0$, one takes $w=-\mathbf q(z_0)/\abs{\mathbf q(z_0)}$. If $E(z_0)=0$, one uses that $\abs{\nabla P(z_0)\cdot\xi}\le\abs{D\mathbf q(z_0)\,\xi}$ for all $\xi$ by minimality. So $P-t_0-\tilde q$ is the quadratic form $P_2-\tilde q_2$ in $z-z_0$, which is nonnegative because $\abs{\tilde q_2}\le\sqrt{E_4}\le P_2$. Now
\[
 c=(\tau+\tilde q)^2+2\tau(P-\tilde q)+(E-\tilde q^2) .
\]
Here $P-\tilde q$ is a sum of squares of affine functions, and $E-\tilde q^2=\mathbf q^\T(\Id-ww^\T)\mathbf q$ is a sum of squares of quadratic polynomials. We homogenize with $p$, using $c(X)=p^3c(1,z/p,q/p)$ and $\tau=\Delta/p^2$ at this point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
\step{Step 1: reduction to a zero at a pure state.}
The cone of all cubic forms $c$ that are nonnegative on positive matrices is closed and pointed, so it is generated by its extreme rays. We claim that an extreme $c$ vanishes at some pure state. Suppose not. If $c>0$ on $\D$, then $c-\varepsilon(\Tr X)^3$ belongs to the cone for small $\varepsilon>0$. So $c$ is a multiple of $(\Tr X)^3$, which is not extreme. Otherwise $c$ vanishes at an interior point $x_0$ of the Bloch ball. On the chord through $x_0$ in the direction of a unit vector $e$ we have $c=\alpha s^2+\beta s^3$ with $s=(x-x_0)\cdot e$, since the zero is a minimum. The function $\alpha+\beta s$ is nonnegative on the chord and positive at its ends, hence positive on the chord. By compactness $c\ge\varepsilon\abs{x-x_0}^2$ on the ball. In homogeneous form this means that $c-\varepsilon\Tr X\sum_{i\le3}\ell_i(X)^2$ belongs to the cone, where $\ell_i(X)=\Tr\sigma_iX-x_{0,i}\Tr X$. So $c$ is a multiple of $\Tr X\sum_i\ell_i^2$, which is not extreme, a contradiction.

The assertion of the theorem is invariant under $X\mapsto VXV^*$ with unitary $V$. So we may assume $c(\ket2\bra2)=0$ and use Lemma~\ref{lem:cubiczero}.

\step{Step 2: relations.}
Set $q=1$, so $p=\Delta+z\bar z$. Replacing $z\bar z$ by $p-\Delta$ we can write
\[
 R_k=\alpha_kz^2+\bar\alpha_k\bar z^2+\beta_k\Delta+pG_k,\qquad L_j=\lambda_jz+\bar\lambda_j\bar z+ph_j
\]
with real $\beta_k,h_j$ and real polynomials $G_k$ of degree at most one in $(z,\bar z,p)$. The polynomial $p=\Delta+z\bar z$ divides $\sum R_k^2+\Delta\sum L_j^2$. Put $\Delta=-z\bar z$ with independent variables $z,\bar z$ and compare coefficients:
\begin{equation}\label{eq:relations}
\begin{gathered}
 \sum_k\alpha_k^2=0,\qquad\sum_k\alpha_k\beta_k=-\nu,\qquad\sum_k\beta_k^2=2(e-a),\\
 a=\sum_k\abs{\alpha_k}^2,\qquad e=\sum_j\abs{\lambda_j}^2,\qquad\nu=\tfrac12\sum_j\lambda_j^2 .
\end{gathered}
\end{equation}
The vectors $(\alpha_k)$ and $(\bar\alpha_k)$ are orthogonal with squared norm $a$, and both have an inner product of modulus $\abs\nu$ with $(\beta_k)$. Hence $2\abs\nu^2\le a\cdot2(e-a)$. So there are $u_i,v_i\in\C$, $i=1,2$, with $\sum\abs{u_i}^2=a$, $\sum\abs{v_i}^2=e-a$ and $\sum u_i\bar v_i=\nu$.

\step{Step 3: division by $p$.}
Write $\Delta=\abs y^2$ with a new complex variable $y$, so $p=\abs z^2+\abs y^2$. Expanding with \eqref{eq:relations},
\begin{align*}
 \sum_k\big(\alpha_kz^2+\bar\alpha_k\bar z^2+\beta_k\abs y^2\big)^2&=2\sum_i\big|u_iz^2-v_i\abs y^2\big|^2,\\
 \sum_j\big(\lambda_jz+\bar\lambda_j\bar z\big)^2&=2\sum_i\big|u_iz+v_i\bar z\big|^2 .
\end{align*}
The pairwise products of $\operatorname{Re}z^2$, $\operatorname{Im}z^2$, $\abs y^2$ are linearly independent, and so are those of $\operatorname{Re}z$, $\operatorname{Im}z$. In each identity the real functions on the left and $\sqrt2$ times the real and imaginary parts on the right therefore have the same Gram matrix of coefficients. After adding zeros they differ by an orthogonal matrix. Applying these orthogonal matrices to $(R_k)$ and $(L_j)$ we get
\begin{align*}
 \sum_kR_k^2&=2\sum_i\big|u_iz^2-v_i\abs y^2+pG'_i\big|^2+p^2\sum_lK_l^2,\\
 \sum_jL_j^2&=2\sum_i\big|u_iz+v_i\bar z+pg_i\big|^2+p^2\sum_lk_l^2
\end{align*}
with complex $G'_i$ and real $K_l$ of degree at most one in $(z,\bar z,p)$, and constants $g_i\in\C$, $k_l\in\R$. For one $i$, dropping the index, let $A=uz^2-v\abs y^2+pG'$ and $B=y(uz+v\bar z+pg)$. Then
\begin{align*}
 A\bar z+B\bar y&=pf,&f&=uz+G'\bar z+g\Delta,\\
 Bz-Ay&=pyh,&h&=v-G'+gz .
\end{align*}
Since $(\abs A^2+\abs B^2)(\abs z^2+\abs y^2)=\abs{A\bar z+B\bar y}^2+\abs{Bz-Ay}^2$, we get $\abs A^2+\abs B^2=p(\abs f^2+\Delta\abs h^2)$. Dividing $p\,c=\sum R_k^2+\Delta\sum L_j^2$ by $p$ gives, at $q=1$,
\begin{equation}\label{eq:divided}
 c=2\sum_i\big(\abs{f_i}^2+\Delta\abs{h_i}^2\big)+p\sum_lK_l^2+p\Delta\sum_lk_l^2 .
\end{equation}

\step{Step 4: the form $b^*Xb$.}
At $q=1$ we have $b^*Xb=\abs{b_2+zb_1}^2+\Delta\abs{b_1}^2$. The three kinds of terms in \eqref{eq:divided} are given by
\[
 b=\sqrt2\,\big(\bar G'-\bar v-\bar g\bar z,\ \bar u\bar z+\bar vz+\bar gp\big),\qquad b=(K,0),\qquad b=k\,(-\bar z,p) .
\]
For the first, $b_2+zb_1=\sqrt2\,\bar f$ and $b_1=-\sqrt2\,\bar h$. All entries have degree at most one in $(z,\bar z,p)$. Homogenizing with $q$ makes them linear in $X$. The identity of cubic forms holds for all $X$, because it holds at $q=1$. This proves the first statement of the theorem.

\step{Step 5: exactness.}
If $M_{1,1}\succeq0$, then $L(b(X)^*Xb(X))\ge0$ for every linear $b$. So $L(c)\ge0$ for every cubic form that is nonnegative on $\D$, and $\rho_3\in\cC_3$ by \eqref{eq:separation}. The converse is clear.
\end{proof}

\begin{remark}\label{rem:ghz}
Being PPT across every cut is a weaker condition than $M_{1,1}\succeq0$. Let $\rho_3=\frac{1-g-w}8\Id+g\ket{\mathrm{GHZ}}\bra{\mathrm{GHZ}}+w\ket{\mathrm W}\bra{\mathrm W}$ be a state from the family studied in \cite{Szalay}. At $g=w=\frac15$ it is PPT across every cut, and the smallest eigenvalue of its partial transposes is $(13-4\sqrt{10})/120$. In Bloch coordinates $x_1^2(1-x_1)=b^*Xb$ with $b=\sqrt2\,x_1\ket-$. But
\[
 L\big(x_1^2(1-x_1)\big)=\tfrac23w-g=-\tfrac1{15},
\]
so $M_{1,1}\not\succeq0$ and $\rho_3\notin\cC_3$.
\end{remark}

\section{Lower bounds in small dimension}\label{sec:rates}

\begin{theorem}\label{thm:rates}
There is an absolute constant $c>0$ and for every $n$ there are states with a PPT random purification and the following errors.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A state of $n\ge4$ qubits with $e_k\ge c\,k^2/n^4$ for all $4\le k\le n$.
\item A Bose-symmetric state on $(\C^3)^{\otimes n}$, $n\ge2$, with $e_k\ge c\,k^2/n^4$ for all $2\le k\le n$.
\item A diagonal state on four letters, $n\ge3$, with $e_k\ge c\,k^2/n^4$ for all $3\le k\le n$, and a diagonal state on five letters, $n\ge2$, with $e_k\ge c\,k^2/n^4$ for all $2\le k\le n$.
\item A diagonal state on three letters, $n\ge3$, with $e_k\ge c\,k^3/n^6$ for all $3\le k\le n$.
\end{enumerate}
By embedding, these bounds also hold in every larger dimension.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
(i) This is Theorem~\ref{thm:rates}(b). (ii) The first statement is Proposition~\ref{prop:exact}(ii) and Theorem~\ref{thm:cubic}, since $e_k\le e_{k'}$ for $k\le k'$. The second one is Theorem~\ref{thm:rates}(a).
\end{proof}

For Bose-symmetric states, \cite[Theorem~25(i)]{Z} proves a bound of the same order as in (b) even for the distance from all fully separable states and for local measurements. The idea of the proof of Theorem~\ref{thm:rates} is to place a nonnegative polynomial that is not a sum of squares at distance $1/n$ from a point of $\D$, measured on purifications.

\subsection{Local functionals}

Let $A_0,\dots,A_N$ be $d\times d$ matrices that are orthonormal for $\operatorname{Re}\Tr A^*B$. For $v\in\R^N$ let
\[
 T(v)=\cos\abs v\,A_0+\frac{\sin\abs v}{\abs v}\sum_{i=1}^Nv_iA_i,\qquad X(v)=T(v)T(v)^* .
\]
This is a geodesic chart of a sphere of purifications, so $X(v)\in\D$. Let $P\ge0$ be a polynomial of even degree $h$ on $\R^N$ that is not a sum of squares. The leading forms of squares do not cancel, so $P$ is not a sum of squares of polynomials of any degree. The cone of sums of squares of degree at most $2h$ is closed. Hence there is a real linear functional $\phi$ on polynomials of degree at most $2h$, extended complex linearly, with $\phi(\abs q^2)\ge0$ for $\deg q\le h$ and $\phi(P)<0$. As $\phi(P)^2\le\phi(1)\,\phi(P^2)$ we have $\phi(1)>0$, and we normalize $\phi(1)=1$.

\begin{lemma}\label{lem:local}
There are a probability measure $\nu_0$ on $\R^N$ with finite moments of order $h$ and a constant $C_\phi$, depending only on $N$ and $\phi$, such that for all $B,n\ge1$ the functional
\[
 L(F)=\frac{\phi\big(\tau[F(X(\tfrac s{Bn}))]\big)+C_\phi B^{-h-1}\int F(X(\tfrac vn))\,\de\nu_0(v)}{1+C_\phi B^{-h-1}}\qquad(F\in\cP_n)
\]
is the moment functional of a state with a PPT random purification. Here $\tau$ takes the Taylor polynomial of degree $2h$ in $s$.
\end{lemma}
\begin{proof}
We have $L(1)=1$. By the first part of the proof of Proposition~\ref{prop:dictionary} it suffices that $L(F_f)\ge0$ for all $f$ and $F_f$ as in \eqref{eq:Ff} and all $a\le n$. The case $a=0$ gives positivity of the state. Put $f_U(v)=f(T(\frac vn)U)$. For complex $v$ we have $\abs{\operatorname{Im}\sqrt{v\cdot v}}\le\abs{\operatorname{Im}v}$. So the entries of $T(\frac vn)$ and their complex conjugates, considered for real $v$, extend to entire functions of $v$ of exponential type $1/n$ that are bounded on $\R^N$. Hence $f_U$ is entire of exponential type at most $1$ and bounded on $\R^N$.

Let $\Theta(v)=\prod_{i\le N}\big(\frac{\sin(v_i/2h)}{v_i/2h}\big)^{2h}$ and let $\nu_0$ be proportional to $\Theta^2\de v$. The function $f_U\Theta$ is square integrable, and by the Paley--Wiener theorem its Fourier transform is supported in a fixed compact set. So its derivatives at $0$ of order at most $2h$ are bounded by $C\norm{f_U\Theta}_{L^2}$. As $\Theta(0)=1$, every Taylor coefficient of $f_U$ of order at most $2h$ is bounded by $C(\int\abs{f_U}^2\de\nu_0)^{1/2}$. Let $f_{U,j}$ be the homogeneous part of degree $j$ of $f_U$. Then
\[
 \tau\big[\abs{f_U(\tfrac sB)}^2\big]=\Big|\sum_{j\le h}B^{-j}f_{U,j}(s)\Big|^2+\sum_{\substack{i+j\le2h\\\max(i,j)>h}}B^{-i-j}f_{U,i}(s)\,\overline{f_{U,j}(s)} .
\]
The functional $\phi$ is nonnegative on the first term. On the second it is at most $C_\phi B^{-h-1}\int\abs{f_U}^2\de\nu_0$ in absolute value for a suitable $C_\phi$. Now integrate over $U$.
\end{proof}

Let $F_n\ge0$ be polynomials of degree at most $n$ in $X$ and $\varepsilon_n>0$, both possibly depending on $B$, such that
\begin{equation}\label{eq:scaling}
 \varepsilon_n^{-1}\,\tau\big[F_n(X(\tfrac s{Bn}))\big]=P(s)+O_B(1/n),\qquad\int F_n(X(\tfrac vn))\,\de\nu_0\le C\varepsilon_nB^h
\end{equation}
with $C$ independent of $B$ and $n$. Then the second term in $L(F_n)$ is at most $CC_\phi\varepsilon_nB^{-1}$. We fix $B$ large. For $n\ge n_0$ we get $L(F_n)\le-c\,\varepsilon_n$. If $F_n(\sigma)=\Tr(O\sigma^{\otimes k})$ for an observable $O$ on $k$ sites, then
\begin{equation}\label{eq:test}
 e_k(\rho_n)\ge\frac{-L(F_n)}{\norm O_\op}\ge\frac{c\,\varepsilon_n}{\norm O_\op} .
\end{equation}
One functional $L$ serves all $F_n$ for which \eqref{eq:scaling} holds with uniform constants. For $n<n_0$ we use marginals of the state for $n_0$. By Lemma~\ref{lem:lift}(ii) their random purifications are marginals of a PPT random purification.

\subsection{Qubits: an obstruction in the interior}

The polynomial
\begin{equation}\label{eq:CL}
 P(s)=1+s_1^2s_2^2+s_2^2s_3^2+s_3^2s_1^2-4s_1s_2s_3
\end{equation}
is nonnegative by the inequality between the arithmetic and the geometric mean. It is not a sum of squares~\cite{CL}. In $P=\sum q_i^2$ the $q_i$ would have degree at most two, contain no $s_j^2$ and then no $s_j$, so $s_1s_2s_3$ could not appear.

Take $N=3$, $A_0=\frac1{\sqrt2}\Id$ and $A_i=\frac1{\sqrt2}\sigma_i$ with the Pauli matrices $\sigma_i$. Then $X(v)$ has the Bloch vector $x(v)=\frac{\sin2\abs v}{\abs v}\,v$. Put $\delta=2/(Bn)$ and, for $6r+4\le n$,
\[
 f_\delta(x)=\delta^4+x_1^2x_2^2+x_2^2x_3^2+x_3^2x_1^2-4\delta x_1x_2x_3,\qquad F=f_\delta(x)\prod_{i=1}^3(1-x_i^2)^r\ge0 .
\]
We have $x(\frac s{Bn})=\delta s\,(1+O(\delta^2\abs s^2))$, $\abs{x(\frac vn)}\le2\abs v/n$ and $r\delta^2=O(1/n)$. So \eqref{eq:scaling} holds with $\varepsilon_n=\delta^4$ and $h=4$, uniformly in $r$.

For $r=0$ we have $f_\delta(x)=\Tr(O\sigma^{\otimes4})$ for the state $\sigma$ with Bloch vector $x$ and a sum $O$ of products of Pauli matrices with $\norm O_\op\le C$. This gives $e_k\ge e_4\ge c/n^4$ for $4\le k<24$. Let $k\ge24$, $M=\lfloor k/3\rfloor$ and $r=\lfloor M/8\rfloor$. We measure $\sigma_i$ on the $i$-th of three groups of $M$ sites. If $\Sigma$ is the number of outcomes $+1$ minus the number of outcomes $-1$ in one group and $M'=M-2r$, then
\begin{equation}\label{eq:scores}
 w_0=\prod_{l<r}\frac{M-2l}{M-2l-1}\Big(1-\frac{\Sigma^2}{(M-2l)^2}\Big),\qquad w_1=\frac\Sigma{M'}\,w_0,\qquad w_2=\frac{\Sigma^2-M'}{M'(M'-1)}\,w_0
\end{equation}
are unbiased estimators of $x^a(1-x^2)^r$, $a=0,1,2$. Indeed $w_0=4^r\binom{M'}{j-r}/\binom Mj$ if there are $j=(M+\Sigma)/2$ outcomes $+1$. Since $0\le w_0\le C\exp(-\Sigma^2/(16M))$, we have $\abs{w_a}\le CM^{-a/2}$. Combining the groups gives an observable $O$ on $k$ sites with $\Tr(O\sigma^{\otimes k})=F(\sigma)$ and
\[
 \norm O_\op\le C(\delta^4+M^{-2}+\delta M^{-3/2})\le\frac C{k^2} .
\]
So \eqref{eq:test} gives $e_k\ge ck^2/n^4$, which proves (a).

\subsection{Qutrits: an obstruction at a pure state}

For $u\in\C^3$ write $u_1\bar u_3=\alpha+i\alpha'$, $u_1\bar u_2=\beta+i\beta'$, $u_2\bar u_3=\gamma+i\gamma'$ and $U=\operatorname{Im}(u_1^2\bar u_2\bar u_3)$, and put
\begin{equation}\label{eq:qutrit}
 f(u)=\abs{u_1}^4+\abs{u_2u_3}^2+4\gamma'^2+4\alpha^2+4\beta^2-4U .
\end{equation}
This form comes from \cite[full manuscript, Section~10.3]{ZB} and was used in \cite{Z}. It is nonnegative. To see this let $a=\abs{u_1}^2$, $b=\abs{u_2u_3}$ and $e=(b^2+4\gamma'^2)^{1/2}$. We have $U=\alpha'\beta+\alpha\beta'$, $a\gamma'=\alpha'\beta-\alpha\beta'$ and $\abs{\alpha'\beta'}\le ab$. So $U^2=a^2\gamma'^2+4\alpha\alpha'\beta\beta'\le a^2\gamma'^2+4ab\abs{\alpha\beta}$, and since $e\ge b$,
\[
 (ae+4\abs{\alpha\beta})^2-4U^2\ge(ab-4\abs{\alpha\beta})^2\ge0 .
\]
Hence $4\abs U\le2ae+8\abs{\alpha\beta}\le a^2+e^2+4\alpha^2+4\beta^2$, which means $f\ge0$.

On the vectors $u=(s_1+is_2,s_3,1)$ with real $s$ the form \eqref{eq:qutrit} is
\[
 P(s)=(s_1^2+s_2^2)^2+s_3^2+4s_1^2+4s_1^2s_3^2-8s_1s_2s_3 .
\]
This is not a sum of squares. Otherwise $P=\abs{\mathbf q}^2$ with a vector $\mathbf q$ of polynomials of degree at most two. Let $\mathbf q_j$ and $\mathbf q_{jk}$ be the coefficients of $s_j$ and $s_js_k$ in $\mathbf q$. As $P(0)=0$ there is no constant term. The coefficients of $s_3^4$, $s_2^2$ and $s_2^2s_3^2$ in $P$ vanish, so $\mathbf q_{33}=\mathbf q_2=\mathbf q_{23}=0$. Then the coefficient of $s_1s_2s_3$ is $2\,\mathbf q_3\cdot\mathbf q_{12}=-8$. But $\abs{\mathbf q_3}=\abs{\mathbf q_{11}}=\abs{\mathbf q_{22}}=1$ and $\abs{\mathbf q_{12}}^2=2-2\,\mathbf q_{11}\cdot\mathbf q_{22}\le4$, a contradiction.

We need a form that is nonnegative also on mixed states. Let $V$ be the Hermitian operator on $\Sym^2(\C^3)$ with $\ip{u\otimes u}{V\,u\otimes u}=f(u)$, let $P_-$ be the projection onto the antisymmetric subspace of $\C^3\otimes\C^3$, and put $\widehat V=V+\norm V_\op P_-$. This operator has a nonnegative expectation value in every product vector~\cite[Lemma~3(i)]{BHHA}. Indeed, let $x,y$ be unit vectors with $\ip xy=c\ge0$, and let $w,w'$ be the normalized sum and difference of $x$ and $y$. The symmetric part of $x\otimes y$ is $\frac{1+c}2w\otimes w-\frac{1-c}2w'\otimes w'$, and the antisymmetric part has squared norm $\frac{1-c^2}2$. As $f\ge0$, the expectation value of $V$ in $x\otimes y$ is at least $-\frac{1-c^2}2\norm V_\op$. It follows that $\Tr(\widehat V\,X^{\otimes2})\ge0$ for all $X\succeq0$, and for $X=uu^*$ this number is $f(u)$.

Take $N=3$, $A_0=\ket3\bra3$, $A_1=\ket1\bra3$, $A_2=i\ket1\bra3$ and $A_3=\ket2\bra3$. Then $X(v)=uu^*$ with
\[
 u=\cos\abs v\,\ket3+\frac{\sin\abs v}{\abs v}\big((v_1+iv_2)\ket1+v_3\ket2\big),
\]
so the state in Lemma~\ref{lem:local} is Bose symmetric. For $2\le k\le n$ let $\delta=1/(Bn)$, $D=\diag(1,1,\delta)$ and
\[
 F(X)=X_{33}^{k-2}\,\Tr\big(\widehat V\,(DXD)^{\otimes2}\big)\ge0 .
\]
At $v=\frac s{Bn}$ the vector $Du$ equals $\delta\,(s_1+is_2,s_3,1)$ up to relative errors $O(\delta^2\abs s^2)$, and at $\frac vn$ its squared norm is at most $(1+\abs v^2)/n^2$. The factor $X_{33}^{k-2}$ is $1+O(1/n)$ in the first case, as $k\le n$, and at most $1$ in the second. So \eqref{eq:scaling} holds with $\varepsilon_n=\delta^4$ and $h=4$.

We have $F(\sigma)=\Tr(O\sigma^{\otimes k})$, where $O$ is the average of $(D\otimes D)\widehat V(D\otimes D)\otimes\ket3\bra3^{\otimes(k-2)}$ over all $k(k-1)$ placements of the first two factors. Consider the block of $O$ between words with $p$ and words with $q$ letters different from $3$, $p,q\le2$. Only $2k^{2-p}$ placements or fewer contribute to the row of a given word, and each contributes a bounded number of entries of size at most $C\delta^{4-p-q}$. So the absolute row sums in this block are at most $C\delta^{4-p-q}k^{-p}$, and the column sums are at most $C\delta^{4-p-q}k^{-q}$. By Schur's test
\[
 \norm O_\op\le C\sum_{p,q\le2}\delta^{4-p-q}k^{-(p+q)/2}\le\frac C{k^2},
\]
because $\delta\le1/k$. Now \eqref{eq:test} gives $e_k\ge ck^2/n^4$, which proves (b).

\subsection{Four letters: an obstruction on an edge}

Take $N=3$, $A_0=\frac1{\sqrt2}\diag(1,1,0,0)$, $A_1=\frac1{\sqrt2}\diag(1,-1,0,0)$, $A_2=\ket3\bra3$, $A_3=\ket4\bra4$, and write
\[
 x=p_1-p_2,\qquad y=p_1+p_2,\qquad w=p_3-p_4 .
\]
In this chart $x=\frac{\sin2\abs v}{\abs v}\,v_1$, while $p_3$ and $p_4$ are $\frac{\sin^2\abs v}{\abs v^2}$ times $v_2^2$ and $v_3^2$. For $3\le k\le n$ let $\delta=2/(Bn)$, $r=\lfloor(k-2)/8\rfloor$ and
\[
 F=(4p_1p_2)^r\,y^{k-3-2r}\big[2(p_3+p_4)x^2-4\delta\,w\,x\,y+w^2y+\delta^4y^3\big] .
\]
The bracket is at least $2\abs w(\abs x-\delta y)^2+y(\abs w-\delta^2y)^2$, so $F\ge0$. At $v=\frac s{Bn}$ it is, up to a relative error $O(\delta^2)$ in the coefficients, equal to $\delta^4$ times
\[
 \tfrac12s_1^2(s_2^2+s_3^2)-s_1(s_2^2-s_3^2)+\tfrac1{16}(s_2^2-s_3^2)^2+1=P\big(s_1,\tfrac{s_2+s_3}2,\tfrac{s_2-s_3}2\big)
\]
with $P$ from \eqref{eq:CL}, and at $X(\frac vn)$ it is at most $Cn^{-4}(1+\abs v^4)$. The factor in front of the bracket is $1+O(1/n)$, since $4p_1p_2=y^2-x^2$. So \eqref{eq:scaling} holds with $\varepsilon_n=\delta^4$ and $h=4$.

We have $F(\sigma)=\Tr(O\sigma^{\otimes k})$ with an observable $O$ on $k$ sites that is diagonal in the product basis. Let $w_a^{(M)}$ be the estimators \eqref{eq:scores} for the $M$ letters that are $1$ or $2$, with $\Sigma$ the number of $1$s minus the number of $2$s. The value of $O$ is
\[
 \begin{array}{ll}
 \delta^4w_0^{(k)}&\text{if no letter is $3$ or $4$,}\\[3pt]
 \frac2k\,w_2^{(k-1)}\mp\frac{4\delta}k\,w_1^{(k-1)}&\text{if exactly one letter is $3$ or $4$, with $-$ for $3$ and $+$ for $4$,}\\[3pt]
 \pm\frac2{k(k-1)}\,w_0^{(k-2)}&\text{if exactly two letters are $3$ or $4$, with $+$ if they are equal,}
 \end{array}
\]
and $0$ otherwise. As before $\abs{w_a^{(M)}}\le CM^{-a/2}$, because $r\ge k/20$ for $k\ge10$ and smaller $k$ are trivial. So $\norm O_\op\le C(\delta^4+k^{-2}+\delta k^{-3/2})\le C/k^2$, and $e_k\ge ck^2/n^4$. For nondiagonal $\sigma$ the expectation value depends only on the diagonal of $\sigma$.

\subsection{Five and three letters: obstructions at a vertex}

On $N+1$ letters take $A_0=\ket{N+1}\bra{N+1}$ and $A_i=\ket i\bra i$ for $i\le N$. Then $p_i(v)=\frac{\sin^2\abs v}{\abs v^2}\,v_i^2$ for $i\le N$ and $p_{N+1}(v)=\cos^2\abs v$. With $\delta=(Bn)^{-2}$ we have $p_i(\frac s{Bn})=\delta s_i^2(1+O(\delta\abs s^2))$ and $p_{N+1}(\frac s{Bn})^k=1+O(1/n)$ for $k\le n$.

\lead{Five letters.}
Let $\mathsf H$ be the Horn matrix~\cite{HN}, with $\mathsf H_{ii}=1$, $\mathsf H_{ij}=-1$ for neighbors on the $5$-cycle, and $\mathsf H_{ij}=1$ otherwise. It is copositive, because
\begin{align*}
 y^\T\mathsf Hy&=(y_1-y_2+y_3+y_4-y_5)^2+4y_2y_4+4y_3(y_5-y_4)\\
 &=(y_1-y_2+y_3-y_4+y_5)^2+4y_2y_5+4y_1(y_4-y_5) .
\end{align*}
It is not the sum of a positive semidefinite matrix $Q$ and an entrywise nonnegative matrix. For $y=\epsilon_i+\epsilon_{i+1}$ we have $y^\T\mathsf Hy=0$, so $Qy=0$. These five vectors span $\R^5$, so $Q=0$, but $\mathsf H$ has negative entries. Hence the polynomial $P(s)=\sum_{i,j\le5}\mathsf H_{ij}s_i^2s_j^2$ with $s_5=1$ is nonnegative. It is not a sum of squares, because averaging over the signs of the $s_i$ would write $P$ as $\sum(\sum_ia_is_i^2)^2+\sum_{i<j}c_{ij}s_i^2s_j^2$ with $c_{ij}\ge0$. For $2\le k\le n$ let
\[
 F=p_5^{k-2}\sum_{i,j}\mathsf H_{ij}\,g_ig_j\ge0,\qquad g=(p_1,p_2,p_3,p_4,\delta p_5) .
\]
Then \eqref{eq:scaling} holds with $h=4$ and $\varepsilon_n=\delta^2$, as $F\le(\sum g_i)^2\le n^{-4}(1+\abs v^2)^2$ at $X(\frac vn)$. The diagonal and permutation-invariant observable $O$ on $k$ sites with $\Tr(O\sigma^{\otimes k})=F(\sigma)$ depends only on how often each letter occurs. Its value is $\frac{2\mathsf H_{ij}}{k(k-1)}$ if $k-2$ letters are $5$ and the others are $i,j\le4$, it is $\frac{2\delta\mathsf H_{i5}}k$ if $k-1$ letters are $5$ and one is $i$, it is $\delta^2$ if all letters are $5$, and $0$ otherwise. So $\norm O_\op\le C/k^2$ and $e_k\ge ck^2\delta^2\ge c'k^2/n^4$. This proves (c).

\lead{Three letters.}
Motzkin's polynomial $P(s)=s_1^4s_2^2+s_1^2s_2^4+1-3s_1^2s_2^2$ is nonnegative and not a sum of squares~\cite{Motzkin}. For $3\le k\le n$ let
\[
 F=p_3^{k-3}\big[p_1^2p_2+p_1p_2^2+(\delta p_3)^3-3\delta p_1p_2p_3\big]\ge0 .
\]
Then \eqref{eq:scaling} holds with $h=6$ and $\varepsilon_n=\delta^3$, as $F\le n^{-6}(1+\abs v^6)$ at $X(\frac vn)$. The observable takes only the values $\frac2{k(k-1)(k-2)}$, $\delta^3$, $-\frac{3\delta}{k(k-1)}$ and $0$. So $\norm O_\op\le C/k^3$ and $e_k\ge ck^3\delta^3\ge c'k^3/n^6$. This proves (d). As noted in Section~\ref{sec:lower}, an embedding into a larger dimension preserves the property of having a PPT random purification and the errors $e_k$. This completes the proof of Theorem~\ref{thm:rates}.\hfill$\square$

\section{A certificate for polynomials on density matrices}\label{sec:dual}

We state the dual form of Theorem~\ref{thm:main}. It concerns polynomials that are nonnegative on all density matrices.

\begin{corollary}\label{cor:certificate}
There is an absolute constant $C$ with the following property. Let $d,n\ge2$, let $W_k$ be Hermitian operators on $(\C^d)^{\otimes k}$, $1\le k\le n$, and suppose that $f(X)=\sum_{k=1}^n\Tr(W_kX^{\otimes k})$ is nonnegative on $\D$. Then there are $H\succeq0$ on $(\C^d)^{\otimes n}$, finitely many numbers $r_i\in\{0,1,2\}$, and polynomial vectors $u_i$ with values in $(\C^d)^{\otimes r_i}$ and $2\deg u_i+r_i\le n$ such that on $\A$
\begin{equation}\label{eq:dual}
 f(X)+\frac{C\,d^{22}}{n^4}\sum_{k=1}^nk(k-1)\norm{W_k}_\op=\Tr(HX^{\otimes n})+\sum_iu_i(X)^*X^{\otimes r_i}u_i(X) .
\end{equation}
\end{corollary}
\begin{proof}
Let $\mathcal K$ be the cone of all polynomials of the form on the right side of \eqref{eq:dual}, in the space of real polynomials of degree at most $n$ on $\A$. By the proof of Lemma~\ref{lem:functional} the map $O\mapsto\Tr(OX^{\otimes n})$ is a bijection from the permutation-invariant Hermitian operators on $n$ sites onto this space. So the real linear functionals on the space have the form $L(\Tr(OX^{\otimes n}))=\Tr(O\rho)$ with permutation-invariant Hermitian $\rho$. As in \eqref{eq:Fdual} such a functional is nonnegative on $\mathcal K$ if and only if $\rho\succeq0$ and \hyp\ holds. For every state $\rho_n$ with this property Theorem~\ref{thm:main} provides one measure $\mu$ for all $k$, so
\[
 L(f)=\sum_k\Tr(W_k\rho_k)\ge\int f\,\de\mu-\sum_k\norm{W_k}_\op\,\Big\|\rho_k-\int\sigma^{\otimes k}\,\de\mu\Big\|_1\ge-\frac{C\,d^{22}}{n^4}\sum_kk(k-1)\norm{W_k}_\op .
\]
Hence every functional that is nonnegative on $\mathcal K$ is nonnegative on the left side of \eqref{eq:dual}. By the bipolar theorem the left side belongs to the closure of $\mathcal K$.

It remains to show that $\mathcal K$ is closed. We may assume that $H$ is permutation invariant, and we write the sums of terms with the same $r_i$ with positive semidefinite Gram matrices of a fixed size. Consider a convergent sequence in $\mathcal K$ and integrate it over $\D$ with respect to a smooth positive density. The integral of the right side of \eqref{eq:dual} is a linear function of $H$ and of the Gram matrices that is strictly positive unless these vanish, because a nonzero polynomial vector does not vanish on an open set of positive definite matrices. So $H$ and the Gram matrices stay bounded along the sequence, and a subsequence converges.
\end{proof}

Conversely, \eqref{eq:dual} implies Theorem~\ref{thm:main} by separation, because constants can be written as multiples of $\Tr X$ and do not contribute to the error term. The theorem also bounds the error of a relaxation in polynomial optimization. To minimize a function $f(X)=\Tr(WX^{\otimes k})$ over $\D$ one can minimize $L(f)$ over all states with \hyp\ instead. This is a semidefinite program of size polynomial in $n$ at fixed $d$, and by Theorem~\ref{thm:main} its value differs from the minimum of $f$ by at most $C\,d^{22}k(k-1)\norm W_\op/n^4$.

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item \emph{Thresholds under \hyp.} By Corollary~\ref{cor:threshold} the full state is approximated for $d\ll n^{1/4}(\log n)^{-1/2}$ and in general not for $d\gg n^{1/3}$. For diagonal states the exponents are $\frac12$ and $\frac23$. Which exponents are correct? The loss in Theorem~\ref{thm:heat} comes from treating every site separately.
\item \emph{The constant.} What is the best power of $d$ in Theorem~\ref{thm:main}? It is between $6$ and $22$.
\item \emph{Three letters.} For diagonal states with $d=3$ the order of the error for fixed $k\ge3$ is between $n^{-6}$ and $n^{-4}$. Near a vertex of the simplex write $p_i=v_i^2/n^2$, $i=1,2$. If the moments in $v$ agreed with those of a measure up to order five, with control of the sixth moment, the order there would be $n^{-6}$. Squares of cubic polynomials in $v$ do not provide this. For $R\ge1$ let
\[
 q_R(v)=R^3v_1^4+\tfrac12R^3v_1^2-2R^2v_1^2v_2^2 .
\]
Then $q_R+4\abs v^6\ge0$. To see this use the second term if $4v_2^2\le R$, and $2R^2v_1^2v_2^2\le R^3v_1^4+Rv_2^4$ otherwise. But if $q_R+C(1+\abs v^6)$ is a sum of squares of cubic polynomials, then $C\ge R/500$. Indeed, let $\phi$ be the functional with the moments of $\delta_{(0,1)}+R^{-2}\delta_{(1,R)}$ in $(v_1^2,v_2^2)$ through second order, with the third moments $\phi(v_1^6)=200$, $\phi(v_1^4v_2^2)=\phi(v_2^6)=10$, $\phi(v_1^2v_2^4)=2$, and with $\phi=0$ on all monomials that are odd in $v_1$ or $v_2$. It is nonnegative on squares of cubic polynomials, $\phi(q_R)=-R/2$ and $\phi(1+\abs v^6)\le248$. For squares of quartic polynomials the example is harmless, since
\[
 q_R+R^{-1}v_2^8=2Rv_1^2\big(v_2^2-\tfrac R2\big)^2+\big(R^{3/2}v_1^2-R^{-1/2}v_2^4\big)^2 .
\]
We do not know whether squares of higher degree suffice in general.
\item \emph{Odd numbers of sites.} Is the factor $(\log n)^4$ in Theorem~\ref{thm:oneunpaired}(ii) needed for $d\ge3$? It comes from the localizing kernel of Section~\ref{sec:odd}, which needs no unpaired site but must be exact up to a power of $1/n$ also near the boundary of $\D$.
\item \emph{Fewer sites.} For states with a PPT random purification and $k\gg n^{4/5}$ the worst-case error $e_k$ tends to $0$ if and only if $kd^3=o(n^2)$, see Remark~\ref{rem:thresholds}. Is this also true for $n^{1/2}\ll k\ll n^{4/5}$? The measurement in Section~\ref{sec:lower} needs about $d^2$ sites to recover the reference frame. For $k\ll n^{1/2}$ the condition is not necessary, because by \eqref{eq:pptupper} the error also tends to $0$ if $kd=o(n)$.
\item \emph{Several blocks.} Is there an analogue of Theorem~\ref{thm:main} for states on several blocks that are permuted independently? Appendix~\ref{app:blocks} shows that being PPT across every cut does not suffice there either.
\end{enumerate}

\appendix
\addtocontents{toc}{\protect\addvspace{4pt}}
\section{Moment matching}\label{app:completion}

The following lemma is used at every center in the proof of Proposition~\ref{prop:rounding}. The argument is due to Zhao and Gan \cite[Lemma~10.5]{ZG}, see also \cite[Lemma~21]{Z}. We track the dependence on the number of variables.

\begin{lemma}[Moment matching]\label{lem:completion}
Let $\Gamma$ be a real linear functional on the polynomials of degree at most four on $\R^p$ with $\Gamma(1)=1$ and $\Gamma(q^2)\ge0$ for $\deg q\le2$. There is a random vector $V$ in $\R^p$ with finitely many values such that
\[
 \E\,q(V)=\Gamma(q)\quad\text{for }\deg q\le3,\qquad\E\norm V^4\le C\,p^3\,\Gamma(\norm v^4) .
\]
\end{lemma}
\begin{proof}
Let $\mu=\Gamma(v)$. We rotate the coordinates such that $y=v-\mu$ satisfies $\Gamma(y_iy_j)=\lambda_i\delta_{ij}$. Put
\[
 M=\Gamma(\norm y^4),\qquad T_{ijk}=\Gamma(y_iy_jy_k),\qquad a_{ijk}=\min(\lambda_i,\lambda_j,\lambda_k) .
\]
By the Cauchy--Schwarz inequality for $\Gamma$ we have $(\sum_i\lambda_i)^2\le M$. If $\lambda_i$ is the smallest of the three numbers, then $T_{ijk}^2\le a_{ijk}\Gamma(y_j^2y_k^2)$, and similarly for the other two cases. In particular $T_{ijk}=0$ if $a_{ijk}=0$.

\step{Construction.}
For every ordered triple $(i,j,k)$ with $a_{ijk}>0$ and all signs $\varepsilon,\delta\in\{\pm1\}$ put
\[
 u=\frac{a_{ijk}}{108\,p^2},\qquad t=\frac{\varepsilon\delta\,T_{ijk}}{24},\qquad b=\epsilon_i+\varepsilon\epsilon_j+\delta\epsilon_k ,
\]
where $\epsilon_i$ is the standard basis of $\R^p$. Let $R$ be a random variable that takes the two roots of $r^2-(t/u)\,r-u=0$ as values, with the probabilities for which $\E R=0$. This is possible because the roots have opposite signs. The equation gives $\E R^2=u$, $\E R^3=t$ and $\E R^4=u^2+t^2/u$. We use the vector $Rb$. All these vectors are chosen independently.

Since $1\le\norm b\le3$, the covariance of $Rb$ is at most $9u$ times the projection onto the coordinates $i,j,k$. A given $l$ belongs to at most $3p^2$ ordered triples, and $a_{ijk}\le\lambda_l$ for these. So the sum of the covariances is at most $\diag(\lambda_l)$, because $3p^2\cdot4\cdot9/(108p^2)=1$. We add independent vectors $\sqrt{\kappa_j}\,s_jf_j$ with uniformly random signs $s_j$, where $\kappa_j$ and $f_j$ are the eigenvalues and eigenvectors of the remaining covariance. Let $Y$ be the sum of all these vectors.

\step{Moments.}
By construction $\E Y=0$ and the covariance of $Y$ is $\diag(\lambda_l)$. The third moments of independent centered vectors add up, and those of the symmetric vectors vanish. From
\[
 \sum_{\varepsilon,\delta=\pm1}\varepsilon\delta\,(x_i+\varepsilon x_j+\delta x_k)^3=24\,x_ix_jx_k ,
\]
which holds also for repeated indices, we get $\E(x\cdot Y)^3=\sum_{i,j,k}T_{ijk}x_ix_jx_k$. So $Y$ has the moments of $y$ under $\Gamma$ through order three.

For independent centered vectors $\xi_s$ we have $\E\norm{\sum_s\xi_s}^4\le\sum_s\E\norm{\xi_s}^4+3(\sum_s\E\norm{\xi_s}^2)^2$. The second sum is $\sum_l\lambda_l\le\sqrt M$. For the vectors $Rb$ the fourth moments are at most $81(u^2+t^2/u)$. The bound on the covariances gives $\sum u\le\sum u\norm b^2\le\sum_l\lambda_l$, so $\sum u^2\le M$. Moreover
\[
 \sum\frac{t^2}u\le C\,p^2\sum_{i,j,k}\frac{T_{ijk}^2}{a_{ijk}}\le C\,p^2\cdot3p\sum_{j,k}\Gamma(y_j^2y_k^2)=3C\,p^3M .
\]
For the symmetric vectors $\sum_j\kappa_j^2\le(\sum_j\kappa_j)^2\le M$. Hence $\E\norm Y^4\le Cp^3M$.

\step{Translation.}
Undo the rotation and let $V=\mu+Y$. This vector has the moments of $\Gamma$ through order three. We have $\norm\mu^2\le\Gamma(\norm v^2)$ and hence $\norm\mu^4\le\Gamma(\norm v^4)$. With $a=\norm v^2$, $a_0=\norm\mu^2$ and $c=\norm{v-\mu}^2$ the identity
\[
 8(a^2+a_0^2)-c^2=4(a-a_0)^2+\norm{v+\mu}^2\,(2a+2a_0+c)
\]
shows that the left side is a sum of squares of polynomials of degree at most two. So $M\le16\,\Gamma(\norm v^4)$, and $\E\norm V^4\le8(\norm\mu^4+\E\norm Y^4)\le C\,p^3\,\Gamma(\norm v^4)$.
\end{proof}

\section{Two independently permuted blocks}\label{app:blocks}

Theorem~\ref{thm:main} concerns a single permutation-invariant block. We record what being PPT across every cut gives for two blocks. Let $\xi$ be a state on $(\C^{d_A})^{\otimes n}\otimes(\C^{d_B})^{\otimes n}$ that is invariant under separate permutations of the two blocks, and let $\xi_{k,\ell}$ be its marginal on $k$ sites of the first and $\ell$ sites of the second block. Put
\[
 e_{k,\ell}(\xi)=\min_\mu\,\Big\|\xi_{k,\ell}-\int\sigma^{\otimes k}\otimes\tau^{\otimes\ell}\,\de\mu(\sigma,\tau)\Big\|_1
\]
with the minimum over all probability measures on pairs of density matrices, and let $\Sep_{k,\ell}$ be the set of states on $k+\ell$ sites that are separable between the two blocks.

\begin{proposition}\label{prop:blocks}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $d_A,d_B\ge2$ be fixed, $1\le k,\ell\le n$ and $k+\ell\ge3$. The supremum of $e_{k,\ell}(\xi)$ over all such states $\xi$ that are PPT across every cut is of order $(k+\ell-2)/n$.
\item With $\omega_n$ and $b_n$ from Proposition~\ref{prop:population} and even $n$,
\[
 e_{2,1}\big(\omega_n\otimes\ket0\bra0^{\otimes n}\big)=\frac1{n-1},\qquad e_{n,n}(\omega_n\otimes\omega_n)=2(1-b_n^2)=2-\frac4{\pi n}+O(n^{-2}) .
\]
\item Let $d_A=d_B=4$. There is $c>0$ such that for every $n$ some state $\xi$ as above is PPT across every cut and satisfies $\dist_1(\xi_{k,\ell},\Sep_{k,\ell})=c\,k\ell/n^2$ for all $1\le k,\ell\le n$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) This is \cite[Proposition~3]{ZB}. For the lower bound let $k\ge\ell$. For even $n$ Proposition~\ref{prop:population} gives $e_{k,\ell}(\omega_n\otimes\omega_n)\ge e_k(\omega_n)\ge c(k-1)/n\ge c(k+\ell-2)/(2n)$. For odd $n$ trace out one site of each block of $\omega_{n+1}\otimes\omega_{n+1}$. For the upper bound let $k\ge2$, after exchanging the blocks if necessary. We apply the finite quantum de Finetti theorem with a reference system~\cite{CKMR} to the first block, with the second block as the reference. It approximates $\xi_{k,n}$ within $Cd_A^2k/n$ by a mixture of states $\sigma^{\otimes k}\otimes\gamma$, and we may take the states $\gamma$ of the second block to be permutation invariant. If $\ell=1$, the marginals of these states already have the desired form. If $\ell\ge2$, we apply \eqref{eq:usual} to every $\gamma$, which adds at most $Cd_B^2\ell/n$.

(ii) The first statement follows from $e_2(\omega_n)=1/(n-1)$, because the measure in Proposition~\ref{prop:population} can be combined with $\tau=\ket0\bra0$. For the second one consider the event that the words on both blocks have weight $n/2$. It has probability $1$ in $\omega_n\otimes\omega_n$, and at most $b_n^2$ in every state $\sigma^{\otimes n}\otimes\tau^{\otimes n}$ and hence in every mixture of them. So $e_{n,n}\ge2(1-b_n^2)$, and the maximally mixed state on the two letters of each block attains this value.

(iii) We use the flag construction of \cite{SO,ZB}. Let $\chi$ be a PPT entangled state on $\C^3\otimes\C^3$~\cite{Hor}. We add to each of the two spaces a flag, a unit vector orthogonal to $\C^3$. Place the two halves of $\chi$ at independent uniformly random positions in the two blocks and fill all other sites with flags. This defines $\xi$. For given positions a partial transposition acts on $\chi$ as the identity, a partial transposition or the full transposition. So $\xi$ is PPT across every cut.

Both halves of $\chi$ belong to the $k+\ell$ sites of the marginal with probability $p=k\ell/n^2$. Otherwise the state on these sites is separable. All these events are distinguished by the flags. If $\tau$ is a separable state closest to $\chi$, then replacing $\chi$ by $\tau$ in the first case gives a state in $\Sep_{k,\ell}$ at distance $p\,\norm{\chi-\tau}_1$. This proves that $\dist_1(\xi_{k,\ell},\Sep_{k,\ell})\le p\,\dist_1(\chi,\Sep_{1,1})$. For the converse let $\theta\in\Sep_{k,\ell}$. Measure on all sites whether they carry a flag, and call the outcome a success if exactly one site in each block does not. Let $\tau$ be the state of these two sites after a success on $\theta$, or any product state if $\theta$ gives no success. Then $\tau$ is separable. The channel that outputs these two sites after a success and the state $\tau$ otherwise maps $\theta$ to $\tau$ and $\xi_{k,\ell}$ to $p\chi+(1-p)\tau$. So $\norm{\xi_{k,\ell}-\theta}_1\ge p\,\norm{\chi-\tau}_1\ge p\,\dist_1(\chi,\Sep_{1,1})$.
\end{proof}

By (iii) with $k=\ell=n$ the full state need not even be close to a state that is separable between the two blocks. The example says nothing about positive flattenings. Its marginals on the single blocks violate $M_{1,0}\succeq0$ for $n\ge2$, because the events that two given sites do not carry a flag exclude each other.

\section*{Acknowledgements}
\phantomsection\addcontentsline{toc}{section}{Acknowledgements}
{\small\noindent JZ acknowledges support from the European Research Council (ERC Grant Agreement No.~948139) and the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy -- EXC~2004/2 -- 390534769 (ML4Q-2). The funders had no role in the research, preparation of the manuscript, or decision to submit the article for publication.\par}

\section*{Statements and Declarations}
\phantomsection\addcontentsline{toc}{section}{Statements and declarations}
{\small
\lead{Competing interests.} The authors declare no competing interests.

\lead{Data availability.} This work is analytical. No data were generated or analyzed.

\lead{Formal verification.} The following statements have been formalized and proved in the proof assistant Lean~4 (version~4.28.0) with the library Mathlib: Theorems~\ref{thm:main}--\ref{thm:oneunpaired}, \ref{thm:heat}, \ref{thm:lower} and~\ref{thm:rates}, Corollaries~\ref{cor:threshold}, \ref{cor:liftF} and~\ref{cor:certificate}, Propositions~\ref{prop:population}, \ref{prop:parity}, \ref{prop:oddtests}, \ref{prop:dictionary}, \ref{prop:exact} and~\ref{prop:blocks}, Lemmas~\ref{lem:functional}, \ref{lem:two}, \ref{lem:contraction}, \ref{lem:matrixcert}, \ref{lem:zonal}, \ref{lem:sqrt}, \ref{lem:shift}, \ref{lem:lowdegree}, \ref{lem:lift}, \ref{lem:xor}, \ref{lem:clique} and~\ref{lem:completion}, and the claims of Remark~\ref{rem:ghz}. The formal statements are those of the text up to the representation of the objects. In particular, the formalization defines the random purification of Section~\ref{sec:lift} by the two properties in Lemma~\ref{lem:lift}(i) and proves that exactly one operator has them. The decomposition into irreducible representations is not formalized. The formal proofs use no axioms besides the three standard ones of Lean (propositional extensionality, quotient soundness and the axiom of choice). The other lemmas, propositions and corollaries in Sections~\ref{sec:fulldegree}--\ref{sec:heat} and \ref{sec:lower}--\ref{sec:rates} are steps in the proofs of these statements. In the formalization they partly have a different form, so the proofs in the text are not verified line by line. The remarks other than Remark~\ref{rem:ghz} are not formalized. Besides Mathlib, the formalization uses parts of the Lean libraries developed for~\cite{Z} and~\cite{ZB}. The modules added for this paper were written by the language model Claude. The proof assistant checks the proofs of the formal statements, but not that these agree with the statements in the text. For this comparison the formal statements are collected in one file of the formalization, in the order and with the numbers of this paper.

\lead{Preparation of the manuscript.} See the AI statement on the first page. ChatGPT and Claude were used in mathematical exploration, proof development, literature searches, manuscript preparation and verification. The authors take full responsibility for the content of this work.\par}

\end{document}